\documentclass[10pt,a4paper]{article}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools,bm}
\usepackage{booktabs,array,microtype,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{cleveref}
\usepackage{tikz}
\usepackage{xcolor}
\hypersetup{pdftitle={A proof of the McCarty\textendash{}Thomas conjecture for linklessly embeddable graphs},pdfauthor={Ao Fan and Yongchun Lu},pdfsubject={Extremal function for linklessly embeddable graphs with a given number of triangles}}
\usepackage{comment}
\setlist[enumerate]{itemsep=0pt,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\ff}{\mathbb{F}_2}
\newcommand{\case}[2]{\textbf{Case #1.} \emph{#2}}
\tikzset{pt/.style={circle,draw,fill=white,inner sep=.65pt,minimum size=4.8mm,font=\small},mainpt/.style={pt,fill=black!13,thick},diagrams/.style={line width=.6pt,line join=round}}

\title{A proof of the McCarty-Thomas conjecture for linklessly embeddable graphs}
\author{Ao Fan\thanks{School of Mathematics and Statistics, Zhengzhou University, Zhengzhou, Henan 450001, China, and HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Hungary. Email address \texttt{fanaozzu@163.com}.} \and Yongchun Lu\thanks{Corresponding author. Department of Mathematics, Shanghai University, Shanghai, China, and HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Hungary. Email address \texttt{luyongchun@shu.edu.cn}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A graph is \emph{linklessly embeddable} if it can be embedded in three-dimensional space so that no two disjoint cycles are linked. Such graphs are a natural three-dimensional analogue of planar graphs,
and classical results of Mader [\emph{Math. Ann.} \textbf{178} (1968), 154--168] and of Robertson, Seymour and Thomas
[\emph{J. Combin. Theory Ser. B} \textbf{64} (1995), 185--227]
imply that a linklessly embeddable graph on $n\geq 5$ vertices
has at most $4n-10$ edges. This bound is attained by graphs in which every edge lies in a triangle, and much less is possible without triangles. Indeed, McCarty and Thomas [\emph{Combinatorica} \textbf{39} (2019), 1081--1104] proved that every bipartite linklessly embeddable graph on $n\ge5$ vertices has at most $3n-9$ edges. They conjectured a bound that interpolates between these two results according to the number of triangles, namely that every linklessly embeddable graph with $n\ge7$ vertices and $t$ triangles has at most $3n-9+t/3$ edges.

Thomas and Yoo [\emph{European J. Combin.} \textbf{75} (2019), 1--10] verified the conjecture for apex graphs, that is, for graphs that become planar after the deletion of a single vertex. In this paper we prove the conjecture in full. In particular, the bound $3n-9$ holds for all triangle-free linklessly embeddable graphs on $n\ge7$ vertices. The bound in the conjecture is attained for every $n\ge7$ and every $t\in\{0,3,\ldots,3n-9\}$. Our proof studies a minimal counterexample. It uses the parity of linking numbers to restrict the ways in which four common neighbors of two vertices can be joined in pairs by disjoint paths, and it ends with a discharging argument guided by facial cycles in planar auxiliary graphs. Our approach may also prove useful in other extremal problems for linklessly embeddable graphs, particularly those involving pairs of vertices with many common neighbors.
\end{abstract}

\vspace{-1.6em}
\begin{quotation}
\small
\setlength{\parskip}{0pt}

\end{quotation}

\section{Introduction}

All graphs in this paper are finite and simple. For a graph $G$ we write $V(G)$ and $E(G)$ for its vertex set and edge set, and $t(G)$ for the number of triangles in $G$, that is, the number of sets of three pairwise adjacent vertices. As usual, $K_p$ denotes the complete graph on $p$ vertices and $K_{p_1,\ldots,p_k}$ denotes the complete multipartite graph with parts of sizes $p_1,\ldots,p_k$.

By Euler's formula, a planar graph on $n\ge3$ vertices has at most $3n-6$ edges, and at most $2n-4$ edges if it contains no triangle. This paper answers the corresponding question for a three-dimensional analogue of planarity. A graph is \emph{linklessly embeddable} if it can be embedded in three-dimensional space so that no two disjoint cycles are linked. Such an embedding is called \emph{linkless} (see Figure~\ref{fig:linkless}(a)).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
  \definecolor{CycleRed}{RGB}{244,151,153}
  \definecolor{CycleBlue}{RGB}{137,201,245}
  \def\outerRim{(0,-.0155) ellipse (1.795 and 1.085)}
  \def\innerRim{(0,.0155) ellipse (1.665 and .955)}
  \tikzset{first plane/.style={shift={(-1.11,.075)},rotate=31},
           second plane/.style={shift={(1.11,-.09)},rotate=-13}}
  \def\firstNodes{-35/2.85,85/2.475,205/2.85}
  \def\secondNodes{177/2.675,297/3.05,57/2.475}
  \def\vertexMaterial#1{%
    \pgfdeclareradialshading{#1Vertex}{\pgfpoint{-8bp}{10bp}}{%
      color(0bp)=(white); color(2bp)=(#1!12); color(3.5bp)=(#1!42);
      color(7bp)=(#1!67); color(12bp)=(#1); color(18bp)=(#1!57!black);
      color(21bp)=(#1!41!black); color(24bp)=(#1!79!black);
      color(27bp)=(#1!75); color(31bp)=(#1!55!black); color(50bp)=(#1!40!black)}}
  \vertexMaterial{CycleRed}
  \vertexMaterial{CycleBlue}
  \def\ringShadow#1#2{%
    \begin{scope}[shift={(#1:1.73 and 1.02)},rotate=#2]
      \foreach \r in {.21,.20,...,.06}
        \fill[black,opacity=.085] (.0175,-.017) ellipse (.25 and \r);
    \end{scope}}
  \def\ringTube#1#2#3#4{%
    \begin{scope}[even odd rule]
      \draw[white,line width=2.35pt] \outerRim \innerRim;
      \clip \outerRim \innerRim;
      \foreach \s/\tone in {
        1.01/37!black,.96/54!black,.93/73!black,.89/85!black,
        .85/72!black,.79/56!black,.73/50!black,.65/53!black,
        .57/61!black,.49/70!black,.41/80!black,.33/89!black,
        .25/97!black,.17/98,.09/92,.02/83,-.05/73,-.11/65,
        -.16/61,-.22/65,-.28/76,-.34/85,-.40/94,-.46/98!black,
        -.52/90!black,-.60/80!black,-.68/69!black,-.76/58!black,
        -.85/48!black,-.93/40!black}{%
        \pgfmathsetmacro{\rx}{1.73+.065*\s}
        \pgfmathsetmacro{\ry}{1.02+.065*\s}
        \pgfmathsetmacro{\dy}{.0175*(1-\s*\s)-.0155*\s}
        \colorlet{ringTint}{#1!\tone}
        \shade[top color=ringTint!82!white,middle color=ringTint,
          bottom color=ringTint!92!black] (0,\dy) ellipse (\rx cm and \ry cm);}
      \draw[white,opacity=.28,line width=.635pt] (-.0075,.022) ellipse (1.7215 and 1.0115);
      \draw[white,opacity=.68,line width=.215pt] (-.0075,.022) ellipse (1.7215 and 1.0115);
      \foreach \angle/\vsize in #2{%
        \begin{scope}[shift={(\angle:1.73 and 1.02)},rotate=#3]
          \foreach \r in {1.38,1.24,1.11,1}
            \fill[black,opacity=.14] (.013,-.018) circle (\r*\vsize pt);
        \end{scope}}
      #4%
    \end{scope}
    \foreach \angle/\vsize in #2{%
      \shade[shading=#1Vertex,draw=#1!46!black,line width=.14pt]
        (\angle:1.73 and 1.02) circle (\vsize pt);}}
  \foreach \offset/\panelLetter/\panelText in
    {0/a/Unlinked cycles,7.35/b/Linked cycles}{%
    \begin{scope}[xshift=\offset cm]
      \begin{scope}[second plane]
        \ringTube{CycleBlue}{\secondNodes}{13}{%
          \ringShadow{123.2}{-47}%
          \ifdim\offset pt=0pt \ringShadow{226.3}{53}\fi}
      \end{scope}
      \begin{scope}[even odd rule]
        \ifdim\offset pt>0pt
          \clip (-3,-1.55) rectangle (3,1.55)
            {[second plane] (0,-.0155) ++(194:1.835 and 1.125)
             arc (194:270:1.835 and 1.125) -- (0,-.8995)
             arc (270:194:1.625 and .915) -- cycle};
        \fi
        \begin{scope}[first plane]
          \ringTube{CycleRed}{\firstNodes}{-31}{%
            \ifdim\offset pt>0pt \ringShadow{285}{-73}\fi}
        \end{scope}
      \end{scope}
      \node[black] at (-1.55,-.15) {$C_1$};
      \node[black] at (1.49,-.13) {$C_2$};
      \node[font=\small] at (0,-1.86) {(\panelLetter) \panelText};
    \end{scope}}
\end{tikzpicture}
\caption{Two embeddings of the same graph, differing only at the lower crossing.}
\label{fig:linkless}
\end{figure}

The study of these graphs goes back to Conway and Gordon~\cite{CG} and Sachs~\cite{Sachs84}, who proved that $K_6$ is not linklessly embeddable. Sachs also conjectured a characterization by excluded minors, which was established by Robertson, Seymour and Thomas~\cite{Sachs}. A graph is linklessly embeddable if and only if it has no minor in the Petersen family, a set of seven graphs that consists of $K_6$ and the graphs obtained from it by $\Delta Y$- and $Y\Delta$-exchanges (see Section~\ref{prelim}).

In particular, a linklessly embeddable graph has no $K_6$ minor. Mader~\cite{Mader} proved that every graph on $n\ge5$ vertices with no $K_6$ minor has at most $4n-10$ edges, and this bound is attained by linklessly embeddable graphs. To see this, recall that a graph is \emph{apex} if it has a vertex whose deletion leaves a planar graph, and that every apex graph is linklessly embeddable~\cite{Sachs84}. Joining a new vertex to all vertices of a plane triangulation on $n-1$ vertices gives an apex graph with $3(n-1)-6+(n-1)=4n-10$ edges. Every edge of this graph lies in a triangle, and it is natural to ask how many edges a linklessly embeddable graph can have when it contains few triangles. The first result in this direction is due to McCarty and Thomas.

\begin{theorem}[McCarty and Thomas~\cite{MT}]\label{mt-bipartite}
Every bipartite linklessly embeddable graph on $n\ge5$ vertices has at most $3n-10$ edges, unless it is isomorphic to $K_{3,n-3}$.
\end{theorem}

The graph $K_{3,n-3}$ is apex and has $3n-9$ edges. Theorem~\ref{mt-bipartite} separates linklessly embeddable graphs from graphs with no $K_6$ minor, in contrast with the bound $4n-10$, which is best possible for both classes. Indeed, the bipartite graph $K_{4,n-4}$ has no $K_6$ minor and has $4n-16$ edges, and Thomas and Yoo~\cite{TY} showed that no triangle-free graph on $n\ge7$ vertices with no $K_6$ minor has more edges. Thus no bound of the form $3n+O(1)$ can be derived from the absence of a $K_6$ minor alone. It is conjectured in~\cite[Conjecture~1.9]{MT} that Theorem~\ref{mt-bipartite} remains true for all triangle-free linklessly embeddable graphs. As a possible approach, the following stronger statement is proposed there, which takes the number of triangles into account.

\begin{conjecture}[{\cite[Conjecture~1.10]{MT}}]\label{mt-triangles}
Every linklessly embeddable graph on $n\ge7$ vertices with $t$ triangles has at most $3n-9+t/3$ edges.
\end{conjecture}

The shape of this bound is explained by the graph $K_{3,n-3}$. Adding an edge inside its larger part creates exactly three triangles, and Conjecture~\ref{mt-triangles} asserts that every edge beyond the first $3n-9$ must be paid for by three triangles. The condition $n\ge7$ cannot be dropped. As observed in~\cite{TY}, the octahedral graph $K_{2,2,2}$ is planar and has six vertices, twelve edges and eight triangles.

Both conjectures were proved for apex graphs in~\cite{TY}. More precisely, it is shown there that a triangle-free apex graph on $n\ge5$ vertices has at most $3n-10$ edges unless it is isomorphic to $K_{3,n-3}$, and that an apex graph on $n\ge7$ vertices with $t$ triangles has at most $3n-9+t/3$ edges. Pavelescu~\cite{EP} later gave a shorter proof of the second statement. Both proofs apply Euler's formula to the planar graph that remains after the deletion of one vertex, and no such global planar structure is available in a general linklessly embeddable graph. Our main result settles Conjecture~\ref{mt-triangles}.

\begin{theorem}\label{main}
Let $G$ be a linklessly embeddable graph with $n\ge7$ vertices, $m$ edges and $t$ triangles. Then
\[
 m\le 3n-9+\frac{t}{3}.
\]
\end{theorem}

For triangle-free graphs, Theorem~\ref{main} gives the following bound. It differs from the triangle-free conjecture of McCarty and Thomas only in that it does not identify $K_{3,n-3}$ as the unique extremal graph.

\begin{corollary}\label{triangle-free}
Every triangle-free linklessly embeddable graph on $n\ge7$ vertices has at most $3n-9$ edges.
\end{corollary}

Theorem~\ref{main} is best possible for every $n\ge7$ and every $t\in\{0,3,\ldots,3n-9\}$. To see this, arrange the $n-3$ vertices of the larger part of $K_{3,n-3}$ on a circle and add any $s$ edges joining consecutive vertices, where $0\le s\le n-3$. Since $n-3\ge4$, no three of the added edges form a triangle, so every triangle of the resulting graph consists of an added edge and a vertex of the smaller part. Hence the graph has $3s$ triangles and $3n-9+s$ edges. It is apex, since deleting a vertex of the smaller part leaves a graph that can be drawn in the plane with the other two vertices of the smaller part on opposite sides of the circle.

We now outline the proof of Theorem~\ref{main}. For a graph $J$ we define the potential $D(J)=3|E(J)|-t(J)-9|V(J)|+27$, so that Theorem~\ref{main} states that $D(G)\le0$. We consider a counterexample $G$ with the minimum number of vertices and, subject to this, the minimum number of edges. Deleting or contracting an edge and comparing potentials gives local information (see Lemmas~\ref{initial} and~\ref{contract}). Every edge of $G$ lies in at most two triangles, every vertex has degree at least four, and every edge lies in several induced four-cycles. Comparing potentials across a separation shows that $G$ is $4$-connected and contains no $K_{3,3}$ subgraph (see Lemma~\ref{separator}).

These counting arguments alone do not suffice, and our principal topological tool is a parity lemma (see Lemma~\ref{pairing}). Suppose that two vertices $u,v$ of a linklessly embeddable graph have four common neighbors, and that some component of the graph obtained by deleting these six vertices is adjacent to all four common neighbors. Then at least one of the three ways of splitting the four common neighbors into two pairs cannot be realized by two disjoint paths that avoid $u$ and $v$. The proof combines the fact that disjoint cycles have even linking number in a suitable embedding with a theorem of Kleitman on the parity of the number of crossings in drawings of $K_{3,3}$. Together with the two paths theorem, the parity lemma yields disk embeddings of large parts of $G$, and planar counting then contradicts the local information above.

We use this method three times. First we show that every cut of order four isolates a vertex (see Proposition~\ref{no4cut}). We then study the neighborhood of a vertex of degree four and show that no such vertex exists, so that $G$ is $5$-connected (see Proposition~\ref{no4}). Finally we show that two vertices with at least four common neighbors always lie together in the cut of a separation of order five with at least two vertices on each side (see Proposition~\ref{bigcommon}). If such separations exist, we fix one with a smallest side $A$, and otherwise we let $A=V(G)$. In both cases every vertex of $A$ has at most three common neighbors with any other vertex.

The last part of the proof is a discharging argument on $A$. For $v\in A$ we define an auxiliary graph $H_v$ on the neighborhood of $v$, in which two neighbors of $v$ are adjacent if they are adjacent in $G$ or have a common neighbor that is neither $v$ nor a neighbor of $v$. The bound on common neighbors, the invariance of linkless embeddability under $Y\Delta$-exchanges and a theorem of Sachs on cones over planar graphs imply that $H_v$ is planar (see Lemma~\ref{aux}). It follows that every vertex of $A$ has degree at least six (see Proposition~\ref{min-degree}). Each vertex of $A$ receives an initial charge that depends on its degree and on the number of triangles containing it. Vertices of small degree need additional charge from their neighbors, and whether charge is sent along an edge $vx$ to $v$ is decided by a facial cycle of the planar graph $H_v-x$. The key point is that no edge is used in both directions (see Proposition~\ref{oneway}). An analysis of the graphs $H_v$ according to the degree of $v$ then shows that the final charges are incompatible with $D(G)\ge1$ (see Lemma~\ref{total}).

The paper is organized as follows. Section~\ref{prelim} collects our notation and the known results that we use, and contains the proof of the parity lemma. In Section~\ref{counter} we introduce the minimal counterexample and establish its basic properties. Section~\ref{fourcut} deals with cuts of order four and with vertices of degree four, and shows that $G$ is $5$-connected. Section~\ref{five} treats cuts of order five, pairs of vertices with many common neighbors and the planar graphs $H_v$. The proof of Theorem~\ref{main} is completed in Section~\ref{move} by the discharging argument.

\section{Preliminaries}\label{prelim}

Let $J$ be a graph. For $X\subseteq V(J)$ we write $J[X]$ for the subgraph induced by $X$ and $J-X$ for $J[V(J)\setminus X]$, and we let $N_J(X)$ be the set of vertices outside $X$ with a neighbor in $X$. We write $e_J(X)=|E(J[X])|$ and, for disjoint sets $X,Y\subseteq V(J)$, we write $e_J(X,Y)$ for the number of edges between $X$ and $Y$. We say that $X$ \emph{sees} a vertex $v\notin X$ if $v\in N_J(X)$, and that $X$ sees a set $Y$ disjoint from $X$ if it sees every vertex of $Y$. We use the same terminology for a vertex in place of its singleton set. For a vertex $v$ we abbreviate $J-\{v\}$ and $N_J(\{v\})$ to $J-v$ and $N_J(v)$, and we write $N_J[v]=N_J(v)\cup\{v\}$ and $d_J(v)=|N_J(v)|$. The \emph{order} of $J$ is $|V(J)|$.

For an edge $e$ of $J$ we write $J-e$ for the graph obtained by deleting $e$ and $J/e$ for the graph obtained by contracting $e$. After a contraction we discard loops and keep only one edge from each class of parallel edges. A set of vertices is \emph{connected} if it induces a connected graph, and contracting a connected set means identifying all its vertices to a single vertex. A graph $L$ is a \emph{minor} of $J$ if it can be obtained from a subgraph of $J$ by contracting edges. Equivalently, there are pairwise disjoint nonempty connected sets in $J$, called \emph{branch sets}, one for each vertex of $L$, such that the branch sets of any two adjacent vertices of $L$ are joined by an edge of $J$. A minor of $J$ is \emph{proper} if it has fewer vertices or fewer edges than $J$.

All paths and cycles are simple, a path may consist of a single vertex, and disjointness of paths and cycles always refers to vertices. We use two classical theorems, for which we refer to Diestel~\cite{Diestel}. By Menger's theorem, for any two sets $X,Y\subseteq V(J)$ the maximum number of disjoint paths from $X$ to $Y$ equals the minimum number of vertices meeting all such paths. Here $X$ and $Y$ may intersect, and the vertices meeting all paths may belong to $X\cup Y$. By K\H{o}nig's theorem, the maximum size of a matching in a bipartite graph equals the minimum size of a vertex cover.

We next recall the excluded minor characterization of linklessly embeddable graphs. A \emph{$\Delta Y$-exchange} deletes the edges of a triangle and adds a new vertex adjacent precisely to the three vertices of the triangle. A \emph{$Y\Delta$-exchange} deletes a vertex of degree three and joins every pair of its neighbors that are not yet adjacent. The \emph{Petersen family} consists of the seven graphs that can be obtained from $K_6$ by these exchanges. We state the characterization in the form given in~\cite[Theorem~1.2]{MT}.

\begin{lemma}[\cite{Sachs}]\label{linkless}
For every graph $J$, the following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $J$ is linklessly embeddable.
\item $J$ has an embedding in $\mathbb R^3$ in which every two disjoint cycles have even linking number.
\item No member of the Petersen family is a minor of $J$.
\end{enumerate}
\end{lemma}

We may and will assume that the embedding in (ii) is piecewise linear. By Lemma~\ref{linkless}, every minor of a linklessly embeddable graph is linklessly embeddable. We will use four members of the Petersen family, namely $K_6$, $K_{1,3,3}$, the graph $K_{4,4}-e$ obtained from $K_{4,4}$ by deleting an edge, and the graph $P_7$ obtained from $K_6$ by one $\Delta Y$-exchange. Equivalently, $P_7$ is obtained from $K_{3,4}$ by adding the three edges of a triangle inside the part of size four. We also need the following two facts. The first is proved in~\cite{Sachs}, where it follows from (1.2) and (5.1)(iii). The second was proved in~\cite{Sachs84} (see also Pavelescu and Pavelescu~\cite{PP}). Here the \emph{cone} over a graph $J$ is obtained from $J$ by adding a new vertex adjacent to every vertex of $J$.

\begin{lemma}[\cite{Sachs}]\label{ydelta}
Every graph obtained from a linklessly embeddable graph by a $Y\Delta$-exchange is linklessly embeddable.
\end{lemma}

\begin{lemma}[\cite{Sachs84}]\label{cone}
If the cone over a graph $J$ is linklessly embeddable, then $J$ is planar.
\end{lemma}

Lemma~\ref{cone} also follows from Lemma~\ref{linkless}, since a nonplanar graph has a $K_5$ minor or a $K_{3,3}$ minor and the cones over $K_5$ and $K_{3,3}$ are $K_6$ and $K_{1,3,3}$. The next lemma is the bound for apex graphs mentioned in the introduction, which is the second part of~\cite[Theorem~1.9]{TY}.

\begin{lemma}[\cite{TY}]\label{apex}
Every apex graph $J$ of order at least seven satisfies $3|E(J)|-t(J)\le9|V(J)|-27$.
\end{lemma}

We turn to results on disjoint paths and disk embeddings. We say that a graph has an \emph{embedding in a disk} with certain vertices on its boundary if it can be drawn without crossings in a closed disk so that these vertices lie on the boundary of the disk. In the next two lemmas, $P$ and $Q$ always denote subsets of $V(J)$ with $P\cup Q=V(J)$ such that no edge of $J$ joins $P\setminus Q$ to $Q\setminus P$. Both lemmas are due to Robertson, Seymour and Thomas~\cite{RST}. The first combines (3.4) and (3.5) of~\cite{RST}. If the disk embedding in (i) does not exist, then (3.5) gives a subgraph called a tripod, and the condition on the case $|P\cap Q|=3$ allows us to apply (3.4), which gives a tripod of the form described in (ii). The second lemma is the case of four vertices of (2.4) of~\cite{RST}.

\begin{lemma}[\cite{RST}]\label{three-terminals}
Let $T=\{v_1,v_2,v_3\}$ be a set of three vertices of a graph $J$. Suppose that $|P\cap Q|\ge3$ for all $P,Q$ as above with $T\subseteq P$ and $|Q\setminus P|\ge2$, and that equality holds only if $|P|=3$. Then at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $J$ has an embedding in a disk with the vertices of $T$ on its boundary.
\item There are distinct vertices $a,b$ outside $T$ and three internally disjoint paths from $a$ to $b$ such that the $i$th path contains $v_i$ for $i=1,2,3$.
\end{enumerate}
\end{lemma}

\begin{lemma}[\cite{RST}]\label{two-paths}
Let $v_1,v_2,v_3,v_4$ be distinct vertices of a graph $J$. Then at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are disjoint paths in $J$ joining $v_1$ to $v_3$ and $v_2$ to $v_4$.
\item There exist $P,Q$ as above with $\{v_1,v_2,v_3,v_4\}\subseteq P$, $|P\cap Q|\le3$ and $|Q\setminus P|\ge2$.
\item $J$ has an embedding in a disk with $v_1,v_2,v_3,v_4$ on its boundary in this cyclic order.
\end{enumerate}
\end{lemma}

We also use the following version of the two paths theorem of Seymour~\cite{Seymour}, in the formulation of He, Wang and Yu~\cite[Lemma~2.1]{HWY}.

\begin{lemma}[\cite{Seymour}]\label{disk-reduction}
Let $B$ be a set of four vertices of a graph $H$, and suppose that for some partition of $B$ into two pairs there are no two disjoint paths in $H$ joining the vertices of each pair. Then there are pairwise disjoint sets $Z_1,\ldots,Z_k\subseteq V(H)\setminus B$, where possibly $k=0$, such that no edge joins two distinct sets $Z_i$, each $Z_i$ satisfies $|N_H(Z_i)|\le3$, and the graph $H'$ obtained from $H$ by deleting $Z_1\cup\cdots\cup Z_k$ and completing each $N_H(Z_i)$ to a clique has an embedding in a disk with the vertices of $B$ on its boundary.
\end{lemma}

The following description of the faces of a $3$-connected planar graph is~\cite[Proposition~4.2.7]{Diestel}. A cycle of a plane graph is \emph{facial} if it bounds a face.

\begin{lemma}[\cite{Diestel}]\label{whitney}
Let $J$ be a $3$-connected planar graph. A cycle $C$ of $J$ is facial in a given plane embedding of $J$ if and only if $C$ is induced and $J-V(C)$ is connected. In particular, the facial cycles are the same in all plane embeddings of $J$.
\end{lemma}

We need two facts about planar graphs of small order. The \emph{octahedral graph} is $K_{2,2,2}$, and two of its vertices are \emph{opposite} if they are nonadjacent. The \emph{pentagonal bipyramid} consists of a cycle of length five and two nonadjacent vertices, called its \emph{poles}, each adjacent to all five vertices of the cycle. Lan, Shi and Song~\cite{LSS} list all plane triangulations of orders five, six and seven. There are two plane triangulations of order six, namely the octahedral graph and a graph with exactly two vertices of degree three, which are nonadjacent. The pentagonal bipyramid is the only plane triangulation of order seven with minimum degree at least four. Recall also that every planar graph of order at least three is a spanning subgraph of a plane triangulation~\cite[Proposition~4.2.8]{Diestel}.

\begin{lemma}\label{small-planar-list}
Let $J$ be a planar graph.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $J$ has order six and its vertices of degree less than four are pairwise adjacent, then $J$ is the octahedral graph.
\item If $J$ has order seven and minimum degree at least four, then $J$ is the pentagonal bipyramid.
\end{enumerate}
\end{lemma}
\begin{proof}
Add edges to $J$ to obtain a plane triangulation $J'$. In (i), every vertex of degree three in $J'$ has degree less than four in $J$, so these vertices are pairwise adjacent. By the list above, $J'$ is the octahedral graph, which is $4$-regular. Hence every added edge joins two vertices of degree less than four in $J$. Such vertices are already adjacent in $J$, so $J=J'$. In (ii), $J'$ has minimum degree at least four and is therefore the pentagonal bipyramid. Every edge of $J'$ has an end of degree four in $J'$, so no edge was added and $J=J'$.
\end{proof}

A graph is \emph{outerplanar} if it has a plane embedding with all vertices on the outer face. Every outerplanar graph with at least four vertices has at least two vertices of degree at most two. To see this, add edges until the outer face is bounded by a Hamiltonian cycle and every bounded face is a triangle, and consider two leaves of the tree formed by these triangles (see also Jao and West~\cite{JW}).

To control the intersections of small separations we use a result of Hamidoune~\cite{Ham} on atoms of relations, which we state for graphs.

\begin{lemma}[\cite{Ham}]\label{hamidoune}
Let $J$ be a graph and let $\mathcal F$ be the family of all sets $X\subseteq V(J)$ with $|X|\ge2$ and $|V(J)\setminus(X\cup N_J(X))|\ge2$. Suppose that $\mathcal F$ is nonempty, let $\kappa$ be the minimum of $|N_J(X)|$ over $X\in\mathcal F$, and let $\mathcal F_0$ be the family of all $X\in\mathcal F$ with $|N_J(X)|=\kappa$. If $A$ is a member of $\mathcal F_0$ of minimum size and $F\in\mathcal F_0$ satisfies $|A\cap F|\ge2$, then $A\subseteq F$.
\end{lemma}

Lemma~\ref{hamidoune} is the case $k=2$ of~\cite[Theorem~4.3]{Ham}, applied to the relation on $V(J)$ in which every vertex is related to itself and to its neighbors. The members of $\mathcal F_0$ are the $2$-fragments of this relation and those of minimum size are its $2$-atoms. The relation is symmetric, so the condition in~\cite{Ham} comparing the sizes of the atoms of the relation and of its reverse is satisfied.

The last known result that we need is a theorem of Kleitman~\cite{Kleitman} on drawings of $K_{3,3}$ (see also Fulek and Kyn\v{c}l~\cite{FK}). A drawing of a graph in the plane is \emph{in general position} if it has finitely many crossings, each of which is a transversal crossing of exactly two edges, and no edge crosses itself or passes through a vertex. Two edges are \emph{independent} if they have no common end.

\begin{lemma}[\cite{Kleitman}]\label{parity}
In every drawing of $K_{3,3}$ in the plane in general position, the number of crossings between independent edges is odd.
\end{lemma}

We now derive from Lemmas~\ref{linkless} and~\ref{parity} the parity lemma described in the introduction. Recall that the linking number of two disjoint oriented closed curves in $\mathbb R^3$ can be computed from a regular projection as the sum of the signs of the crossings at which the first curve passes over the second (see, for example, Chmutov, Duzhin and Mostovoy~\cite{CDM}). In particular, its parity is the parity of the number of these crossings. Let $u,v$ be distinct vertices of a graph $L$ with four distinct common neighbors $a,b,c,d$, and let $H=L-\{u,v\}$. A \emph{pairing} of $a,b,c,d$ is a partition of $\{a,b,c,d\}$ into two pairs. A pairing is \emph{realized} in $H$ if there are two disjoint paths in $H$ such that each path joins the two vertices of one of the pairs.

\begin{lemma}\label{pairing}
Suppose that $L$ is linklessly embeddable and that some component of $H-\{a,b,c,d\}$ sees all four vertices $a,b,c,d$. Then at least one of the three pairings of $a,b,c,d$ is not realized in $H$.
\end{lemma}
\begin{proof}
The idea is to express the realization of a pairing as a linear equation over the field $\ff$ of two elements in quantities that depend only on a fixed embedding of $L$ and on four fixed auxiliary paths. The sum of the three equations will contradict Lemma~\ref{parity}.

We first choose the auxiliary paths. Let $M$ be a component of $H-\{a,b,c,d\}$ that sees $a,b,c,d$. Attach $b,c,d$ as leaves to a spanning tree of $M$, using one edge for each of the three vertices. The minimal subtree containing these three leaves has a unique vertex $z$ of degree three. For $i\in\{b,c,d\}$ let $P_i$ be the path in this subtree from $i$ to $z$. The paths $P_b,P_c,P_d$ meet only at $z$. Let $P_a$ be any path from $a$ to $z$ all of whose vertices other than $a$ lie in $M$.

Next we fix a piecewise linear embedding of $L$ as in Lemma~\ref{linkless}(ii) and a regular projection of it to the plane. For two sets $X,Y$ of edges of $L$ such that no end of an edge in $X$ is an end of an edge in $Y$, let $B(X,Y)\in\ff$ be the parity of the number of crossings at which an edge of $X$ passes over an edge of $Y$. We identify subgraphs with their edge sets and write $+$ for the symmetric difference. Then $B$ is bilinear over $\ff$ wherever it is defined. For two disjoint cycles $C,D$ of $L$, the parity of their linking number is $B(C,D)$. By the choice of the embedding,
\begin{equation}\label{even-link}
 B(C,D)=0\qquad\text{for all disjoint cycles $C,D$ of $L$.}
\end{equation}

For $i\in\{a,b,c,d\}$ let $U_i$ and $V_i$ be the edges $ui$ and $vi$, and let $K_i=U_i+V_i$. For distinct $i,j\in\{a,b,c,d\}$ let $U_{ij}=U_i+U_j$, $V_{ij}=V_i+V_j$ and $K_{ij}=K_i+K_j$, and define
\[
 r_{ij}=B(U_i,V_j)+B(V_i,U_j)+B(P_i,K_j)+B(K_i,P_j).
\]
We claim that if the pairing with pairs $\{i,j\}$ and $\{p,q\}$ is realized in $H$, then
\begin{equation}\label{pairing-eq}
 r_{ip}+r_{iq}+r_{jp}+r_{jq}=0.
\end{equation}
To prove the claim, let $P,Q$ be disjoint paths in $H$ such that $P$ joins $i$ to $j$ and $Q$ joins $p$ to $q$. Then $P+U_{ij}$ and $Q+V_{pq}$ are disjoint cycles, and so are $P+V_{ij}$ and $Q+U_{pq}$. By~\eqref{even-link},
\[
 B(P+U_{ij},Q+V_{pq})=B(P+V_{ij},Q+U_{pq})=0.
\]
Expanding both terms and adding, we see that the two copies of $B(P,Q)$ cancel and that
\begin{equation}\label{pairing-mid}
 B(U_{ij},V_{pq})+B(V_{ij},U_{pq})+B(P,K_{pq})+B(K_{ij},Q)=0.
\end{equation}
The subgraph $P+P_i+P_j$ has all degrees even and is disjoint from the four-cycle $K_{pq}$. It is therefore an edge-disjoint union of cycles disjoint from $K_{pq}$, and~\eqref{even-link} gives $B(P,K_{pq})=B(P_i+P_j,K_{pq})$. Similarly, $B(K_{ij},Q)=B(K_{ij},P_p+P_q)$. Note that these two substitutions do not require the paths $P_a,P_b,P_c,P_d$ to be pairwise disjoint. Substituting in~\eqref{pairing-mid} and expanding by bilinearity gives~\eqref{pairing-eq}.

Suppose now that all three pairings are realized in $H$. Adding the three instances of~\eqref{pairing-eq}, we find that each of $r_{ab},r_{ac},r_{ad}$ occurs twice, and hence
\begin{equation}\label{pairing-sum}
 (r_{bc}+r_{cb})+(r_{bd}+r_{db})+(r_{cd}+r_{dc})=0.
\end{equation}
The paths $U_i,V_i,P_i$ with $i\in\{b,c,d\}$ form a subdivision of $K_{3,3}$ with parts $\{u,v,z\}$ and $\{b,c,d\}$. For distinct $i,j\in\{b,c,d\}$, the sum $r_{ij}+r_{ji}$ is the parity of the number of crossings between a path ending at $i$ and a path ending at $j$ that start at different vertices of $\{u,v,z\}$, regardless of which path passes over the other. Thus the left-hand side of~\eqref{pairing-sum} is the parity of the number of crossings between independent edges in the drawing of $K_{3,3}$ obtained by suppressing the subdivision vertices. If an edge of this drawing crosses itself, we smooth the crossing locally so that the edge remains a single arc, which does not affect the crossings with other edges. Now~\eqref{pairing-sum} contradicts Lemma~\ref{parity}.
\end{proof}

\section{A minimal counterexample}\label{counter}

For a graph $J$, we define its \emph{potential} by
\[
 D(J)=3|E(J)|-t(J)-9|V(J)|+27.
\]
Theorem~\ref{main} states that $D(J)\le0$ for every linklessly embeddable graph $J$ of order at least seven. Suppose that the theorem is false. Throughout the rest of the paper, $G$ denotes a counterexample with $n=|V(G)|$ minimum and, subject to this, with $m=|E(G)|$ minimum. Since $D(G)$ is an integer, we have $D(G)\ge1$. By Lemma~\ref{linkless} and the choice of $G$, every proper minor $J$ of $G$ of order at least seven satisfies $D(J)\le0$. By Lemma~\ref{apex}, $G$ is not apex.

We omit the subscript $G$ and write $N(x)$, $N[x]$, $d(x)$, $e(X)$ and $e(X,Y)$. For distinct vertices $x,y$ of $G$ let $\lambda_{xy}=|N(x)\cap N(y)|$. For an edge $e=xy$ let $C_e=N(x)\cap N(y)$ and $c_e=|C_e|$, so that $c_e$ is the number of triangles containing $e$. In subscripts referring to an edge we use $xy$ and $e$ interchangeably. The number of triangles containing a vertex $x$ is $h_x=e(N(x))$.

In this section we derive the basic properties of $G$. They follow from comparing $D(G)$ with the potential of a proper minor, except in a few cases in which the minor has fewer than seven vertices. For these cases we use the following identity. Let $J$ be a graph with $p$ vertices and $q$ edges, write $d_z=d_J(z)$, and let $w(J)$ be the number of sets of three vertices of $J$ that span exactly one edge. For an edge $xy$ of $J$, the number of vertices adjacent to neither $x$ nor $y$ is $p-d_x-d_y+|N_J(x)\cap N_J(y)|$. Summing over all edges gives $w(J)=pq-\sum_z d_z^2+3t(J)$, an identity that appears, for instance, in the work of Bollob\'as and Nikiforov~\cite{BN}. Since $2q=\sum_z d_z$, it follows that
\begin{equation}\label{degree-square}
 3D(J)+w(J)=\sum_{z\in V(J)} d_z\Bigl(\frac{p+9}{2}-d_z\Bigr)-27(p-3).
\end{equation}

\begin{lemma}\label{initial}
We have $n\ge8$ and $1\le D(G)\le3$. For every edge $e$ and every vertex $x$ of $G$,
\begin{equation}\label{local}
 c_e\le3-D(G)\le2\qquad\text{and}\qquad h_x\le3d(x)-9-D(G).
\end{equation}
In particular, every vertex has degree at least four, and the neighbors of a vertex of degree four induce at most two edges.
\end{lemma}
\begin{proof}
We first show that every graph $J$ of order seven satisfies $D(J)\le0$, which gives $n\ge8$. For $p=7$ the right-hand side of~\eqref{degree-square} equals $4-\sum_z(d_z-4)^2$. Suppose that $D(J)>0$. Then $\sum_z(d_z-4)^2\le1$. This sum has the same parity as $\sum_z d_z$, which is even, so it is zero. Thus $J$ is $4$-regular, and~\eqref{degree-square} gives $D(J)=1$ and $w(J)=1$. The complement of $J$ is $2$-regular, and $w(J)$ is the number of induced paths on three vertices in the complement. Every component of the complement is a cycle. A cycle of length at least four contains one such path for each of its vertices and a triangle contains none, so $w(J)\ne1$, a contradiction.

Since $n\ge8$, the graphs $G-e$ and $G-x$ are proper minors of $G$ of order at least seven. Hence
\[
 0\ge D(G-e)=D(G)+c_e-3\qquad\text{and}\qquad
 0\ge D(G-x)=D(G)+9-3d(x)+h_x,
\]
which gives~\eqref{local}. The graph $G$ has an edge, since an edgeless graph of order at least eight has negative potential. Therefore $D(G)\le3$. The last assertion follows from $h_x\ge0$ and $D(G)\ge1$.
\end{proof}

We next consider the contraction of an edge $e=uv$. Let
\[
 A_e=N(u)\setminus N[v]\qquad\text{and}\qquad B_e=N(v)\setminus N[u],
\]
and let $F_e$ be the bipartite graph with parts $A_e,B_e$ whose edges are all the edges of $G$ between $A_e$ and $B_e$. Let $p_e$ be the number of nonisolated vertices of $F_e$ and let $q_e=|E(F_e)|$. Each edge of $F_e$ is opposite $e$ in a unique induced four-cycle of $G$, and every induced four-cycle through $e$ arises in this way. For $z\in A_e$ let $\gamma_z=c_{uz}$, and for $z\in B_e$ let $\gamma_z=c_{vz}$.

\begin{lemma}\label{contract}
For each edge $e=uv$ of $G$, let $s_e=D(G)-D(G/e)$. Then
\begin{equation}\label{q-bound}
 s_e=q_e-6+2c_e-e(C_e)\ge D(G)\ge1.
\end{equation}
Moreover, for every $T\subseteq A_e\cup B_e$,
\begin{equation}\label{spokes}
 \sum_{z\in T}\bigl(d_{F_e}(z)+\gamma_z-3\bigr)-e(T)\le s_e-D(G).
\end{equation}
In particular, if $s_e=1$, then $d_{F_e}(z)+\gamma_z\le3$ for every $z\in A_e\cup B_e$.
\end{lemma}
\begin{proof}
Contracting $e$ removes one vertex and $1+c_e$ edges. The $c_e$ triangles containing $e$ disappear. For each edge of $G[C_e]$, the two triangles formed with $u$ and with $v$ become one. Each edge of $F_e$ gives a new triangle, and no other triangle is created or lost. Hence
\[
 t(G/e)=t(G)-c_e-e(C_e)+q_e,
\]
and the equality in~\eqref{q-bound} follows. Since $G/e$ is a proper minor of order $n-1\ge7$, we have $D(G/e)\le0$, which gives the inequality.

For~\eqref{spokes}, let $x$ be the vertex of $G/e$ obtained from $u$ and $v$. For $z\in A_e\cup B_e$, the edge $xz$ lies in exactly $d_{F_e}(z)+\gamma_z$ triangles of $G/e$. Delete from $G/e$ all edges $xz$ with $z\in T$. A triangle of $G/e$ contains two of the deleted edges precisely when it consists of $x$ and the ends of an edge of $G[T]$. Hence the deletion increases the potential by the left-hand side of~\eqref{spokes}. The resulting graph is a proper minor of $G$ of order $n-1$, so its potential is at most zero, and~\eqref{spokes} follows from $D(G/e)=D(G)-s_e$. The last assertion is the case $T=\{z\}$.
\end{proof}

We call an edge $e$ \emph{tight} if $s_e=1$. For the analysis of vertices of degree four we need a variant of~\eqref{spokes} in which only some of the edges created by the contraction are retained. Let $e=uv$ and $T\subseteq A_e$, and consider the graph obtained from $G-u$ by adding the edges $vz$ with $z\in T$. This graph is a subgraph of $G/e$, and hence a proper minor of $G$ of order $n-1$. For $z\in T$ let $b_{vz}=|(N(v)\cap N(z))\setminus N[u]|$. A triangle that contains exactly one new edge $vz$ has its third vertex either outside $N[u]$ or in $C_e$, and there are $\sum_{z\in T}b_{vz}$ triangles of the first kind and $e(T,C_e)$ of the second. The triangles containing two new edges correspond to the edges of $G[T]$. Comparing the potential of this graph with $D(G-u)=D(G)+9-3d(u)+h_u$ yields
\begin{equation}\label{partial}
 3|T|-\sum_{z\in T}b_{vz}-e(T,C_e)-e(T)
 \le 3d(u)-9-h_u-D(G).
\end{equation}

We now turn to separations. A \emph{separation of order $k$} of $G$ is an ordered partition $(X,R,Y)$ of $V(G)$ such that $X$ and $Y$ are nonempty, $e(X,Y)=0$ and $|R|=k$. We call $R$ the \emph{cut} and $X,Y$ the \emph{sides} of the separation, and we also say that $R$ is a \emph{cut of order $k$}. A separation is \emph{nontrivial} if both sides have at least two vertices. For disjoint sets $X,R\subseteq V(G)$ let
\[
 g_R(X)=D(G[X\cup R])-D(G[R]).
\]
No edge and no triangle of $G$ meets both sides of a separation $(X,R,Y)$, so
\begin{equation}\label{cut-sum}
 D(G)=D(G[R])+g_R(X)+g_R(Y).
\end{equation}
The next lemma shows that every cut has negative potential, even when a side together with the cut has fewer than seven vertices. The proof of part~(iii) adapts an argument from the proof of~\cite[Lemma~3.6]{MT}.

\begin{lemma}\label{separator}
For every separation $(X,R,Y)$ of $G$,
\begin{equation}\label{cut-ineq}
 D(G[X\cup R])\le0,\qquad D(G[Y\cup R])\le0\qquad\text{and}\qquad D(G[R])<0.
\end{equation}
Consequently, the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G$ is $4$-connected.
\item No cut of order four induces a connected graph, and no cut of order five induces a graph with a spanning subgraph isomorphic to $K_{2,3}$. In particular, for every subgraph of $G$ isomorphic to $K_{2,2}$ or $K_{2,3}$, deleting its vertices from $G$ leaves a connected graph.
\item $G$ contains no subgraph isomorphic to $K_{3,3}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $J=G[X\cup R]$. We first show that $D(J)\le0$. Every vertex of $X$ has all its neighbors in $J$, so $|V(J)|\ge5$ by Lemma~\ref{initial}. If $|V(J)|\ge7$, then $D(J)\le0$ by the minimality of $G$. If $|V(J)|=5$, then a vertex of $X$ has degree four in $G$ and is adjacent to all other vertices of $J$. Its neighborhood spans at most two edges by Lemma~\ref{initial}, so $|E(J)|\le6$ and $D(J)\le0$.

Suppose that $|V(J)|=6$ and $D(J)>0$. For $p=6$ each summand in~\eqref{degree-square} is at most $14$, with equality only if $d_z=4$. Thus $3D(J)+w(J)\le6\cdot14-81=3$, so $J$ is $4$-regular. Then the complement of $J$ is a perfect matching, and every neighborhood in $J$ induces a four-cycle. Hence each $x\in X$ satisfies $d(x)=4$ and $h_x=4$, contrary to Lemma~\ref{initial}. This proves the first inequality in~\eqref{cut-ineq}. The second follows by symmetry, and the third follows from~\eqref{cut-sum} and $D(G)>0$.

We next record which small graphs have nonnegative potential. If $|V(J)|\le3$, then $27-9|V(J)|\ge0$ and each edge of $J$ lies in at most one triangle, so $D(J)\ge0$. Adding an edge to a graph on at most five vertices creates at most three triangles and therefore does not decrease the potential. Every tree on four vertices has potential zero, and $D(K_{2,3})=0$. Hence every connected graph on four vertices and every graph on five vertices with a spanning subgraph isomorphic to $K_{2,3}$ has nonnegative potential. By the third inequality in~\eqref{cut-ineq}, no cut of $G$ induces such a graph or has order at most three. Since $n\ge8$, this proves (i) and (ii).

For (iii), suppose that $G$ has a subgraph $K$ isomorphic to $K_{3,3}$, and let $M$ be the vertex set of a component of $G-V(K)$. If $N(M)\ne V(K)$, then $N(M)$ is a cut, so $|N(M)|\in\{4,5\}$ by (i). Four vertices of $K$ span a $K_{1,3}$ or a $K_{2,2}$ in $K$, and five vertices span a $K_{2,3}$. This contradicts (ii). Hence $N(M)=V(K)$, and contracting $M$ gives a $K_{1,3,3}$ minor, contrary to Lemma~\ref{linkless}.
\end{proof}

Lemma~\ref{separator} restricts the graphs $F_e$ and the vertices of small degree as follows.

\begin{lemma}\label{fe-basic}
The following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every edge $e$ of $G$, the graph $F_e$ contains no four-cycle.
\item No two vertices of degree four are adjacent.
\item An edge joining a vertex of degree four to a vertex of degree five lies in no triangle.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $e=uv$. The vertices of a four-cycle of $F_e$ together with $u$ and $v$ would span a $K_{3,3}$ subgraph, contrary to Lemma~\ref{separator}. This proves (i). Recall that $q_e\ge7-2c_e$ by~\eqref{q-bound}, and that the parts of $F_e$ have sizes $d(u)-1-c_e$ and $d(v)-1-c_e$. A bipartite graph with no four-cycle has at most six edges if its parts have size three, at most four edges if its parts have sizes two and three, and at most $3$, $2$, $1$ edges if its parts have sizes $2$ and $2$, $1$ and $2$, $1$ and $1$, respectively. If $d(u)=d(v)=4$, then for $c_e=0,1,2$ both parts have size $3,2,1$ and $F_e$ has at least $7,5,3$ edges, which is impossible. If $d(u)=4$ and $d(v)=5$, then for $c_e=1,2$ the parts have sizes $2$ and $3$ or $1$ and $2$, and $F_e$ has at least $5$ or $3$ edges, which is again impossible.
\end{proof}

To apply Lemma~\ref{pairing} to four common neighbors of two vertices of $G$, we need a component that sees all four. The next lemma provides it.

\begin{lemma}\label{deletecommon}
Let $x,y$ be distinct vertices of $G$ and let $S=N(x)\cap N(y)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $T\subseteq S$, the graph $G-(\{x,y\}\cup T)$ has at most one component.
\item If $|S|\ge4$, then every vertex of $S$ has a neighbor outside $S\cup\{x,y\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose that (i) fails, and choose a minimal set $T\subseteq S$ for which $G-(\{x,y\}\cup T)$ has at least two components. By Lemma~\ref{separator}, $|T|\ge4$. By the minimality of $T$, restoring any vertex of $T$ leaves a connected graph, so every component of $G-(\{x,y\}\cup T)$ sees $T$. Contracting two of the components to single vertices and taking these two vertices, $x$, $y$ and any four vertices of $T$ gives a $K_{4,4}$ minor, contrary to Lemma~\ref{linkless}.

For (ii), suppose that $|S|\ge4$. Then $xy\notin E(G)$ by~\eqref{local}. Let $i\in S$. The neighbors of $i$ in $S$ are common neighbors of $x$ and $i$, so there are at most two of them. If $i$ has no neighbor outside $S\cup\{x,y\}$, then $i$ has degree four and exactly two neighbors in $S$. Both are adjacent to $x$ and to $y$, so $h_i\ge4$, contrary to Lemma~\ref{initial}.
\end{proof}

We combine these lemmas to treat a vertex of small degree whose neighborhood is contained in the neighborhood of another vertex.

\begin{lemma}\label{contained}
Let $x,y$ be distinct vertices of $G$ with $4\le d(x)\le5$ and $N(x)\subseteq N(y)$. Then $G$ has a nontrivial separation of order four, and $N(x)\ne N(y)$.
\end{lemma}
\begin{proof}
Let $S=N(x)$ and $H=G-\{x,y\}$. By Lemma~\ref{deletecommon}, any four vertices of $S$ satisfy the hypothesis of Lemma~\ref{pairing} with $L=G$, so at least one of their pairings is not realized in $H$. We use this fact twice. It first bounds the number of pairs of vertices of $S$ with a common neighbor outside $S\cup\{x,y\}$, and then it provides the cut.

For distinct $i,j\in S$ let
\[
 W_{ij}=(N(i)\cap N(j))\setminus(S\cup\{x,y\}),
\]
and call the pair $ij$ \emph{close} if $ij\in E(G)$ or $W_{ij}\ne\varnothing$. If $ij$ is close and $p,q$ are distinct vertices of $S\setminus\{i,j\}$, then the pairing with pairs $\{i,j\}$ and $\{p,q\}$ is realized in $H$. Indeed, if $ij\in E(G)$, we use the edge $ij$ and a path from $p$ to $q$ in $H-\{i,j\}$, which exists by Lemma~\ref{deletecommon}. Otherwise we take $w\in W_{ij}$ and use the path $iwj$ and a path from $p$ to $q$ in $G-\{i,j,x,y,w\}$. This graph is connected by Lemma~\ref{separator}, since $\{i,j\}$ and $\{x,y,w\}$ are the parts of a $K_{2,3}$ subgraph. It follows that each $i\in S$ lies in at most two close pairs. Otherwise $i$ and three vertices $j$ for which $ij$ is close would have all three of their pairings realized in $H$.

Fix $i\in S$ and write $c=c_{xi}$. The parts of $F_{xi}$ are $S\setminus N[i]$ and $N(i)\setminus N[x]$. The second part contains $y$, which is adjacent to every vertex of the first part, and for $j\in S\setminus N[i]$ the other neighbors of $j$ in the second part are the vertices of $W_{ij}$. Hence~\eqref{q-bound} gives
\[
 7-2c\le q_{xi}=d(x)-1-c+\sum_{j\in S\setminus N[i]}|W_{ij}|.
\]
The vertex $i$ has exactly $c$ neighbors in $S$, so at most $2-c$ summands are nonzero. If each of them is at most one, the right-hand side is at most $d(x)+1-2c<7-2c$. Therefore we can choose $j$ with $|W_{ij}|\ge2$.

We claim that $H-\{i,j\}$ does not contain two disjoint paths from $W_{ij}$ to $S\setminus\{i,j\}$. Suppose that such paths exist, and let $p,q$ be their ends in $S\setminus\{i,j\}$. Attaching $i$ and $j$ to the initial vertices of the two paths, in the two possible ways, realizes the two pairings of $i,j,p,q$ in which $i$ and $j$ lie in different pairs. The third pairing is realized since $ij$ is close, a contradiction. This proves the claim. The graph $H-\{i,j\}$ is connected by Lemma~\ref{deletecommon}, so by Menger's theorem it has a vertex $z$ that meets every path from $W_{ij}$ to $S\setminus\{i,j\}$. If $z\in S\setminus\{i,j\}$, then $H-\{i,j,z\}$ is connected by Lemma~\ref{deletecommon}. If $z\in W_{ij}$, then $H-\{i,j,z\}$ is connected by Lemma~\ref{separator}. In both cases this graph contains a vertex of $W_{ij}$ and a vertex of $S\setminus\{i,j\}$, which is impossible. Hence $z\notin S\cup W_{ij}$.

Consequently, no component of $G-\{x,y,i,j,z\}$ meets both $W_{ij}$ and $S\setminus\{i,j\}$, and each of these two sets has at least two vertices. Since $N(x)=S$, the same holds for $G-\{y,i,j,z\}$, in which $x$ lies in a component meeting $S\setminus\{i,j\}$. Thus $\{y,i,j,z\}$ is the cut of a nontrivial separation of order four. If $N(y)=N(x)$, the same argument applies to $G-\{i,j,z\}$, contrary to the $4$-connectivity of $G$.
\end{proof}

\section{Cuts of order four and vertices of degree four}\label{fourcut}

In this section we prove that $G$ is $5$-connected. We first show that every cut of order four isolates a vertex, and then that $G$ has no vertex of degree four. Several lemmas are stated for cuts of order $k\in\{4,5\}$, since they will be used again in Section~\ref{five}.

We begin with the structure of the graphs $F_e$. For an edge $e=uv$, each vertex of $F_e$ is adjacent to exactly one of $u,v$, and these adjacencies alternate along every cycle of $F_e$.

\begin{lemma}\label{alternating}
Let $e=uv$ be an edge of $G$ such that $F_e$ contains a cycle $C$. Then no component of $G-(V(C)\cup\{u,v\})$ sees both $u$ and $v$. Moreover, $c_e=0$ and the graph obtained from $F_e$ by deleting its isolated vertices consists of the cycle $C$ and some vertices of degree one adjacent to vertices of $C$. In particular, $p_e=q_e$.
\end{lemma}
\begin{proof}
The cycle $C$ has even length, and its length is at least six by Lemma~\ref{fe-basic}. To prove the first assertion, suppose that a component $Q$ of $G-(V(C)\cup\{u,v\})$ sees both $u$ and $v$, and let $T=N(Q)\cap V(C)$. We will find a $P_7$ minor. Since $N(Q)=T\cup\{u,v\}$ is a cut, $|T|\ge2$ by the $4$-connectivity of $G$. If $|T|=2$, then $G[N(Q)]$ contains the edge $uv$ and an edge from each vertex of $T$ to $\{u,v\}$, so it is connected. If $T$ consists of three consecutive vertices of $C$, then $uv$, the three edges from $T$ to $\{u,v\}$ and the two edges of $C$ between vertices of $T$ form a spanning $K_{2,3}$ subgraph of $G[N(Q)]$. Both cases contradict Lemma~\ref{separator}.

Hence we can choose a set $T'$ of three vertices of $T$ that are not consecutive on $C$. This is immediate if $|T|=3$. If $|T|\ge4$, it suffices to find two vertices of $T$ at distance at least three on $C$. Suppose that four vertices of $T$ are pairwise at distance at most two. Relative to one of them, the other three occupy three of the positions $-2,-1,1,2$ along $C$, and any three of these positions include two that differ by three, a contradiction.

The vertices of $T'$ divide $C$ into three paths, whose lengths sum to $|V(C)|$. Either all three lengths are even, or exactly two are odd, and in the latter case one of the odd lengths is at least three by the choice of $T'$. We shorten each of the three paths by contracting an even number of its consecutive internal vertices into its initial vertex, and we keep for the resulting vertex only the adjacency of the initial vertex to $u$ or $v$. In the first case we shorten each path to length two. In the second case we shorten an odd path of length at least three to length three, the other odd path to length one and the even path to length two. The adjacencies to $u$ and $v$ still alternate along the resulting cycle of length six. We number its vertices $0,1,\ldots,5$ in order and contract $Q$ to a vertex $z$. Up to rotation, reflection and the interchange of $u$ and $v$, the even vertices are adjacent to $u$, the odd vertices are adjacent to $v$, and $T'$ is $\{0,1,3\}$ or $\{0,2,4\}$. If $T'=\{0,1,3\}$, contract $\{4,5,0\}$ to a vertex $w$. Then $w,v,z$ form a triangle, and each of $w,v,z,2$ is adjacent to all of $1,3,u$. If $T'=\{0,2,4\}$, contract $\{5,0,1\}$ to a vertex $w$. Then $w,u,z$ form a triangle, and each of $w,u,z,3$ is adjacent to all of $2,4,v$. In both cases we obtain a $P_7$ minor, contrary to Lemma~\ref{linkless}.

For the remaining assertions, let $C'$ be a shortest cycle of $F_e$. A common neighbor of $u$ and $v$, or an edge of $F_e$ with both ends outside $C'$, would lie in a component of $G-(V(C')\cup\{u,v\})$ that sees both $u$ and $v$. Hence $c_e=0$ and every edge of $F_e$ has an end on $C'$. The cycle $C'$ has no chord. If a vertex outside $C'$ had two neighbors on $C'$, then the shorter path of $C'$ between them and the two edges to these neighbors would form a cycle of length at most $|V(C')|/2+2<|V(C')|$. Thus every nonisolated vertex of $F_e$ outside $C'$ has degree one and its neighbor lies on $C'$. In particular $C'$ is the only cycle of $F_e$, so $C=C'$.
\end{proof}

Let $e=uv$ be an edge of $G$. By~\eqref{q-bound}, $q_e\ge7-2c_e>0$, and if $F_e$ is a forest then $p_e\ge q_e+1$. The set $N(u)\cup N(v)$ contains $u$, $v$, the $c_e$ common neighbors of $u$ and $v$ and the $p_e$ nonisolated vertices of $F_e$. Together with Lemma~\ref{alternating} this gives
\begin{equation}\label{small-side}
 |N(u)\cup N(v)|\ge 2+c_e+p_e\ge
 \begin{cases}
  3+c_e+q_e\ge10-c_e & \text{if $F_e$ is a forest},\\
  2+q_e\ge9 & \text{otherwise}.
 \end{cases}
\end{equation}
In particular, $|N(u)\cup N(v)|\ge8$. We also record the cases in which this bound is nearly attained. If $c_e=0$, then $|N(u)\cup N(v)|\ge9$. If $|N(u)\cup N(v)|=8$, then all inequalities in the first line of~\eqref{small-side} are equalities, so
\begin{equation}\label{eight}
 c_e=2,\qquad q_e=3,\qquad s_e=1\qquad\text{and}\qquad d(u)+d(v)=10.
\end{equation}
If $|N(u)\cup N(v)|=9$ and $c_e=1$, then similarly $q_e=5$ and $s_e=1$. We apply these bounds to edges on a small side of a separation.

\begin{lemma}\label{two-sides}
Let $k\in\{4,5\}$, suppose that $G$ is $k$-connected, and let $R$ be a cut of order $k$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The graph $G-R$ has exactly two components, each of which sees $R$. Each component with more than one vertex has at least four vertices.
\item If $(X,R,Y)$ is a nontrivial separation, then $X$ does not contain two disjoint connected sets each of which sees $R$.
\end{enumerate}
\end{lemma}
\begin{proof}
Every component of $G-R$ sees $R$, since $G$ is $k$-connected. We first note that if there are three pairwise disjoint connected sets outside $R$ each of which sees $R$, then $G[R]$ is triangle-free. Otherwise, contracting these sets and taking a triangle of $G[R]$ and a fourth vertex of $R$ would give a $P_7$ minor. Let $h=e(R)$ and $\mu=3k-9-h$. A vertex adjacent to all vertices of $R$ and to no other vertex contributes $\mu$ to the potential, in the sense that $g_R(X)=\mu$ if $X$ consists of such a vertex. If $G[R]$ is triangle-free, then $D(G[R])=-3\mu$.

Suppose that $G-R$ has at least three components, and let $X_1,X_2,X_3$ be the vertex sets of three of them. By Lemma~\ref{contained}, no two vertices of $G$ of degree $k$ have the same neighborhood, so at most one of the three sets is a single vertex. Fix $i\in\{1,2,3\}$ and contract each of the other two sets to a vertex. The resulting graph is a proper minor of $G$ of order at least seven, so its potential is at most zero. Since $G[R]$ is triangle-free, this gives $g_R(X_i)\le3\mu-2\mu=\mu$. If $G-R$ has exactly three components, then summing over $i$ as in~\eqref{cut-sum} gives $D(G)\le-3\mu+3\mu=0$, a contradiction. If $G-R$ has at least four components, then contracting four of them gives a $K_{4,4}$ minor, contrary to Lemma~\ref{linkless}. Hence $G-R$ has exactly two components.

Let $X$ be the vertex set of a component of $G-R$ with $2\le|X|\le3$, and let $e=uv$ be an edge of $G[X]$. Then $N(u)\cup N(v)\subseteq X\cup R$, so $|N(u)\cup N(v)|\le|X|+k$. By~\eqref{small-side}, this is impossible unless $k=5$ and $|X|=3$. In that case $|N(u)\cup N(v)|=8$ and~\eqref{eight} holds for every edge of $G[X]$. Since $G$ is $5$-connected and $G[X]$ is connected, all three vertices of $X$ have degree five in $G$, and every edge of $G[X]$ is tight and lies in two triangles. If $G[X]$ is a triangle, then each vertex of $X$ has three neighbors in $R$, and any two vertices of $X$ have exactly one common neighbor in $R$. Then $R$ contains at least $3\cdot3-3=6$ vertices, a contradiction. Hence $G[X]$ is a path $uvw$. The vertex $v$ has three neighbors in $R$ and $u$ has four, exactly two of which are adjacent to $v$. Thus $u$ is adjacent to both vertices of $R\setminus N(v)$, and so is $w$. These two vertices lie in $A_{uv}$ and $w$ lies in $B_{uv}$, so $d_{F_{uv}}(w)\ge2$. Since $\gamma_w=c_{vw}=2$ and $uv$ is tight, this contradicts Lemma~\ref{contract}. This proves (i).

For (ii), suppose that $(X,R,Y)$ is a nontrivial separation and that $X$ contains two disjoint connected sets $X_1,X_2$ each of which sees $R$. By (i), $X$ and $Y$ are the vertex sets of the two components of $G-R$, each has at least four vertices, and $Y$ sees $R$. The sets $X_1,X_2,Y$ show that $G[R]$ is triangle-free, so $D(G[R])=-3\mu$. Contracting $Y$ to a vertex gives a proper minor of order at least seven, and hence $g_R(X)\le2\mu$. Next, consider the graph obtained from $G[X_1\cup X_2\cup R\cup Y]$ by contracting each of $X_1$ and $X_2$ to a vertex and deleting the edge between the two new vertices if it is present. This is again a proper minor of order at least seven, and hence $g_R(Y)\le\mu$. Now~\eqref{cut-sum} gives $D(G)\le-3\mu+2\mu+\mu=0$, a contradiction.
\end{proof}

For a cut of order four we can also exclude a side with exactly four vertices.

\begin{lemma}\label{four-size}
Both sides of every nontrivial separation of order four have at least five vertices.
\end{lemma}
\begin{proof}
Suppose that $(X,R,Y)$ is a nontrivial separation of order four with $|X|\le4$. Then $|X|=4$ by Lemma~\ref{two-sides}. For every edge $uv$ of $G[X]$ we have $N(u)\cup N(v)\subseteq X\cup R$, so $N(u)\cup N(v)=X\cup R$ by~\eqref{small-side}, and~\eqref{eight} holds. In particular $\{u,v\}$ sees $R$. By Lemma~\ref{two-sides}, $G[X]$ has no two disjoint edges. Since $G[X]$ is connected, it is a star. Let $s$ be its center. Each leaf of the star has degree at most five in $G$, so $d(s)\in\{5,6\}$ by~\eqref{eight}. If $d(s)=5$, then every leaf has degree five and sees $R$, and two leaves contradict Lemma~\ref{two-sides}.

Hence $d(s)=6$ and every leaf has degree four. Let $P$ be the set of the three neighbors of $s$ in $R$, and let $r$ be the remaining vertex of $R$. Each leaf $y$ is adjacent to $r$ and to exactly two vertices of $P$, since $\{s,y\}$ sees $R$. For every $i\in P$, at most two leaves are adjacent to $i$, since $c_{si}\le2$. As there are six edges between the leaves and $P$, each $i\in P$ is adjacent to exactly two leaves, and the three leaves miss different vertices of $P$. Now fix a leaf $y$. The only vertex of $B_{sy}$ is $r$, and $A_{sy}$ consists of the other two leaves and the vertex of $P$ not adjacent to $y$. Since $q_{sy}=3$, the vertex $r$ is adjacent to the vertex of $P$ not adjacent to $y$. Since $sy$ is tight and $d_{F_{sy}}(r)=3$, Lemma~\ref{contract} gives $c_{yr}=0$, so $r$ is adjacent to neither of the two vertices of $P$ adjacent to $y$. Applying these two conclusions to two different leaves gives a contradiction.
\end{proof}

The next lemma describes a smallest side of a nontrivial separation.

\begin{lemma}\label{atom}
Let $k\in\{4,5\}$ and suppose that $G$ is $k$-connected. Suppose also that both sides of every nontrivial separation of order $k$ have at least five vertices. Let $(A,R,B)$ be a nontrivial separation of order $k$ for which $|A|$ is minimum among all such separations. Then every vertex of $R$ has at least two neighbors in $A$, and the cut of every nontrivial separation of order $k$ is disjoint from $A$.
\end{lemma}
\begin{proof}
Every vertex of $R$ has a neighbor in $A$, since $G$ is $k$-connected. If some $r\in R$ has a unique neighbor $a\in A$, then $(A\setminus\{a\},(R\setminus\{r\})\cup\{a\},B\cup\{r\})$ is a nontrivial separation of order $k$, contrary to the choice of $A$.

For the second assertion we apply Lemma~\ref{hamidoune} to $G$. Since $G$ is $k$-connected and $(A,R,B)$ is a nontrivial separation of order $k$, we have $\kappa=k$, and the members of $\mathcal F_0$ are precisely the sides of the nontrivial separations of order $k$. Moreover, $A$ is a member of $\mathcal F_0$ of minimum size. Suppose that $(C,T,U)$ is a nontrivial separation of order $k$ with $A\cap T\ne\varnothing$. Neither $C$ nor $U$ contains $A$, so Lemma~\ref{hamidoune} gives $|A\cap C|\le1$ and $|A\cap U|\le1$. Since $|A|\ge5$, we have $|A\cap T|\ge3$.

We show that $|R\cap X|\ge3$ for each $X\in\{C,U\}$. If $X\cap B=\varnothing$, then $X\subseteq A\cup R$ and $|R\cap X|\ge|X|-1\ge4$. If $X\cap B\ne\varnothing$, then $N(X\cap B)\subseteq(T\setminus A)\cup(R\cap X)$. This set separates $X\cap B$ from $A\cap T$, so
\[
 k\le |N(X\cap B)|\le k-|A\cap T|+|R\cap X|,
\]
and hence $|R\cap X|\ge|A\cap T|\ge3$. Since $C$ and $U$ are disjoint, we obtain $k=|R|\ge6$, a contradiction.
\end{proof}

The following estimate excludes certain disk embeddings. We will use it with three vertices on the boundary in this part of the proof, and with four when we study vertices of degree four.

\begin{lemma}\label{no-face}
Let $U\subseteq V(G)$ be a connected set with $|U|\ge3$ and $|V(G)\setminus U|\ge6$. Suppose that $N(U)=S\cup\{c\}$, where $c\notin S$ and $r=|S|\in\{3,4\}$. If $r=4$, suppose also that no vertex of $U\cup\{c\}$ sees $S$. Then $G[U\cup S]$ has no embedding in a disk with the vertices of $S$ on its boundary.
\end{lemma}
\begin{proof}
Let $R=N(U)$, $a=|U|$, $h=e(S)$ and $d=|N(c)\cap S|$. In both cases $d\le3$. We compare two bounds on $g_R(U)$. Contracting $U$ to a vertex gives a proper minor of order at least seven, in which the new vertex is adjacent precisely to the vertices of $R$ and contributes $3(r+1)-9-e(R)=3r-6-h-d$ to the potential. Since this minor has potential at most zero and $D(G)\ge1$,
\begin{equation}\label{glower}
 g_R(U)\ge3r-5-h-d.
\end{equation}

Suppose that $H=G[U\cup S]$ has an embedding in a disk with the vertices of $S$ on its boundary. We derive an upper bound on $g_R(U)$ from Euler's formula. Add a vertex $z$ outside the disk and join it to all vertices of $S$ without crossings. Let $H^+$ be the resulting plane graph. For every edge $ij$ of $G[S]$, the triangle $zij$ bounds a face of $H^+$, since $H^+-\{z,i,j\}$ is connected and therefore lies on one side of this triangle. No triangle of $G[S]$ bounds a face of $H^+$. Otherwise, adding a vertex inside this face adjacent to its three vertices and contracting $U$ would give a planar graph that contains a $K_{3,3}$ subgraph, with the three vertices of the triangle in one part and $z$, the added vertex and the contracted vertex in the other. Let $m_0=|E(H)|$ and let $F$ be the number of triangular faces of $H^+$ that meet $U$. Then $H^+$ has $a+r+1$ vertices, $m_0+r$ edges and exactly $F+h$ triangular faces. All other faces have length at least four, so Euler's formula gives $2(m_0+r)\ge4(m_0-a+1)-F-h$, that is,
\begin{equation}\label{noface-euler}
 2m_0\le4a+2r-4+F+h.
\end{equation}

Next we count the triangles of $G$ that meet $U$. Let $P=N(c)\cap V(H)$, $Q=V(H)\setminus P$ and $q=|U\cap Q|$. Let $\alpha$ and $\beta$ be the numbers of edges of $H[P]$ and $H[Q]$, respectively, that have an end in $U$. Let $M$ be the number of triangles of $H[Q]$ that meet $U$, and let $f$ be the number of these triangles that bound a face of $H^+$. Each of the $F$ triangular faces that meet $U$ has an edge with both ends in $P$ or both ends in $Q$, and each of the $f$ faces just defined has three such edges. An edge counted by $\alpha$ lies in a triangle with $c$, so by~\eqref{local} it lies on at most one of the $F$ faces. An edge of $G[S]$ lies on a face containing $z$, so it also lies on at most one of the $F$ faces. Hence
\begin{equation}\label{noface-faces}
 F+2f\le\alpha+2\beta+h.
\end{equation}
At least $F+(M-f)+\alpha$ triangles of $G$ meet $U$, namely the $F$ faces, the remaining triangles of $H[Q]$ that meet $U$, and the triangles formed by $c$ and an edge counted by $\alpha$. Since $c$ has $a-q$ neighbors in $U$, we obtain from~\eqref{noface-euler} and~\eqref{noface-faces} that
\[
 \begin{aligned}
 g_R(U)&\le3(m_0-h+a-q)-9a-F-M+f-\alpha\\
       &\le3r-6-h-3q+\beta-M-\frac{\alpha}{2}.
 \end{aligned}
\]
Comparing with~\eqref{glower} gives
\begin{equation}\label{noface-final}
 \beta-M-\frac{\alpha}{2}\ge3q+1-d.
\end{equation}

It remains to show that~\eqref{noface-final} is impossible. We distinguish three cases according to $q$. Suppose first that $q=0$. Then $\beta=M=0$ and $U\subseteq P$. Since $U$ is connected and each of the $d$ vertices of $S\cap P$ has a neighbor in $U$, we have $\alpha\ge a-1+d\ge2+d$. On the other hand,~\eqref{noface-final} gives $\alpha\le2d-2<2+d$, a contradiction.

Suppose next that $q=1$, and let $x$ be the vertex of $U\cap Q$. Every edge counted by $\beta$ joins $x$ to $S\cap Q$, so $\beta\le r-d$. Thus~\eqref{noface-final} gives $r=4$, $\beta=4-d$ and $\alpha=0$. Hence $x$ is adjacent to every vertex of $S\cap Q$. Since $\alpha=0$, no vertex of $S\cap P$ has a neighbor in $U\cap P$, so $x$ is also adjacent to every vertex of $S\cap P$. Thus $x$ sees $S$, contrary to the hypothesis for $r=4$.

Finally, suppose that $q\ge2$. Delete from $H^+[Q\cup\{z\}]$ all edges of $G[S\cap Q]$, and then delete one edge from each remaining triangle. Every remaining triangle is one of the $M$ triangles of $H[Q]$ that meet $U$, so the resulting graph is a triangle-free plane graph with $q+r-d+1$ vertices and at least $\beta-M+r-d$ edges. Therefore
\[
 \beta-M+r-d\le2(q+r-d+1)-4,
\]
and so $\beta-M\le2q+r-d-2\le3q-d$, which contradicts~\eqref{noface-final}.
\end{proof}

We can now begin the proof that $G$ has no nontrivial separation of order four. Until the end of the proof of Proposition~\ref{no4cut} we assume that such a separation exists, and we fix a nontrivial separation $(A,R,B)$ of order four with $|A|$ minimum. By Lemmas~\ref{two-sides},~\ref{four-size} and~\ref{atom}, the graphs $G[A]$ and $G[B]$ are connected, both $A$ and $B$ see $R$, every vertex of $R$ has at least two neighbors in $A$, and every cut of order four that meets $A$ isolates a vertex. Moreover, $G[R]$ is disconnected by Lemma~\ref{separator}, so either $e(R)\le2$ or $G[R]$ consists of a triangle and an isolated vertex.

Our aim is to find two disjoint connected subsets of $A$ each of which sees $R$, which contradicts Lemma~\ref{two-sides}. Lemma~\ref{three-terminals} will provide two disjoint connected sets that see three prescribed vertices of $R$, and we will then compare these sets for different triples. It is convenient to remove the vertices of degree one of $G[A]$ first. Let $Y$ be the set of vertices of degree one in $G[A]$, which we call the \emph{leaves} of $G[A]$, and for $y\in Y$ let $s_y$ be the unique neighbor of $y$ in $A$.

\begin{lemma}\label{pendants}
Every $y\in Y$ has degree four in $G$. The sets $N(y)\cap R$ with $y\in Y$ are pairwise distinct, the vertices $s_y$ with $y\in Y$ are pairwise distinct, and $N(s_y)\cap R\subseteq N(y)\cap R$ for every $y\in Y$.
\end{lemma}
\begin{proof}
Each leaf has at least three neighbors in $R$. If a leaf $y$ sees $R$, then $\{y\}$ and $A\setminus\{y\}$ are disjoint connected sets each of which sees $R$, since every vertex of $R$ has at least two neighbors in $A$. This contradicts Lemma~\ref{two-sides}. Hence every leaf has exactly three neighbors in $R$ and degree four in $G$.

We next show that no two leaves have the same neighbors in $R$. Suppose that two leaves $y,y'$ are both nonadjacent to $r\in R$. We claim that $G[A]$ contains two disjoint paths from $\{y,y'\}$ to $N(r)\cap A$. Otherwise, by Menger's theorem, some vertex $s\in A$ meets every such path. Then $(R\setminus\{r\})\cup\{s\}$ is a cut of order four that separates $\{y,y'\}\setminus\{s\}$ from $r$. It meets $A$, so it isolates a vertex, and the isolated vertex is not in the component containing $r$, since this component contains $B$. Therefore $s$ is one of $y,y'$, and the other one is the isolated vertex and is adjacent to $s$. This contradicts Lemma~\ref{fe-basic}, since $y$ and $y'$ have degree four. The two paths therefore exist. Each of them sees $R$, again contradicting Lemma~\ref{two-sides}.

Now fix $y\in Y$ and let $s=s_y$. We first show that some component of $G[A]-s$ with at least two vertices sees $R$. Let $M$ be the vertex set of a component of $G[A]-s$ with $|M|\ge2$. If $M$ does not see $R$, then $N(M)$ consists of $s$ and at most three vertices of $R$. Thus $N(M)$ is a cut of order four that meets $A$ and does not isolate a vertex, a contradiction. It remains to exclude the case that all components of $G[A]-s$ are single vertices. In that case $G[A]$ is a star with center $s$ and at least four leaves. Since the leaves have distinct sets of three neighbors in $R$, there are exactly four leaves and each vertex of $R$ is adjacent to three of them. If $s$ is adjacent to some $r\in R$, then the edge $sr$ lies in three triangles, contrary to~\eqref{local}. Otherwise $s$ and $y$ are adjacent vertices of degree four, contrary to Lemma~\ref{fe-basic}.

Finally, let $U$ consist of $s$ and all leaves adjacent to $s$. If $s$ is adjacent to the vertex of $R$ not adjacent to $y$, or if $s$ is adjacent to a leaf other than $y$, then $U$ sees $R$. Since $U$ is connected and disjoint from the component found in the previous paragraph, this contradicts Lemma~\ref{two-sides}. This proves the last two assertions.
\end{proof}

Let $A_0=A\setminus Y$ and $H=G[A_0]$. By Lemma~\ref{pendants}, each $v\in A_0$ is adjacent to at most one leaf. For $v\in A_0$ let $U_v$ consist of $v$ and the leaf adjacent to $v$, if there is one, and define the \emph{label} of $v$ by $L(v)=N(U_v)\cap R$. For $r\in R$ let
\[
 Z_r=\{v\in A_0\mid r\in L(v)\}.
\]
The sets $U_v$ partition $A$, since no two leaves are adjacent. We say that a set $X\subseteq A_0$ \emph{sees $r$ in $H$} if it meets $Z_r$. If $X$ is connected in $H$, then $\bigcup_{v\in X}U_v$ is connected in $G$ and sees exactly the vertices of $R$ that $X$ sees in $H$, and disjoint subsets of $A_0$ give disjoint unions. By Lemma~\ref{two-sides}, $H$ therefore does not contain two disjoint connected sets each of which sees all of $R$ in $H$.

\begin{lemma}\label{block-core}
The graph $H$ is $2$-connected, and $|Z_r|\ge2$ for every $r\in R$. Moreover, if $C$ is a nonempty proper subset of $A_0$ with
\begin{equation}\label{block-hyp}
 |N_H(C)|+\Bigl|\bigcup_{v\in C}L(v)\Bigr|\le4,
\end{equation}
then $\bigcup_{v\in C}U_v$ consists of a single vertex.
\end{lemma}
\begin{proof}
Since $|A|\ge5$ and each $U_v$ has at most two vertices, $|A_0|\ge3$. The graph $H$ is connected, since $G[A]$ is. To prove the last assertion, let $C$ be as in the statement and let $W=\bigcup_{v\in C}U_v$. Then $N(W)=N_H(C)\cup\bigcup_{v\in C}L(v)$. This set meets $A$ and separates $W$ from $B$, so by~\eqref{block-hyp} it is a cut of order four that meets $A$. It isolates a vertex, and the isolated vertex is not in the component containing $B$. Hence $|W|=1$.

Let $r\in R$. The set $Z_r$ is nonempty, since $r$ has a neighbor in $A$. If $Z_r=\{w\}$, then $C=A_0\setminus\{w\}$ satisfies~\eqref{block-hyp}, which is impossible since $|C|\ge2$. Hence $|Z_r|\ge2$. Finally, suppose that $H-w$ is disconnected for some $w\in A_0$. If the vertex set $C$ of a component of $H-w$ does not see some vertex of $R$ in $H$, then $C$ satisfies~\eqref{block-hyp}, so $C=\{x\}$ and $U_x=\{x\}$ for some $x$. Then $w$ is the only neighbor of $x$ in $A$, so $x\in Y$, a contradiction. Thus two components of $H-w$ give two disjoint connected sets each of which sees all of $R$ in $H$, which is impossible.
\end{proof}

We now use Lemma~\ref{no-face} to show that the disk embedding in Lemma~\ref{three-terminals} does not exist.

\begin{lemma}\label{tripod}
For every $u\in R$, the graph $H$ contains two disjoint connected sets each of which sees all vertices of $R\setminus\{u\}$ in $H$.
\end{lemma}
\begin{proof}
Let $T=R\setminus\{u\}$ and $J=G[A\cup T]$. We first verify the hypothesis of Lemma~\ref{three-terminals} for $J$ and $T$. Let $P,Q$ be as in that lemma, with $T\subseteq P$ and $|Q\setminus P|\ge2$. Then $Q\setminus P\subseteq A$ and $N(Q\setminus P)\subseteq(P\cap Q)\cup\{u\}$, so $|P\cap Q|\ge3$ by the $4$-connectivity of $G$. If $|P\cap Q|=3$, then $Q\setminus P$ is a side of a nontrivial separation of order four whose other side contains $B$. By the choice of $A$ we have $Q\setminus P=A$, and hence $P=T$.

By Lemma~\ref{no-face}, applied with $U=A$, $S=T$ and $c=u$, the graph $J$ has no embedding in a disk with the vertices of $T$ on its boundary. Hence Lemma~\ref{three-terminals} gives two vertices of $A$ joined by three internally disjoint paths of $J$, each of which contains a different vertex of $T$. Deleting the vertices of $T$ from the union of these paths leaves two disjoint connected sets $X_1,X_2\subseteq A$ each of which sees $T$.

It remains to transfer these sets to $H$. For $j=1,2$ let $X_j'$ be the set of all $v\in A_0$ such that $U_v$ meets $X_j$. Then $X_j'$ is connected in $H$ and sees all vertices of $T$ in $H$. If $X_1'$ and $X_2'$ are disjoint, we are done. Otherwise one of $X_1,X_2$ contains a leaf $y$ and the other contains $s_y$. The former set is connected and does not contain $s_y$, so it equals $\{y\}$. Thus $T\subseteq N(y)$, and $\{s_y\}$ sees all vertices of $T$ in $H$. By Lemma~\ref{block-core}, the set $A_0\setminus\{s_y\}$ is connected in $H$ and sees all of $R$ in $H$. These two sets are as required.
\end{proof}

Fix $u\in R$. Since $H$ is connected, the two sets given by Lemma~\ref{tripod} can be enlarged to a partition of $A_0$ into two connected sets. All of $Z_u$ lies in one of the two parts, since otherwise both parts would see all of $R$ in $H$. Among all ordered partitions $(X,M)$ of $A_0$ into two connected sets that both see all vertices of $R\setminus\{u\}$ in $H$ and satisfy $Z_u\subseteq M$, we choose one with $|X|$ maximum, and we call it the \emph{partition chosen for $u$}. By Lemma~\ref{block-core}, $|M|\ge2$. A vertex $w\in M$ is \emph{movable} if it has a neighbor in $X$ and $H[M\setminus\{w\}]$ is connected. For distinct $i,j\in R$ let $b'_{ij}=|Z_i\cap Z_j|$. The maximality of $X$ bounds two of the three numbers $b'_{ui}$.

\begin{lemma}\label{movable}
Let $(X,M)$ be the partition chosen for $u\in R$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $v\in M$, every component of $H[M]-v$ contains a movable vertex. In particular, there are at least two movable vertices.
\item For each movable vertex $w$ there is some $i\in R\setminus\{u\}$ with $M\cap Z_i=\{w\}$, and distinct movable vertices give distinct vertices $i$.
\item We have $b'_{ui}\le1$ for at least two vertices $i\in R\setminus\{u\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), fix $v\in M$ and a component $C$ of $H[M]-v$. Since $H-v$ is connected, some vertex of $C$ has a neighbor in $X$. Among these vertices choose $w$ at maximum distance from $v$ in $H[M]$. Suppose that $H[M]-w$ is disconnected, and let $C'$ be a component of $H[M]-w$ that does not contain $v$. Then $C'$ is contained in $C$. Since $H-w$ is connected, some vertex $x$ of $C'$ has a neighbor in $X$. Every path in $H[M]$ from $v$ to $x$ passes through $w$, so $x$ is farther from $v$ than $w$, contrary to the choice of $w$. Thus $w$ is movable. Applying this with $v=w$ gives a second movable vertex, since $|M|\ge2$.

For (ii), let $w$ be movable. Since $|Z_u|\ge2$ and $Z_u\subseteq M$, the set $M\setminus\{w\}$ sees $u$ in $H$. Suppose that it also sees the other three vertices of $R$ in $H$. If $X\cup\{w\}$ sees $u$ in $H$, then $X\cup\{w\}$ and $M\setminus\{w\}$ are disjoint connected sets each of which sees all of $R$ in $H$, which is impossible. Otherwise $(X\cup\{w\},M\setminus\{w\})$ contradicts the maximality of $|X|$. Hence $M\setminus\{w\}$ does not meet $Z_i$ for some $i\in R\setminus\{u\}$. Since $M$ meets $Z_i$, we have $M\cap Z_i=\{w\}$, and $w$ is determined by $i$. Finally, (iii) follows from (i) and (ii), since $Z_u\cap Z_i\subseteq M\cap Z_i$.
\end{proof}

A label with at least three elements restricts the movable vertices, and this bounds the degree of its vertex in $H[M]$.

\begin{lemma}\label{marked-end}
Let $s\in A_0$ and suppose that $\{u,i,j\}\subseteq L(s)$ for distinct $u,i,j\in R$. Let $(X,M)$ be the partition chosen for $u$. Then $s\in M$ and $s$ has degree at most two in $H[M]$. In particular, at most two neighbors of $s$ in $H$ belong to $Z_u$.
\end{lemma}
\begin{proof}
Since $s\in Z_u$, we have $s\in M$. Let $k$ be the fourth vertex of $R$. We first determine the movable vertices. If $w\ne s$ is movable, then $M\setminus\{w\}$ meets $Z_i$ and $Z_j$, so $M\cap Z_k=\{w\}$ by Lemma~\ref{movable}. Hence at most one movable vertex differs from $s$. By Lemma~\ref{movable}, there are exactly two movable vertices, namely $s$ and a vertex $w$ with $M\cap Z_k=\{w\}$, and $M\cap Z_{i'}=\{s\}$ for some $i'\in\{i,j\}$. Consequently, $M\setminus\{s,w\}$ sees at most two vertices of $R$ in $H$.

We call a vertex of $H[M]$ a \emph{cut vertex} if its deletion disconnects $H[M]$. Movable vertices are not cut vertices. By Lemma~\ref{movable}, for every cut vertex $v$ the graph $H[M]-v$ has exactly two components, one containing $s$ and the other containing $w$. In particular, every cut vertex lies on every path from $s$ to $w$ in $H[M]$. Fix such a path, and let $t$ be its first cut vertex, or $t=w$ if there is no cut vertex. Let $C$ be the component of $H[M]-t$ that contains $s$, and let $D=V(C)\setminus\{s\}$. The part of the path after $t$ does not meet $C$, so $C$ contains neither a cut vertex nor $w$. Hence no vertex of $D$ is movable, and no vertex of $D$ is a cut vertex, so no vertex of $D$ has a neighbor in $X$. It follows that $N_H(D)\subseteq\{s,t\}$. Since $D\subseteq M\setminus\{s,w\}$, the set $D$ satisfies~\eqref{block-hyp} if it is nonempty, and then $|D|=1$ by Lemma~\ref{block-core}. All neighbors of $s$ in $H[M]$ belong to $D\cup\{t\}$, so $s$ has degree at most two in $H[M]$. The last assertion follows from $Z_u\subseteq M$.
\end{proof}

To use the bounds on $b'_{ui}$ in $G$, we check that passing from $A$ to $A_0$ has not changed the relevant numbers of common neighbors. For distinct $i,j\in R$ let $b_{ij}=|N(i)\cap N(j)\cap A|$.

\begin{lemma}\label{leaf-joint}
For every $y\in Y$, the vertex $s_y$ has at most one neighbor in $R$. Consequently, $b_{ij}=b'_{ij}$ for all distinct $i,j\in R$.
\end{lemma}
\begin{proof}
Let $y\in Y$ and $s=s_y$. By Lemma~\ref{pendants}, every neighbor of $s$ in $R$ is adjacent to $y$, so $s$ has at most two neighbors in $R$ by~\eqref{local}. Suppose that it has two, say $i$ and $j$, and let $u$ be the third neighbor of $y$ in $R$. Then $\{u,i,j\}\subseteq L(s)$. Since $h_y\le2$, the only edges of $G[N(y)]$ are $si$ and $sj$. We apply~\eqref{partial} to the edge $ys$, with $y$ in the role of $u$ and $s$ in the role of $v$, and with $T=\{u\}$. Since $u$ is adjacent to neither $i$ nor $j$, we obtain
\[
 3-|(N(s)\cap N(u))\setminus N[y]|\le 3d(y)-9-h_y-D(G)\le0.
\]
Thus $s$ and $u$ have at least three common neighbors outside $N[y]$. The neighbors of $s$ outside $A_0$ are $y$, $i$ and $j$, so these three common neighbors lie in $A_0$. They are neighbors of $s$ in $H$ that belong to $Z_u$, contrary to Lemma~\ref{marked-end}.

For the second assertion, let $v\in A_0$ and let $i,j\in R$ be distinct. If $U_v=\{v\}$, then $v$ is a common neighbor of $i$ and $j$ if and only if $v\in Z_i\cap Z_j$. If $U_v=\{v,y\}$ with $y\in Y$, then $v$ is not a common neighbor of $i$ and $j$ by the first assertion, and $L(v)=N(y)\cap R$ by Lemma~\ref{pendants}. Thus $y$ is a common neighbor of $i$ and $j$ if and only if $v\in Z_i\cap Z_j$. In both cases $U_v$ contributes equally to $b_{ij}$ and to $b'_{ij}$.
\end{proof}

By Lemmas~\ref{movable} and~\ref{leaf-joint}, each vertex of $R$ has at least two common neighbors in $A$ with at most one other vertex of $R$. Contracting $B$ shows that there is always one such vertex, and this leads to a contradiction.

\begin{proposition}\label{no4cut}
The graph $G$ has no nontrivial separation of order four.
\end{proposition}
\begin{proof}
We keep the assumption and the notation introduced above. Let $h=e(R)$ and $\tau=t(G[R])$. Contracting $A$ to a vertex gives a proper minor of order at least seven in which the new vertex contributes $3-h$ to the potential. Hence $g_R(A)\ge4-h$, and since $D(G[R])=3h-\tau-9$ we obtain
\begin{equation}\label{no4cut-A}
 D(G[A\cup R])\ge2h-\tau-5.
\end{equation}

Fix $u\in R$, and let $c=|N(u)\cap R|$ and $T=R\setminus N[u]$. Recall that either $h\le2$ and $\tau=0$, or $G[R]$ consists of a triangle and an isolated vertex. In both cases $c\le h-\tau$ and $c\le2$, so $|T|=3-c\ge1$. Since $G[B]$ is connected and $B$ sees $R$, contracting $B\cup\{u\}$ to a single vertex gives a proper minor of $G$ of order at least seven. It is obtained from $G[A\cup R]$ by joining $u$ to all vertices of $T$. Exactly $\sum_{i\in T}b_{ui}$ of the new triangles meet $A$, and at most $h-c$ new triangles lie in $R$, since each of them consists of $u$ and the ends of an edge of $G[R]-u$. Therefore
\[
 0\ge D(G[A\cup R])+3(3-c)-\sum_{i\in T}b_{ui}-(h-c),
\]
and~\eqref{no4cut-A} gives
\[
 \sum_{i\in T}b_{ui}\ge4-2c+h-\tau\ge4-c=|T|+1.
\]
Thus $b_{ui}\ge2$ for some $i\in R\setminus\{u\}$. By Lemmas~\ref{movable} and~\ref{leaf-joint}, this vertex $i$ is unique.

Since $u$ was arbitrary, the pairs $ui$ with $b_{ui}\ge2$ form a perfect matching on $R$. Let its edges be $ab$ and $cd$. Then $|Z_a\cap Z_b|\ge2$ and $|Z_c\cap Z_d|\ge2$ by Lemma~\ref{leaf-joint}. Since $H$ is $2$-connected, Menger's theorem gives two disjoint paths in $H$ from $Z_a\cap Z_b$ to $Z_c\cap Z_d$, possibly of length zero. Their vertex sets are two disjoint connected sets each of which sees all of $R$ in $H$. This contradiction completes the proof.
\end{proof}

By Proposition~\ref{no4cut} and Lemma~\ref{two-sides}, every cut of order four isolates a vertex, which then has degree four. In the remainder of this section we show that $G$ has no vertex of degree four. The notation introduced for the proof of Proposition~\ref{no4cut} is no longer used, and some of its symbols will be given new meanings.

Suppose that $G$ has a vertex of degree four, and let $x$ be such a vertex. Let
\[
 S=N(x),\qquad h=e(S)=h_x\qquad\text{and}\qquad J=G-N[x],
\]
so that $h\le2$ by Lemma~\ref{initial}. We call the vertices of $S$ \emph{roots} and the edges of $G[S]$ \emph{root edges}. Since $\{x\}$ is a component of $G-S$, the graph $J$ is connected by Lemma~\ref{two-sides}. For $y\in V(J)$ we call $L(y)=N(y)\cap S$ the \emph{label} of $y$. By Lemma~\ref{contained} and Proposition~\ref{no4cut}, every label has size at most three. No two vertices of $J$ have the same label of size three, since two such vertices together with $x$ and the three roots in the label would span a $K_{3,3}$ subgraph, contrary to Lemma~\ref{separator}. For distinct roots $i,j$ let
\[
 W_{ij}=N(i)\cap N(j)\cap V(J)\qquad\text{and}\qquad b_{ij}=|W_{ij}|.
\]
We first bound the numbers $b_{ij}$ from below.

\begin{lemma}\label{four-pairs}
For $i\in S$ let $C_i=N(i)\cap S$ and $c_i=|C_i|$. For every $T\subseteq S\setminus(\{i\}\cup C_i)$,
\begin{equation}\label{mark-ineq}
 \sum_{j\in T}b_{ij}\ge 3|T|-e(T)-e(T,C_i)+h-2 .
\end{equation}
In particular,
\begin{equation}\label{four-sum}
 \sum_{j\in S\setminus N[i]}b_{ij}\ge7-2c_i .
\end{equation}
Moreover, at least two vertices of $J$ have labels of size two, and $|V(J)|\ge5$.
\end{lemma}
\begin{proof}
Applying~\eqref{partial} with $u=x$ and $v=i$, and using $d(x)=4$ and $D(G)\ge1$, we obtain~\eqref{mark-ineq}. For $T=S\setminus N[i]$ we have $|T|=3-c_i$ and $e(T)+e(T,C_i)\le h-c_i$, which gives~\eqref{four-sum}. Summing~\eqref{four-sum} over $i\in S$ and dividing by two gives
\begin{equation}\label{four-total}
 \sum_{\substack{\{i,j\}\subseteq S\\ij\notin E(G)}} b_{ij}\ge14-2h.
\end{equation}
A vertex of $J$ contributes to the left-hand side of~\eqref{four-total} once for each pair of nonadjacent roots in its label. There are $6-h$ pairs of nonadjacent roots, and each of them lies in two sets of three roots, so the vertices with labels of size three contribute at most $2(6-h)$ in total. Each vertex with a label of size two contributes at most one, and the other vertices contribute nothing. Hence at least two vertices of $J$ have labels of size two. Finally, a vertex with a label of size three contributes at most three. If $|V(J)|\le4$, then at most two vertices of $J$ have labels of size three, and the left-hand side of~\eqref{four-total} is at most $2\cdot3+2=8<14-2h$, a contradiction.
\end{proof}

The next lemma controls the components that remain after the deletion of a single vertex of $J$. Its proof uses Lemma~\ref{pairing} to obtain a disk embedding, which is then excluded by Lemma~\ref{no-face}.

\begin{lemma}\label{four-disk}
Let $c\in V(J)$ and let $U$ be the vertex set of a component of $J-c$ with $|U|\ge2$. Then $U$ sees $S$, and no connected subset of $V(J)\setminus U$ sees $S$.
\end{lemma}
\begin{proof}
We have $N(U)\subseteq S\cup\{c\}$. If $U$ does not see some root, then $N(U)$ is a cut of order at most four that separates $U$ from $x$ and this root. This contradicts the $4$-connectivity of $G$ or Proposition~\ref{no4cut}. Thus $U$ sees $S$, and $N(U)=S\cup\{c\}$ since $J$ is connected. For any edge $uv$ of $G[U]$ we have $N(u)\cup N(v)\subseteq U\cup S\cup\{c\}$, so $|U|\ge3$ by~\eqref{small-side}.

Let $H=G[U\cup S]$. No vertex of $J$ sees $S$, and the six vertices of $S\cup\{x,c\}$ lie outside $U$. Hence, by Lemma~\ref{no-face}, $H$ has no embedding in a disk with the vertices of $S$ on its boundary.

Suppose that a connected set $Y\subseteq V(J)\setminus U$ sees $S$. Let $G'$ be the graph obtained from $G[U\cup S\cup Y\cup\{x\}]$ by contracting $Y$ to a vertex $y$. Then $G'$ is linklessly embeddable, the four roots are common neighbors of $x$ and $y$ in $G'$, and $G'-\{x,y\}=H$. Moreover, $H-S=G[U]$ is connected and sees all four roots. By Lemma~\ref{pairing}, applied to $G'$, some pairing of the roots is not realized in $H$. We apply Lemma~\ref{two-paths} to $H$ with the roots in an order in which the two pairs of this pairing alternate. The first alternative fails by the choice of the pairing, and the third fails by the previous paragraph. Hence there are $P,Q$ as in the second alternative. Then $Q\setminus P\subseteq U$ has at least two vertices and $N(Q\setminus P)\subseteq(P\cap Q)\cup\{c\}$. This set is a cut of order at most four that separates $Q\setminus P$ from $x$ and at least one root, which again contradicts the $4$-connectivity of $G$ or Proposition~\ref{no4cut}.
\end{proof}

Let $c\in V(J)$. By Lemma~\ref{four-disk}, at most one component of $J-c$ has more than one vertex. There is such a component. Indeed, by Lemma~\ref{four-pairs} some vertex other than $c$ has a label of size two, and this vertex has at least two neighbors in $J$. We call this component the \emph{large component} of $J-c$. We call the vertices of degree one in $J$ the \emph{leaves} of $J$.

\begin{lemma}\label{four-core}
Let $J_0$ be the graph obtained from $J$ by deleting all its leaves, and for each leaf $y$ of $J$ let $s_y$ be its unique neighbor in $J$. Then $J_0$ is $2$-connected, the vertices $s_y$ are pairwise distinct, and $L(s_y)\subseteq L(y)$ for every leaf $y$.
\end{lemma}
\begin{proof}
Every leaf of $J$ has degree four in $G$ and a label of size three. Suppose that two leaves have the same neighbor $c$ in $J$. Their labels are distinct, so the two leaves together see $S$. Thus the two leaves and $c$ form a connected set that sees $S$ and is disjoint from the large component of $J-c$, contrary to Lemma~\ref{four-disk}. Similarly, if $s_y$ is adjacent to the root not adjacent to a leaf $y$, then $\{y,s_y\}$ contradicts Lemma~\ref{four-disk} with $c=s_y$.

Since the leaves have distinct neighbors and $|V(J)|\ge5$, the graph $J_0$ is connected and has at least three vertices. For each $c\in V(J_0)$, the graph $J_0-c$ is obtained from the large component of $J-c$ by deleting some of its vertices of degree one. Thus $J_0-c$ is connected.
\end{proof}

Before applying Menger's theorem to $J_0$, we need to exclude a configuration in which a leaf of $J$ and its neighbor in $J$ have two common roots. We describe it for arbitrary vertices of $G$. Suppose that seven distinct vertices $x,y,a,b,i,j,k$ of $G$ satisfy
\begin{equation}\label{diamond}
 \begin{gathered}
 N(x)=\{i,j,k,a\},\qquad N(y)=\{i,j,k,b\},\\
 ai,aj,bi,bj\in E(G),\qquad ab\notin E(G).
 \end{gathered}
\end{equation}
Until the end of the proof of Proposition~\ref{forbidden} we assume that such vertices exist, and we use the notation above for the vertex $x$ of degree four. By Lemma~\ref{initial}, none of $ij,ik,jk,ak,bk$ is an edge, so the set $T=\{a,i,b,j\}$ induces a four-cycle. Let $H=G-\{x,y,k\}$ and $F=H-T$. Our aim is to show that $H$ does not contain disjoint paths joining $i$ to $j$ and $a$ to $b$. We will then draw $H$ in a disk and add $x$ and $y$ outside the disk as in Figure~\ref{fig:diamond}, which shows that $G$ is apex.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagrams]
 \begin{scope}
  \foreach \v/\xx/\yy in {a/0/0,b/5.6/0,i/2.8/1.35,j/2.8/-1.35}
   \node[pt] (\v) at (\xx,\yy) {$\v$};
  \foreach \v/\xx in {x/1.25,k/2.8,y/4.35}
   \node[mainpt] (\v) at (\xx,0) {$\v$};
  \draw (a)--(i)--(b)--(j)--(a) (a)--(x)--(k)--(y)--(b)
        (i)--(x)--(j) (i)--(y)--(j);
 \end{scope}
 \begin{scope}[xshift=7.6cm]
  \fill[black!6] (1.3,0)--(2.8,1.35)--(4.3,0)--(2.8,-1.35)--cycle;
  \foreach \v/\xx/\yy in {a/1.3/0,b/4.3/0,i/2.8/1.35,j/2.8/-1.35}
   \node[pt] (\v) at (\xx,\yy) {$\v$};
  \node[mainpt] (x) at (0,0) {$x$};
  \node[mainpt] (y) at (5.6,0) {$y$};
  \node at (2.8,0) {$H$};
  \draw (a)--(i)--(b)--(j)--(a) (x)--(a) (y)--(b)
        (i)--(x)--(j) (i)--(y)--(j);
 \end{scope}
\end{tikzpicture}
\caption{The configuration in \eqref{diamond} and the extension of a disk embedding of $H$ to a plane embedding of $G-k$.}
\label{fig:diamond}
\end{figure}

In this configuration, $V(J)$ consists of $V(F)$, the vertex $b$ and the vertex $y$, which is a leaf of $J$ with $s_y=b$. By Lemma~\ref{four-core}, the graph $J_0-b$ is connected and every leaf of $J$ other than $y$ has its neighbor in $J_0-b$. Thus $F=J-\{b,y\}$ is connected. Let $W=N(k)\cap V(F)$, and for $s\in T$ let $W_s=W\cap N(s)$. Here $h=2$, the root edges are $ai$ and $aj$, and $k$ is adjacent to no root. Applying~\eqref{mark-ineq} with $T=\{k\}$ to each of the roots $a,i,j$ gives $b_{ak},b_{ik},b_{jk}\ge3$. The only vertex of $J$ outside $F$ that is adjacent to $k$ is $y$, which is adjacent to $i$ and $j$ but not to $a$. Hence
\begin{equation}\label{W-bound}
 |W_a|\ge3\qquad\text{and}\qquad |W_i|,|W_j|\ge2.
\end{equation}
We first show that a connected set that sees $i$ and $j$ cannot reach a neighbor of $k$ if a disjoint connected set sees $a$ and $b$.

\begin{lemma}\label{diag-first}
Let $P,Q$ be disjoint connected subsets of $V(F)$ such that $P$ sees $i,j$ and $Q$ sees $a,b$. Then $P\cap W=\varnothing$.
\end{lemma}
\begin{proof}
Let $B=Q\cup\{a,b\}$, which is a connected set. We first observe that there are no disjoint connected sets $P'\subseteq V(F)$ and $B'\subseteq V(F)\cup\{a,b\}$ such that $P'$ sees $i,j,k$ and $B'$ contains $B$ and sees $k$. Indeed, since $F$ is connected, we could enlarge $P'$ along a shortest path in $F$ from $P'$ to $B'$ until it sees $B'$. Then $B'$ would be adjacent to each of $i,j,k,x,y$ and $P'$, and each of $x,y,P'$ would be adjacent to each of $i,j,k$, which gives a $K_{1,3,3}$ minor.

Suppose now that $P$ meets $W$, so that $P$ sees $i,j,k$. Let $M$ be the component of $F-Q$ that contains $P$. Then $W\subseteq V(M)$. Otherwise either $B$ sees $k$, or $B$ together with the vertex set of another component of $F-Q$ is a connected set that sees $k$, and in both cases the observation above applies with $P'=P$. Fix $p\in W_a$, and let $X$ be the union of the vertex sets of the components of $M-p$ that meet $W_i$. No such component sees $j$, since it could serve as $P'$ with $B'=B\cup\{p\}$. Thus no vertex of $X$ is adjacent to $j$, and $W_j\subseteq V(M)\setminus X$. The set $V(M)\setminus X$ is connected, since it consists of $p$ and of components of $M-p$, each of which sees $p$.

Let $F'$ be the graph obtained from $G[X\cup\{p\}\cup B]$ by contracting $B$ to a vertex $r$. We claim that $F'$ contains two disjoint paths from $W_i$ to $\{p,r\}$. Note that $W_i\subseteq X\cup\{p\}$. Suppose that the claim fails. By Menger's theorem, some vertex $z$ meets every path from $W_i$ to $\{p,r\}$ in $F'$. Every vertex of $W_i$ is joined to $p$ by a path in $F'-r$, so $z\ne r$. By~\eqref{W-bound}, some vertex of $W_i$ differs from $z$. Let $K$ be the vertex set of its component in $F'-z$. Then $K\subseteq X$ and no vertex of $K$ has a neighbor in $B$. Every edge of $F$ with exactly one end in $X$ has its other end in $Q\cup\{p\}$, and no vertex of $X$ is adjacent to $x$, $y$ or $j$. Hence $N(K)\subseteq\{i,k,z\}$, contrary to the $4$-connectivity of $G$. This proves the claim.

Let $P_1$ and $P_2$ be the two paths given by the claim, where $P_1$ ends at $p$ and $P_2$ ends at $r$. Let $P'$ consist of $V(P_1)$ and the vertices of a path in $M-X$ from $p$ to $W_j$, and let $B'=B\cup(V(P_2)\setminus\{r\})$. Then $P'$ and $B'$ are disjoint connected sets, $P'$ sees $i,j,k$, and $B'$ sees $k$. This contradicts the observation at the beginning of the proof.
\end{proof}

We next use the structure of the graphs $J-z$ with $z\in V(J)$ to enlarge one of two such sets so that it meets $W_a$.

\begin{lemma}\label{diag-second}
The graph $H$ does not contain two disjoint paths joining $i$ to $j$ and $a$ to $b$.
\end{lemma}
\begin{proof}
Suppose that such paths exist. Since $ij,ab\notin E(G)$, the sets $P$ and $Q$ of internal vertices of the two paths are nonempty, and they satisfy the hypotheses of Lemma~\ref{diag-first}. Let $M$ be the component of $F-P$ that contains $Q$. By Lemma~\ref{diag-first}, $P\cap W=\varnothing$. Moreover, $W\subseteq V(M)$, since otherwise $P$ together with the vertex set of another component of $F-P$ would be a connected set that is disjoint from $Q$, sees $i,j$ and meets $W$.

Let $F'$ be the graph obtained from $J[P\cup V(M)\cup\{b\}]$ by contracting $P$ to a vertex $p$. We claim that $F'$ contains two disjoint paths from $W_a$ to $\{p,b\}$. Suppose not. By Menger's theorem, some vertex $z$ meets every such path. Since $M$ is connected and sees both $p$ and $b$ in $F'$, we have $z\in V(M)$. By Lemma~\ref{four-disk}, every component of $J-z$ other than the large component is a leaf of $J$ adjacent to $z$, and by Lemma~\ref{four-core} there is at most one such leaf. The large component contains $b$ and $y$. Since $|W_a|\ge3$ by~\eqref{W-bound}, some vertex of $W_a$ is joined to $b$ by a path in $J-z$. The first vertex of this path outside $M$ lies in $P\cup\{b\}$, so its initial part gives a path from $W_a$ to $\{p,b\}$ in $F'-z$, a contradiction.

Let $P_1$ and $P_2$ be the two paths given by the claim, where $P_1$ ends at $p$ and $P_2$ ends at $b$. Then $P\cup(V(P_1)\setminus\{p\})$ and $V(P_2)\setminus\{b\}$ are disjoint connected subsets of $V(F)$. The first sees $i,j$ and meets $W$, and the second sees $a,b$. This contradicts Lemma~\ref{diag-first}.
\end{proof}

We can now apply Lemma~\ref{two-paths} to draw $H$ in a disk.

\begin{proposition}\label{forbidden}
No seven distinct vertices of $G$ satisfy~\eqref{diamond}.
\end{proposition}
\begin{proof}
We keep the notation above and apply Lemma~\ref{two-paths} to $H$ and the vertices $a,i,b,j$ in this order. The first alternative is excluded by Lemma~\ref{diag-second}. Suppose that there are $P,Q$ as in the second alternative. Then $Q\setminus P\subseteq V(F)$, and no vertex of $F$ is adjacent to $x$ or $y$, so $N(Q\setminus P)\subseteq(P\cap Q)\cup\{k\}$. This set is a cut of order at most four that separates $Q\setminus P$ from $\{x,y\}$, and both sets have at least two vertices. This contradicts the $4$-connectivity of $G$ or Proposition~\ref{no4cut}. Hence $H$ has an embedding in a disk with $a,i,b,j$ on its boundary in this cyclic order. Adding $x$ and $y$ outside the disk as in Figure~\ref{fig:diamond} gives a plane embedding of $G-k$. Thus $G$ is apex, a contradiction.
\end{proof}

For the rest of this section we choose the vertex $x$ of degree four so that $h_x$ is maximum among all vertices of degree four, and we keep the notation $S$, $h$, $J$, $L(y)$, $W_{ij}$ and $b_{ij}$. Thus every vertex $y$ of degree four satisfies $h_y\le h$. Consider two disjoint pairs of nonadjacent roots. We use Proposition~\ref{forbidden} to join their sets of common neighbors in $J$ by two disjoint paths.

\begin{lemma}\label{four-routes}
Let $u,v,a,b$ be the four roots, and suppose that $uv,ab\notin E(G)$ and $b_{uv},b_{ab}\ge2$. Then $J$ contains two disjoint paths from $W_{ab}$ to $W_{uv}$.
\end{lemma}
\begin{proof}
Let $\pi$ be the map from $V(J)$ to $V(J_0)$ that sends each leaf $y$ of $J$ to $s_y$ and fixes every vertex of $J_0$. By Lemma~\ref{four-core}, each vertex of $J_0$ is the image of at most two vertices, and the labels of the vertices with a given image are all contained in one label. In particular, $\pi(W_{ab})$ and $\pi(W_{uv})$ are disjoint, since no label contains all four roots.

We show that $|\pi(W_{ab})|\ge2$. Suppose that $\pi(W_{ab})$ is a single vertex $c$. Then $W_{ab}$ consists of $c$ and a leaf $y$ with $s_y=c$. Interchanging $u$ and $v$ if necessary, we may assume that $L(y)=\{a,b,u\}$. Then $L(c)=\{a,b\}$, since $L(c)\subseteq L(y)$ and no two vertices have the same label of size three. The neighborhood of $y$ is $\{c,a,b,u\}$, and it contains the edges $ca$ and $cb$. Since $h_y\le h\le2$, we have $h=2$, and none of $ab,au,bu$ is an edge. As $uv\notin E(G)$, the two root edges are $av$ and $bv$. Moreover, $cv\notin E(G)$. Thus the vertices $x,y,v,c,a,b,u$, in the roles of $x,y,a,b,i,j,k$, satisfy~\eqref{diamond}, contrary to Proposition~\ref{forbidden}. By symmetry, $|\pi(W_{uv})|\ge2$.

Since $J_0$ is $2$-connected, Menger's theorem gives two disjoint paths in $J_0$ from $\pi(W_{ab})$ to $\pi(W_{uv})$. If an end $c$ of one of these paths does not belong to $W_{ab}\cup W_{uv}$, then $c=s_y$ for a leaf $y$ in the corresponding set, and we add the edge $cy$ to the path. This gives the required paths in $J$.
\end{proof}

Recall that $b_{uv}$ counts the common neighbors of $u$ and $v$ in $J$, and $\lambda_{uv}$ counts all their common neighbors in $G$. If $u$ and $v$ have four common neighbors in $G$, we can apply Lemmas~\ref{pairing} and~\ref{disk-reduction} to $x$, the ends of the two paths from Lemma~\ref{four-routes} and a fourth common neighbor. In the notation of Lemma~\ref{disk-reduction}, let $Z=Z_1\cup\cdots\cup Z_k$. Each component of $H[Z]$ lies in one of the sets $Z_i$, so its set of neighbors outside $Z$ is a clique with at most three vertices in $H'$.

\begin{lemma}\label{opposite-pair}
Let $u,v,a,b$ be the four roots, and suppose that $uv,ab\notin E(G)$ and $b_{uv},b_{ab}\ge2$. If $\lambda_{uv}\ge4$, then $b_{ab}=2$ and no component of $J-W_{ab}$ sees both $a$ and $b$.
\end{lemma}
\begin{proof}
By Lemma~\ref{four-routes}, there are two disjoint paths $P_1,P_2$ in $J$ such that $P_i$ joins a vertex $w_i\in W_{ab}$ to a vertex $t_i\in W_{uv}$ for $i=1,2$. Since $\lambda_{uv}\ge4$, there is a common neighbor $t$ of $u$ and $v$ distinct from $x,t_1,t_2$, where possibly $t\in\{a,b\}$. Let
\[
 H=G-\{u,v\}\qquad\text{and}\qquad B=\{x,t_1,t_2,t\}.
\]
By Lemma~\ref{deletecommon}, the graph $H-B$ is connected and sees all four vertices of $B$. Hence, by Lemma~\ref{pairing}, some pairing of the vertices of $B$ is not realized in $H$. Let $Z_1,\ldots,Z_k$ and $H'$ be as in Lemma~\ref{disk-reduction}, and let $Z=Z_1\cup\cdots\cup Z_k$. We show that one of $a,b$ lies in $Z$, and then read off the conclusion from the component of $H[Z]$ that contains it.

Suppose first that neither $a$ nor $b$ belongs to $Z$. For $i=1,2$, delete the vertices of $Z$ from the sequence of vertices of $P_i$. Any two consecutive vertices of the remaining sequence are adjacent in $H'$. Indeed, either they are consecutive on $P_i$, or the deleted vertices between them lie in one component of $H[Z]$. Thus the remaining sequences are the vertex sequences of two disjoint paths $P_1',P_2'$ in $H'$, where $P_i'$ ends at $t_i$ and possibly consists of $t_i$ alone. The first vertex of $P_i'$ is adjacent to both $a$ and $b$ in $H'$. This holds if $w_i\notin Z$, and otherwise $a$, $b$ and the first vertex of $P_i'$ are neighbors of the component of $H[Z]$ containing $w_i$. Both paths avoid $x$, $a$ and $b$. In the disk embedding of $H'$, add a vertex outside the disk and join it to $x,t_1,t_2$ without crossings, and then contract each of $P_1'$ and $P_2'$ to a vertex. The resulting planar graph contains a $K_{3,3}$ subgraph, with $a$, $b$ and the new vertex in one part and $x$ and the two contracted vertices in the other. This is impossible.

By symmetry, we may therefore assume that $a\in Z$. Let $U$ be the vertex set of the component of $H[Z]$ containing $a$, and let $T=N_H(U)$. Then $|T|\le3$ and $x\in T$, since $x$ is adjacent to $a$ and $x\notin Z$. Each $P_i$ starts in $U\cup T$, since $w_i$ is adjacent to $a$, and ends outside $U$, since $t_i\in B$. Both paths avoid $x$ and $b$, so each of them contains a vertex of $T\setminus\{x,b\}$. Since the paths are disjoint, $|T|=3$ and $b\notin T$.

Suppose that $b\in U$. Then $N_H(x)=\{a,b\}\subseteq U$, and therefore
\[
 N(U\cup\{x\})\subseteq \{u,v\}\cup(T\setminus\{x\}).
\]
The set on the right has four vertices, and at least one of $t_1,t_2,t$ lies neither in it nor in $U\cup\{x\}$. Hence it is a cut of order four. It isolates a vertex, which is not in $U\cup\{x\}$. Thus $T\setminus\{x\}$ consists of two of the vertices $t_1,t_2,t$. Together with $u$ and $v$ they span a $K_{2,2}$ subgraph whose vertex set is a cut, contrary to Lemma~\ref{separator}.

Hence $b\notin U\cup T$. Each vertex of $W_{ab}$ lies in $U\cup T$, since it is adjacent to $a$, and outside $U$, since it is adjacent to $b$. Consequently $W_{ab}\subseteq T\setminus\{x\}$. As $b_{ab}\ge2$, we obtain $b_{ab}=2$ and $T=\{x\}\cup W_{ab}$. Every path from $a$ to $b$ in $H$ meets $T$. A component of $J-W_{ab}$ that sees both $a$ and $b$ would give a path from $a$ to $b$ in $H$ that avoids $T$.
\end{proof}

Lemma~\ref{opposite-pair} restricts the pairs of roots that can have three common neighbors in $J$, and its last conclusion excludes the only remaining arrangement of these pairs.

\begin{proposition}\label{no4}
The graph $G$ has no vertex of degree four, and $G$ is $5$-connected.
\end{proposition}
\begin{proof}
Suppose that $G$ has a vertex of degree four, and let $x$ and the associated notation be as above. Let $\mathcal P$ be the family of all pairs $ij$ of nonadjacent roots with $b_{ij}\ge3$. We first determine $\mathcal P$. Every root $i$ lies in a member of $\mathcal P$, since the right-hand side of~\eqref{four-sum} exceeds $2(3-c_i)$. For each pair $ij\in\mathcal P$ we have $\lambda_{ij}\ge4$, since $x$ is a common neighbor of $i$ and $j$. By Lemma~\ref{opposite-pair}, any two members of $\mathcal P$ have a common root. A family of pairwise intersecting pairs that covers four roots consists of the three pairs containing a fixed root. Hence we can name the roots $0,1,2,3$ so that $\mathcal P=\{01,02,03\}$. In particular, all root edges join two of the roots $1,2,3$.

Suppose that $h=2$. We may assume that the root edges are $12$ and $13$. Applying~\eqref{mark-ineq} with $i=2$ and $T=\{3\}$ gives $b_{23}\ge2$. The roots $2$ and $3$ have the two further common neighbors $1$ and $x$, so $\lambda_{23}\ge4$. Lemma~\ref{opposite-pair}, applied to the pairs $23$ and $01$, gives $b_{01}=2$, a contradiction.

Hence $h\le1$, and we may assume that $12$ is the root edge if there is one. Then $C_3=\varnothing$ and $e(\{1,2\})=h$, so~\eqref{mark-ineq} with $i=3$ and $T=\{1,2\}$ gives $b_{13}+b_{23}\ge4$. Neither $13$ nor $23$ belongs to $\mathcal P$, so $b_{13}=b_{23}=2$. Applying Lemma~\ref{opposite-pair} to the pairs $02$ and $13$, and then to the pairs $01$ and $23$, we find that no component of $J-W_{13}$ sees both $1$ and $3$, and no component of $J-W_{23}$ sees both $2$ and $3$.

Since $|W_{01}|\ge3>|W_{13}|$, some component of $J-W_{13}$ contains a vertex of $W_{01}$. Let $C$ be its vertex set. Then $C$ sees $0$ and $1$, and so it does not see $3$. We claim that $C$ consists of a single vertex $y$ of degree four with $h_y\ge2$. Suppose first that $C$ does not see $2$. Then $N(C)\subseteq\{0,1\}\cup W_{13}$. This set is a cut of order four that separates $C$ from $\{x,3\}$, so it isolates a vertex, which is the only vertex of $C$. Its neighborhood $\{0,1\}\cup W_{13}$ contains the two edges from $1$ to $W_{13}$. Suppose next that $C$ sees $2$. Since $C$ does not see $3$, it is disjoint from $W_{23}$. Every neighbor of $C$ in $W_{13}$ belongs to $W_{23}$, since otherwise this neighbor and $C$ would form a connected subset of $V(J)\setminus W_{23}$ that sees both $2$ and $3$. Hence
\[
 N(C)\subseteq\{0,1,2\}\cup(W_{13}\cap W_{23}).
\]
Every vertex of $W_{13}\cap W_{23}$ has label $\{1,2,3\}$, so there is at most one such vertex. As before, $N(C)$ is a cut that separates $C$ from $\{x,3\}$, so $N(C)=\{0,1,2,z\}$ for some $z\in W_{13}\cap W_{23}$, and $C$ consists of a single vertex. Its neighborhood contains the edges $z1$ and $z2$. This proves the claim. Since $h_y\ge2>h$, the claim contradicts the choice of $x$.

Thus $G$ has no vertex of degree four. Since every cut of order four isolates a vertex of degree four, $G$ has no cut of order four. By Lemma~\ref{separator} and $n\ge8$, $G$ is $5$-connected.
\end{proof}

\section{Cuts of order five and neighborhoods}\label{five}

By Proposition~\ref{no4}, the graph $G$ is $5$-connected, so Lemma~\ref{two-sides} applies with $k=5$. In this section we first study the nontrivial separations of order five and show that two vertices with at least four common neighbors lie together in the cut of such a separation. We then fix a smallest side $A$ of such a separation, or $A=V(G)$ if there is none, and study the neighborhoods of the vertices of $A$. The notation of Section~\ref{fourcut} is no longer used.

By Lemma~\ref{two-sides}, both sides of a nontrivial separation of order five have at least four vertices. To apply Lemma~\ref{atom} we must exclude a side with exactly four vertices.

\begin{lemma}\label{five-size}
Both sides of every nontrivial separation of order five have at least five vertices.
\end{lemma}
\begin{proof}
Suppose that $(X,R,Y)$ is a nontrivial separation of order five with $|X|=4$. Every vertex of $R$ has at least two neighbors in $X$. Otherwise some $r\in R$ has a unique neighbor $a\in X$, and $(X\setminus\{a\},(R\setminus\{r\})\cup\{a\},Y\cup\{r\})$ is a nontrivial separation of order five with a side of size three, contrary to Lemma~\ref{two-sides}.

For $u\in X$ let $R_u=N(u)\cap R$. Let $e=uv$ be an edge of $G[X]$. Then $N(u)\cup N(v)\subseteq X\cup R$, so $|N(u)\cup N(v)|\le9$. Since $d(u),d(v)\ge5$, this gives $c_e\ge1$. If $c_e=1$, then $e$ is tight by the remark following~\eqref{eight}. If $\{u,v\}$ does not see $R$, then $|N(u)\cup N(v)|=8$ and~\eqref{eight} holds. In that case both $u$ and $v$ have degree five, $c_e=2$, $q_e=3$ and $e$ is tight. The graph $G[X]$ is connected and has four vertices, so it is a path, a star, a four-cycle, a triangle with a pendant edge, $K_4$ minus an edge, or $K_4$. We consider these six cases in turn.

\case{1}{$G[X]$ is a path.} Let $e$ and $e'$ be its two end edges. The ends of $e$ have only three vertices of $X$ in the union of their neighborhoods, so they see $R$ by~\eqref{small-side}. The same holds for $e'$. Since $e$ and $e'$ are disjoint, this contradicts Lemma~\ref{two-sides}.

\case{2}{$G[X]$ is a star.} Each of the three leaves has at least four neighbors in $R$, so the leaves have at least two common neighbors in $R$. Together with the center of the star, this gives a $K_{3,3}$ subgraph, contrary to Lemma~\ref{separator}.

\case{3}{$G[X]$ is complete.} Each set $R_u$ has at least two vertices. The ends of every edge of $G[X]$ have two common neighbors in $X$, so the four sets $R_u$ are pairwise disjoint by~\eqref{local}. This is impossible, since $|R|=5$.

\case{4}{$G[X]$ consists of a triangle $abc$ and an edge $ad$.} We have $|R_b|,|R_c|\ge3$ and $|R_b\cap R_c|\le1$, so $R_b\cup R_c=R$. By Lemma~\ref{two-sides}, $R_a\cup R_d\ne R$. Since $|R_d|\ge4$, it follows that $|R_d|=4$ and $R_a\subseteq R_d$, and therefore $2\le|R_a|\le c_{ad}\le2$. The set $R_a$ has at most one vertex in common with each of $R_b$ and $R_c$, so it has exactly one vertex in common with each of them. Thus $c_{ab}=c_{ac}=2$. Since $\{a,d\}$ does not see $R$, the edge $ad$ is tight and $q_{ad}=3$. The set $A_{ad}$ consists of $b$ and $c$, and each of them has degree at most one in $F_{ad}$ by Lemma~\ref{contract}. This contradicts $q_{ad}=3$.

\case{5}{$G[X]$ is a four-cycle.} Let the cycle be $0123$. By Lemma~\ref{two-sides}, in each of the two pairs of opposite edges at least one edge has ends that do not see $R$. We may assume that $01$ and $12$ are such edges. Then~\eqref{eight} holds for $01$ and $12$, so each of the vertices $0,1,2$ has degree five and exactly three neighbors in $R$. Let $r$ be the vertex of $R$ adjacent to neither $0$ nor $1$, and let $s$ be the vertex of $R$ adjacent to neither $1$ nor $2$. Since every vertex of $R$ has at least two neighbors in $X$, the vertex $r$ is adjacent to $2$ and $3$, and $s$ is adjacent to $0$ and $3$. In particular $r\ne s$, and $R_1=R\setminus\{r,s\}$. Let $u$ be the vertex of $R\setminus\{r\}$ not adjacent to $0$. Then $u\ne s$, so $u$ is adjacent to $1$.

The parts of $F_{01}$ are $A_{01}=\{3,s\}$ and $B_{01}=\{2,u\}$. Since $s$ is not adjacent to $2$ and $q_{01}=3$, the edges $32$, $3u$ and $su$ are present. Thus $3$ has degree two in $F_{01}$, and since $01$ is tight, Lemma~\ref{contract} gives $c_{03}\le1$. Hence $c_{03}=1$ and $03$ is tight. Now $u$ is adjacent to $3$ but not to $0$, so $B_{03}$ contains $2$ and $u$, and $1\in A_{03}$ is adjacent to both. Since $\gamma_1=c_{01}=2$ in $F_{03}$, this contradicts Lemma~\ref{contract}.

\case{6}{$G[X]$ is $K_4$ minus an edge.} Let $cd$ be the missing edge and let $a,b$ be the other two vertices. The sets $R_a$ and $R_b$ are disjoint, and each has at least two vertices. Each of $R_c$ and $R_d$ has at least three vertices and at most one vertex in common with each of $R_a$ and $R_b$. Hence $R_c$ contains a vertex $r$ outside $R_a\cup R_b$, so $|R_a|=|R_b|=2$ and $R=R_a\cup R_b\cup\{r\}$. Since every vertex of $R$ has at least two neighbors in $X$, we can write
\[
 R_a=\{\alpha,\alpha'\},\qquad R_b=\{\beta,\beta'\},\qquad
 R_c=\{r,\alpha,\beta\}\qquad\text{and}\qquad R_d=\{r,\alpha',\beta'\}.
\]
For every edge of $G[X]$, the union of the neighborhoods of its ends has size eight, so every edge of $G[X]$ is tight and its graph $F_e$ has three edges. The parts of $F_{ac}$ are $\{d,\alpha'\}$ and $\{r,\beta\}$. Since $d$ is not adjacent to $\beta$, the other three possible edges are present. In particular, $r$ has degree two in $F_{ac}$ and is adjacent to $\alpha'$. The same argument applied to $ad$, $bc$ and $bd$ shows that $r$ is adjacent to $\alpha$, $\beta'$ and $\beta$, respectively. Thus $\gamma_r=c_{cr}\ge2$ in $F_{ac}$, which contradicts Lemma~\ref{contract}, since $ac$ is tight.
\end{proof}

We now fix sets $A,R,B$ for the rest of the paper. If $G$ has a nontrivial separation of order five, we let $(A,R,B)$ be such a separation with $|A|$ minimum. By Lemmas~\ref{two-sides},~\ref{five-size} and~\ref{atom}, the graphs $G[A]$ and $G[B]$ are then connected, $B$ sees $R$, every vertex of $R$ has at least two neighbors in $A$, and $A$ does not contain two disjoint connected sets each of which sees $R$. If $G$ has no nontrivial separation of order five, we let $A=V(G)$ and $R=B=\varnothing$. In both cases, by Lemma~\ref{atom},
\begin{equation}\label{atom-five}
 \text{the cut of every nontrivial separation of order five is disjoint from $A$.}
\end{equation}

Our next aim is to show that two vertices with at least four common neighbors lie in the cut of a nontrivial separation of order five. By~\eqref{atom-five}, this bounds the number of common neighbors of a vertex of $A$ and any other vertex. Until the end of the proof of Proposition~\ref{bigcommon}, let $u,v$ be distinct vertices of $G$ such that $S=N(u)\cap N(v)$ has size $k\ge4$, and suppose that
\begin{equation}\label{poles-hyp}
 \text{no cut of a nontrivial separation of order five contains both $u$ and $v$.}
\end{equation}
We call $u$ and $v$ the \emph{poles}. They are nonadjacent by~\eqref{local}. Let $H=G-\{u,v\}$. We first obtain a plane embedding of $H$ with all vertices of $S$ on the outer face, and then derive a contradiction from Euler's formula.

\begin{lemma}\label{rim}
The graph $H$ has a plane embedding whose outer face is bounded by an induced cycle $C$ such that $S\subseteq V(C)$ and $H-V(C)$ is nonempty and connected.
\end{lemma}
\begin{proof}
The graph $H$ is $3$-connected. We first show that for any four vertices of $S$ there is an embedding of $H$ in a disk with these four vertices on its boundary. By Lemmas~\ref{deletecommon} and~\ref{pairing}, some pairing of the four vertices is not realized in $H$. We apply Lemma~\ref{two-paths} to $H$ with the four vertices in an order in which the two pairs of this pairing alternate. The first alternative fails. Suppose that there are $P,Q$ as in the second alternative, and let $T=P\cap Q$. Since $P\setminus Q$ and $Q\setminus P$ are nonempty, $|T|=3$. If $T\subseteq S$, then $H-T$ is connected by Lemma~\ref{deletecommon}, a contradiction. Hence at most two of the four vertices lie in $T$, and $P\setminus Q$ contains at least two of them. Thus $T\cup\{u,v\}$ is the cut of a nontrivial separation of order five, contrary to~\eqref{poles-hyp}. Therefore the third alternative holds.

Fix a plane embedding of $H$. By Lemma~\ref{whitney}, the facial cycles of $H$ do not depend on the embedding, so by the previous paragraph any four vertices of $S$ lie on a common facial cycle. We claim that two distinct facial cycles have at most two common vertices. Suppose that two facial cycles have three common vertices $a,b,c$, and add a new vertex adjacent to $a,b,c$ inside each of the two faces. Since $H$ is $3$-connected, $H-\{a,b,c\}$ is nonempty and each of its components sees $a,b,c$. Contracting one component to a vertex gives a planar graph with a $K_{3,3}$ subgraph, which is impossible. This proves the claim. Now fix three vertices of $S$. By the claim, all facial cycles that contain these three vertices coincide, so some facial cycle $C$ contains $S$. We choose the embedding so that $C$ bounds the outer face. By Lemma~\ref{whitney}, $C$ is induced and $H-V(C)$ is connected. Since $H$ has minimum degree at least three, $H-V(C)$ is nonempty.
\end{proof}

We fix the embedding and the cycle $C$ from Lemma~\ref{rim}. Let $J=V(C)$, $\ell=|J|$ and $I=V(H)\setminus J$. We call the vertices of $J$ and $I$ the \emph{boundary vertices} and the \emph{interior vertices}, respectively. We partition $V(H)\setminus S$ into the three sets
\[
 U=N(u)\setminus S,\qquad V=N(v)\setminus S\qquad\text{and}\qquad
 Q=V(H)\setminus(S\cup U\cup V),
\]
and we let $q_i=|Q\cap I|$, $q_b=|Q\cap J|$, $s=e(S)$ and $M=e(S,I)$. Since $C$ is induced and $H$ has minimum degree at least three, every boundary vertex has a neighbor in $I$. Every edge of $G[S]$ is an edge of $C$, and between two consecutive vertices of $S$ on $C$ that are not adjacent there is at least one further boundary vertex. Thus
\begin{equation}\label{rim-count}
 M\ge k\qquad\text{and}\qquad \ell\ge 2k-s.
\end{equation}
A connected subset of $I$ sees both poles precisely when it meets both $U$ and $V$. We next restrict the neighbors on $C$ of such sets. Choose one edge of $C$ between each pair of consecutive vertices of $S$ on $C$, and delete these $k$ edges from $C$. This partitions $J$ into the vertex sets of $k$ paths, each containing exactly one vertex of $S$. We call these sets \emph{intervals}. They depend on the choice of the deleted edges.

\begin{lemma}\label{rim-block}
Suppose that $I$ contains two disjoint connected sets each of which sees both poles. Then, for every choice of the intervals, each of the two sets has neighbors in at most two intervals.
\end{lemma}
\begin{proof}
Suppose that the first set has neighbors in three intervals. Partition $J$ into the vertex sets of three paths of $C$, each of which is a union of intervals and contains one of these three intervals. Each of the three sets sees both poles and the first set, and any two of them are joined by an edge of $C$. Contract each of the three sets and the first set to a vertex, and contract the second set together with $u$ to a vertex, which is then adjacent to $v$. The six resulting vertices are pairwise adjacent, so $G$ has a $K_6$ minor, contrary to Lemma~\ref{linkless}.
\end{proof}

When two such sets partition $I$, the induced four-cycles through certain edges of $C$ give a lower bound on $M$.

\begin{lemma}\label{transition}
Suppose that $I$ is partitioned into two connected sets $I_1,I_2$ each of which sees both poles.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $k=4$. Each of $I_1,I_2$ has exactly two neighbors in $S$, and these two pairs of vertices are disjoint.
\item Some edge between $I_1$ and $I_2$ has both ends adjacent to vertices of $S$.
\item If $\ell\ge5$, then $M\ge8$. If $\ell=4$, then $M\ge6$ and $q_i\ge3$.
\end{enumerate}
\end{lemma}
\begin{proof}
Each interval contains one vertex of $S$, and each vertex of $S$ has a neighbor in $I$. Hence (i) follows from Lemma~\ref{rim-block}. Let $S_1$ and $S_2$ be the sets of neighbors of $I_1$ and $I_2$ in $S$. The vertices of $S_1$ and $S_2$ do not alternate on $C$, since otherwise the plane graph $H$ would contain two disjoint paths with interior vertices in $I$ that join the vertices of $S_1$ and the vertices of $S_2$, respectively. Thus the cyclic order of $S$ along $C$ is $a,b,b_2,a_2$, where $S_1=\{a,a_2\}$ and $S_2=\{b,b_2\}$.

We next show that $ab$ is an edge of $C$, and that every boundary vertex between $a$ and $a_2$ on $C$ has all its interior neighbors in $I_1$. Let $y$ be a boundary vertex outside $S$. Recall that $y$ has a neighbor in $I$, and that the intervals can be chosen so that $y$ lies in the interval of either of the two vertices of $S$ closest to $y$ on $C$. If $y$ lies between $a$ and $b$ and has a neighbor in $I_1$, we choose the intervals so that $y$ lies in the interval of $b$. Then $I_1$ has neighbors in three intervals, contrary to Lemma~\ref{rim-block}. The case that $y$ has a neighbor in $I_2$ is symmetric. Hence no boundary vertex lies between $a$ and $b$, and $ab$ is an edge of $C$. If $y$ lies between $a$ and $a_2$ and has a neighbor in $I_2$, then $I_2$ has neighbors in three intervals, which is again impossible. By symmetry, $a_2b_2$ is an edge of $C$, and every boundary vertex between $b$ and $b_2$ has all its interior neighbors in $I_2$.

Let $a'$ and $b'$ be the neighbors on $C$ of $a$ and $b$, respectively, that are different from $b$ and $a$. By the previous paragraph, all interior neighbors of $a'$ lie in $I_1$ and all interior neighbors of $b'$ lie in $I_2$. Let $I_a=N(a)\cap I$ and $I_b=N(b)\cap I$, so that $I_a\subseteq I_1$ and $I_b\subseteq I_2$. The common neighbors of $a$ and $b$ are exactly $u$ and $v$, so the parts of $F_{ab}$ are $I_a\cup\{a'\}$ and $I_b\cup\{b'\}$, and $q_{ab}\ge3$ by~\eqref{q-bound}. There is no edge from $a'$ to $I_b$ or from $b'$ to $I_a$.

If $\ell\ge5$, then $a'b'$ is not an edge, so at least three edges join $I_a$ to $I_b$, and hence $|I_a|+|I_b|\ge4$. Applying this to the disjoint edges $ab$ and $a_2b_2$ gives $M\ge8$. If $\ell=4$, then $a'b'$ is an edge, so at least two edges join $I_a$ to $I_b$, and $|I_a|+|I_b|\ge3$. As before, $M\ge6$. In this case $J=S$, and each edge from a pole to a vertex of $S$ lies in two triangles formed with vertices of $S$. By~\eqref{local}, every interior neighbor of a vertex of $S$ therefore belongs to $Q$. No interior vertex is adjacent to three vertices of $S$, since together with the poles this would give a $K_{3,3}$ subgraph. Hence $q_i\ge M/2\ge3$. This proves (iii). In both cases some edge joins $I_a$ to $I_b$, which proves (ii).
\end{proof}

We use the edge in (ii) to show that at most two vertices cover all edges between $U$ and $V$ inside $I$.

\begin{lemma}\label{cover}
There is a set $W\subseteq I\setminus Q$ with $|W|\le2$ such that $G[I\setminus W]$ has no edge between $U$ and $V$. Moreover, $W$ can be chosen so that the conclusions of Lemma~\ref{transition}\textup{(iii)} hold if $|W|=2$.
\end{lemma}
\begin{proof}
We first show that $I$ does not contain three pairwise disjoint connected sets each of which sees both poles. Suppose that it does. Since $G[I]$ is connected, we can enlarge these sets to a partition of $I$ into connected sets $P_1,P_2,P_3$ such that $P_2$ sees both $P_1$ and $P_3$. Apply Lemma~\ref{transition} to the two partitions
\[
 (P_1,P_2\cup P_3)\qquad\text{and}\qquad (P_1\cup P_2,P_3).
\]
By Lemma~\ref{transition}(i), $P_1$ and $P_1\cup P_2$ have the same two neighbors in $S$, and these two vertices have no neighbor in $P_2\cup P_3$. Hence $P_2$ has no neighbor in $S$. By Lemma~\ref{transition}(ii) for the first partition, some edge between $P_1$ and $P_2\cup P_3$ has both ends adjacent to vertices of $S$, and its end outside $P_1$ therefore lies in $P_3$. Now $P_1\cup P_3$ is connected and sees all four vertices of $S$, and $P_2$ is a connected set disjoint from it that sees both poles. This contradicts Lemma~\ref{rim-block}.

Consequently, the bipartite graph formed by the edges between $I\cap U$ and $I\cap V$ has no matching of size three. By K\H{o}nig's theorem, it has a vertex cover $W$ of size at most two, which we choose of minimum size. If $|W|=2$, this graph has two disjoint edges. Their vertex sets can be enlarged to a partition of $I$ into two connected sets each of which sees both poles, and Lemma~\ref{transition} applies.
\end{proof}

We now count edges and triangles. Let $n_0=|V(H)|$ and $m_0=|E(H)|$, let $F$ be the number of bounded triangular faces of $H$, and let $\beta=h_u+h_v$. Since $u$ and $v$ are nonadjacent, $\beta$ is the number of triangles of $G$ that contain a pole. We have
\[
 d(u)+d(v)=n_0+k-q_i-q_b,\qquad
 2m_0\le4n_0-4-\ell+F\qquad\text{and}\qquad t(G)\ge F+\beta.
\]
The second relation follows from Euler's formula, since the outer face of $H$ has length $\ell$ and every bounded face that is not triangular has length at least four. Substituting $n=n_0+2$ and $m=m_0+d(u)+d(v)$ into the definition of $D(G)$ gives
\begin{equation}\label{Dface}
 2D(G)\le6k-6q_i-6q_b+6-3\ell+F-2\beta.
\end{equation}
Let $M_0=e(S,Q\cap I)$ and $r=e(S,Q\cap J)$. Since $C$ is induced, $r\le2q_b$. An edge of $G$ lies in a triangle with a pole precisely when both its ends are adjacent to that pole. The $s$ edges of $G[S]$ are counted twice in $\beta$. Exactly $2k-2s$ edges of $C$ have one end in $S$, and $r$ of them have the other end in $Q$. Counting also the $M-M_0$ edges from $S$ to $I\setminus Q$ and the edges inside $U$ and inside $V$, we obtain
\begin{equation}\label{beta}
 \begin{aligned}
 \beta&=2s+(2k-2s-r)+(M-M_0)+e(U)+e(V)\\
      &\ge2k-r+M-M_0.
 \end{aligned}
\end{equation}
The next lemma bounds $F$. It uses the set $W$ from Lemma~\ref{cover} to control the triangular faces that contain no edge counted in~\eqref{beta}.

\begin{lemma}\label{face-bound}
Let $W$ be as in Lemma~\ref{cover} and let $p=|W|$. Then
\[
 F\le\beta-s+2\ell+4(q_i+p)-4-2k-M_0+\frac{r}{2}.
\]
\end{lemma}
\begin{proof}
Let $H_0=H[J\cup(Q\cap I)\cup W]$ with the embedding induced by that of $H$, let $m_1=|E(H_0)|$, and let $f_1$ be the number of bounded faces of $H_0$ whose entire boundary is a triangle. We first apply Euler's formula to $H_0$. If $H_0$ has $c$ components, we add $c-1$ edges inside faces to make it connected. This does not change the outer face, and it creates no face whose entire boundary is a triangle. The resulting graph has $\ell+q_i+p$ vertices and $m_1+c-1$ edges, its outer face has length $\ell$, and its bounded faces not counted by $f_1$ have length at least four. Hence
\begin{equation}\label{face-euler}
 2m_1\le 3\ell+4(q_i+p)-4+f_1.
\end{equation}

Each of the $f_1$ faces is also a face of $H$. Indeed, suppose that some component of $H-V(H_0)$ lies inside such a face. This component contains no vertex of $Q\cup W$, so by Lemma~\ref{cover} its vertex set lies in $U$ or in $V$. Then its neighbors in $G$ are among the three vertices of the triangle and one pole, contrary to the $5$-connectivity of $G$.

We now bound $F$ by counting pairs consisting of a bounded triangular face of $H$ and an edge on its boundary, where we only consider edges of the following two classes.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The edges of $H$ outside $G[S]$ whose ends have a common pole as a neighbor. There are $\beta-2s$ such edges. Each of them lies in a triangle with a pole, so by~\eqref{local} it lies on at most one triangular face of $H$.
\item The edges of $H_0$ with neither end in $S$. Exactly $\ell-2k+s$ of them are edges of $C$, and each of these lies on at most one bounded face. At most $m_1-\ell-M_0$ of them are not edges of $C$, and each of these lies on at most two faces.
\end{enumerate}
The ends of an edge of $G[S]$ have both poles as common neighbors, so by~\eqref{local} no triangle of $H$ contains two vertices of $S$.

We claim that every bounded triangular face of $H$ has an edge in one of the two classes. Consider such a face with no edge of class (i). If it contains a vertex of $S$, then its other two vertices belong to $Q$, and the edge joining them is in class (ii). Suppose that it contains no vertex of $S$. It has at most one vertex in $U$ and at most one in $V$. If it has two vertices in $Q$, the edge joining them is in class (ii). Otherwise it has one vertex in each of $U$, $V$ and $Q$. By Lemma~\ref{cover}, its vertex in $U$ or its vertex in $V$ belongs to $J\cup W$, and the edge from this vertex to the vertex in $Q$ is in class (ii). This proves the claim.

Some faces are counted more than once. Each of the $f_1$ faces is a bounded triangular face of $H$ all of whose edges belong to $H_0$. If it contains no vertex of $S$, it is counted three times in class (ii). If it contains a vertex of $S$ and a vertex of $U\cup V$, it is counted in both classes. Let $f_0$ be the number of the remaining faces among the $f_1$ faces, which consist of a vertex of $S$ and two vertices of $Q$. Each of them has two edges between $S$ and $Q$. An edge from $S$ to $Q\cap J$ is an edge of $C$ and lies on at most one bounded face, so $2f_0\le2M_0+r$. Altogether, the number of pairs counted is at least $F+f_1-f_0$, and therefore
\[
 F+f_1-f_0\le(\beta-2s)+(\ell-2k+s)+2(m_1-\ell-M_0).
\]
The lemma follows by substituting~\eqref{face-euler} and $f_0\le M_0+r/2$.
\end{proof}

Combining Lemma~\ref{face-bound} with~\eqref{Dface} and~\eqref{beta}, we see that the terms $M_0$ cancel, and we obtain a bound in terms of $\ell$ and $M$ that contradicts $D(G)\ge1$.

\begin{proposition}\label{bigcommon}
If two distinct vertices $u,v$ of $G$ satisfy $\lambda_{uv}\ge4$, then both $u$ and $v$ lie in the cut of some nontrivial separation of order five. In particular,
\begin{equation}\label{lambda}
 \lambda_{xz}\le3\qquad\text{for all $x\in A$ and all $z\in V(G)\setminus\{x\}$.}
\end{equation}
\end{proposition}
\begin{proof}
Suppose that the first assertion fails for $u$ and $v$. Then~\eqref{poles-hyp} holds and we can use the notation and the results above. Substituting the bound of Lemma~\ref{face-bound} and then~\eqref{beta} into~\eqref{Dface}, and using~\eqref{rim-count} and $r\le2q_b$, we obtain
\begin{equation}\label{big-main}
 \begin{aligned}
 2D(G)&\le2+4p-2q_i-6q_b-M+(2k-\ell-s)+\frac{3r}{2}\\
      &\le2+4p-2q_i-3q_b-M.
 \end{aligned}
\end{equation}
We show that
\begin{equation}\label{big-q}
 q_i=q_b=0.
\end{equation}
If $p\le1$, then $M\ge k\ge4$ by~\eqref{rim-count}, and~\eqref{big-main} gives $2D(G)\le2-2q_i-3q_b$. Since $D(G)\ge1$, this implies~\eqref{big-q}. If $p=2$, then the conclusions of Lemma~\ref{transition}(iii) hold by Lemma~\ref{cover}. If $\ell=4$, then $M\ge6$ and $q_i\ge3$, and~\eqref{big-main} gives $2D(G)<0$, a contradiction. Thus $\ell\ge5$ and $M\ge8$, and~\eqref{big-main} again gives $2D(G)\le2-2q_i-3q_b$ and hence~\eqref{big-q}.

By~\eqref{big-q}, the set $Q$ is empty. Then every bounded triangular face of $H$ has an edge of class (i) in the proof of Lemma~\ref{face-bound}, so $F\le\beta-2s$. Moreover, $\beta\ge2k+M\ge3k$ by~\eqref{beta} and~\eqref{rim-count}. Using~\eqref{Dface},~\eqref{rim-count} and $s\le k$, we obtain
\[
 2D(G)\le6k+6-3\ell-\beta-2s\le6+s-\beta\le6-2k<0,
\]
a contradiction. This proves the first assertion, and~\eqref{lambda} follows from~\eqref{atom-five}.
\end{proof}

We now turn to the neighborhoods of the vertices of $A$. Fix $v\in A$. We call the neighbors of $v$ the \emph{roots} at $v$, and we let
\[
 I_v=N(v)\cap A,\qquad U_v=N(v)\cap R\qquad\text{and}\qquad r_v=|U_v|.
\]
The vertices of $I_v$ are the \emph{internal roots} and those of $U_v$ are the \emph{roots in the cut}. We define a graph $H_v$ on $N(v)$ as follows. Two roots are joined by a \emph{red} edge if they are adjacent in $G$, and by a \emph{blue} edge if they are not adjacent in $G$ and have a common neighbor outside $N[v]$. For a blue edge $xy$, the vertices of $(N(x)\cap N(y))\setminus N[v]$ are the \emph{witnesses} of $xy$, and their number $b_{xy}$ is the \emph{weight} of $xy$. All notation for roots refers to the current center $v$.

For a root $x$, let $B_x$ be the set of its blue neighbors, let $c_x=c_{vx}$, and let $K_x=e(C_{vx})$. Thus $c_x$ is the number of red neighbors of $x$, which we call its \emph{red degree}, and $K_x$ is the number of red edges between red neighbors of $x$. By~\eqref{local}, $c_x\le2$ and $K_x\le1$. The nonisolated vertices of $F_{vx}$ in $A_{vx}$ are precisely the vertices of $B_x$, and each $y\in B_x$ has degree $b_{xy}$ in $F_{vx}$. By~\eqref{lambda}, every vertex outside $N[v]$ is adjacent to at most three roots. In particular, each vertex of $B_{vx}$ is adjacent to $x$ and to at most two other roots, so it has degree at most two in $F_{vx}$.

\begin{lemma}\label{blue}
For each root $x$ and every $T\subseteq B_x$,
\begin{equation}\label{blue-eq}
 7-2c_x+K_x\le
 \sum_{y\in B_x\setminus T} b_{xy}
   +\sum_{y\in T}(3-c_y)+e(T).
\end{equation}
Moreover, if at least one end of a blue edge $xy$ is internal, then $b_{xy}$ plus the number of common red neighbors of $x$ and $y$ is at most two.
\end{lemma}
\begin{proof}
We apply Lemma~\ref{contract} to the edge $e=vx$. Here $q_e=\sum_{y\in B_x}b_{xy}$, $c_e=c_x$ and $e(C_e)=K_x$, and $\gamma_y=c_y$ for every $y\in B_x$. Substituting these values and the formula for $s_e$ from~\eqref{q-bound} into~\eqref{spokes}, and using $D(G)\ge1$, we obtain~\eqref{blue-eq}. For the second assertion, note that the common neighbors of $x$ and $y$ include $v$, the witnesses of $xy$ and the common red neighbors of $x$ and $y$. The bound follows from~\eqref{lambda}, applied to an internal end of $xy$.
\end{proof}

The graphs $H_v$ are useful since they are planar. This follows from Lemmas~\ref{ydelta} and~\ref{cone}.

\begin{lemma}\label{aux}
The graph $H_v$ has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H_v$ is planar. If $r_v\le3$, then the graph obtained from $H_v$ by joining every two nonadjacent vertices of $U_v$ is also planar.
\item Every root has degree at least three in $H_v$, and every internal root has degree at least four. Every root of degree three in $H_v$ lies in $U_v$ and has a blue neighbor in $U_v$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), delete from $G$ all edges with both ends outside $N[v]$. By~\eqref{lambda}, each vertex outside $N[v]$ now has degree at most three. We delete those of degree at most one, contract an edge at each of those of degree two, and apply a $Y\Delta$-exchange at each of those of degree three. By Lemma~\ref{ydelta}, the resulting graph is linklessly embeddable. It is the cone over $H_v$, so $H_v$ is planar by Lemma~\ref{cone}. Suppose now that $r_v\le3$ and $R\ne\varnothing$. Before performing the operations above, we contract the connected set $B$ to a single vertex. Since $B$ sees $R$ and has no neighbor in $A$, this vertex is adjacent precisely to the roots in $U_v$ among all roots, and every blue edge with a witness in $B$ joins two vertices of $U_v$. The same operations then give the cone over the graph obtained from $H_v$ by joining every two nonadjacent vertices of $U_v$. If $R=\varnothing$, then $U_v=\varnothing$ and there is nothing to prove.

For (ii), let $x$ be a root. Each red edge with both ends in $B_x$ contributes to $c_y$ for both of its ends $y$, so $\sum_{y\in B_x}c_y\ge2e(B_x)$. Hence~\eqref{blue-eq} with $T=B_x$ gives $7-2c_x\le3|B_x|$, and so $d_{H_v}(x)=c_x+|B_x|\ge3$. If all blue edges at $x$ have weight at most two, then~\eqref{blue-eq} with $T=\varnothing$ gives $7-2c_x\le2|B_x|$, and so $d_{H_v}(x)\ge4$. Otherwise some blue edge at $x$ has weight at least three, and both its ends belong to $U_v$ by Lemma~\ref{blue}.
\end{proof}

Lemma~\ref{aux} has the following consequence. If $d(v)=5$ and $r_v\le3$, then every internal root is adjacent in $H_v$ to all other roots, so joining every two nonadjacent vertices of $U_v$ gives $K_5$, contrary to Lemma~\ref{aux}(i). Hence
\begin{equation}\label{five-four}
 r_v\ge4\qquad\text{for every $v\in A$ with $d(v)=5$.}
\end{equation}
In particular, if $R=\varnothing$, then every vertex of $G$ has degree at least six. We now show that the same holds for the vertices of $A$ when $R\ne\varnothing$. Until the end of the proof of Proposition~\ref{min-degree} we assume that $|R|=5$, and we let
\[
 a=|A|,\qquad b=e(A,R),\qquad h=e(R)\qquad\text{and}\qquad
 \eta=\sum_{y\in A}(d(y)-6)=2e(A)+b-6a.
\]
Suppose that some vertex of $A$ has four neighbors in $R$. We bound $b$ from above by Euler's formula and from below by considering the other vertices of $A$.

\begin{lemma}\label{fourR}
Every $x\in A$ satisfies $r_x\le4$. If $x\in A$ and $r_x=4$, then the graph $G[(A\setminus\{x\})\cup R]$ is connected and has a plane embedding in which the four vertices of $N(x)\cap R$ are incident with a common face, and
\begin{equation}\label{fourR-count}
 b+\eta\le2d(x)+2.
\end{equation}
\end{lemma}
\begin{proof}
Let $x\in A$ with $r_x\ge4$. We first show that $G[A]-x$ is connected and that $A\setminus\{x\}$ sees $R$. Let $M$ be the vertex set of a component of $G[A]-x$. Since $N(M)\subseteq\{x\}\cup R$ and $G$ is $5$-connected, $M$ sees at least four vertices of $R$. If $M$ consists of a single vertex, then this vertex is adjacent to $x$, since $G[A]$ is connected, and it has at least three common neighbors with $x$ in $R$, contrary to~\eqref{local}. Thus $|M|\ge2$. If $M$ sees exactly four vertices of $R$, then $N(M)$ is the cut of a nontrivial separation of order five and contains $x$, contrary to~\eqref{atom-five}. Hence $M$ sees $R$. Since $A$ does not contain two disjoint connected sets each of which sees $R$, the graph $G[A]-x$ has only one component, and $x$ does not see $R$. Thus $r_x=4$, which proves the first assertion.

Let $S=N(x)\cap R$, let $w$ be the vertex of $R\setminus S$, and let $H=G[(A\setminus\{x\})\cup R]$. Then $H$ is connected. Let $G'$ be the graph obtained from $G$ by contracting $B$ to a vertex $y$. The common neighbors of $x$ and $y$ in $G'$ are precisely the vertices of $S$, and $G'-\{x,y\}=H$. Moreover, $H-S$ is connected and sees all four vertices of $S$. By Lemma~\ref{pairing}, some pairing of the vertices of $S$ is not realized in $H$. We apply Lemma~\ref{two-paths} to $H$ with the vertices of $S$ in an order in which the two pairs of this pairing alternate. The first alternative fails. Suppose that there are $P,Q$ as in the second alternative, and let $X=(Q\setminus P)\cap A$. Since $|Q\setminus P|\ge2$ and $S\subseteq P$, the set $X$ is nonempty, and
\[
 N(X)\subseteq (P\cap Q)\cup\{x,w\}.
\]
The set on the right has at most five vertices and separates $X$ from $B$, so it is a cut of order five that contains $x$. By~\eqref{atom-five}, $X$ consists of a single vertex $z$. Then $d(z)=5$ and $z$ is adjacent to $x$. By~\eqref{five-four} and the first assertion, $r_z=4$, so $x$ and $z$ have at least three common neighbors in $R$, contrary to~\eqref{local}. Therefore the third alternative holds, and $H$ has a plane embedding in which the vertices of $S$ are incident with the outer face.

It remains to prove~\eqref{fourR-count}. The boundary walk of the outer face of $H$ has length at least $8-e(S)$. To see this, choose one occurrence of each vertex of $S$ on this walk. The four parts of the walk between cyclically consecutive chosen occurrences join four different pairs of vertices of $S$, and each part of length one is an edge of $G[S]$. Since $H$ is connected and has at least three vertices, every bounded face has length at least three. As $H$ has $a+4$ vertices, Euler's formula gives
\[
 e(A)+b+h-d(x)=|E(H)|\le3(a+4)-3-(8-e(S))=3a+1+e(S).
\]
Multiplying by two and using $e(S)\le h$ and the definition of $\eta$, we obtain~\eqref{fourR-count}.
\end{proof}

For the lower bound on $b$ we examine the neighborhoods of the other vertices of $A$ in this embedding.

\begin{lemma}\label{outer}
If $x\in A$ and $r_x=4$, then $r_w\ge2$ for every $w\in A\setminus\{x\}$.
\end{lemma}
\begin{proof}
Let $H$ be the plane graph from Lemma~\ref{fourR}, let $w\in A\setminus\{x\}$, and let $T_w=N(w)\cap V(H)$. We construct an outerplanar graph $L_w$ on $T_w$ that is a subgraph of $H_w$. Delete from $H$ every edge that has no end in $T_w$ and is not incident with $w$. By~\eqref{lambda}, each vertex of $H$ outside $T_w\cup\{w\}$ now has at most three neighbors, all of which are in $T_w$. For each such vertex, join its neighbors pairwise by edges drawn close to the edges at this vertex, and then delete the vertex and all parallel edges. The result is a plane graph in which $w$ is adjacent to all other vertices, and $L_w$ is obtained from it by deleting $w$. Thus $L_w$ is outerplanar. Two vertices of $T_w$ are adjacent in $L_w$ if and only if they are adjacent in $G$ or have a common neighbor in $V(H)\setminus N[w]$.

We claim that every $p\in T_w\cap A$ has degree at least three in $L_w$. By Lemma~\ref{aux}, $p$ has degree at least four in $H_w$. Since $p$ has no neighbor in $B$, no witness of a blue edge of $H_w$ at $p$ lies in $B$. If $w$ is adjacent to $x$, then $T_w=N(w)\setminus\{x\}$ and $x$ is not a witness, so $L_w$ contains all edges of $H_w$ at $p$ except possibly $px$, and the claim holds. Suppose that $w$ is not adjacent to $x$. Then $T_w=N(w)$, and an edge of $H_w$ at $p$ is missing in $L_w$ only if it is a blue edge whose unique witness is $x$. By~\eqref{lambda}, $x$ is adjacent to at most three roots at $w$, so at most two edges at $p$ are missing. Suppose that $p$ has degree at most two in $L_w$. Then $p$ has degree exactly four in $H_w$, and two of the blue edges at $p$ have weight one. The remaining $2-c_p$ blue edges at $p$ have weight at most two by Lemma~\ref{blue}. Hence~\eqref{blue-eq} with center $w$ and $T=\varnothing$ gives
\[
 7-2c_p\le2+2(2-c_p)=6-2c_p,
\]
a contradiction. This proves the claim.

Since $|T_w|\ge d(w)-1\ge4$, the outerplanar graph $L_w$ has at least two vertices of degree at most two. By the claim, both belong to $R$. Hence $r_w\ge2$.
\end{proof}

The resulting lower bound on $b$ shows that $A$ is small, and a count of the common neighbors of pairs of vertices of $A$ then gives a contradiction.

\begin{proposition}\label{min-degree}
Every $v\in A$ satisfies $d(v)\ge6$ and $r_v\le3$.
\end{proposition}
\begin{proof}
By~\eqref{five-four} and Lemma~\ref{fourR}, it suffices to show that no vertex of $A$ has four neighbors in $R$. Suppose that $|R|=5$ and that $r_x=4$ for some $x\in A$. We first show that $a\le7$. Since $G[A]$ is connected, $x$ has a neighbor $y\in A$. If $r_y=4$, then $x$ and $y$ have at least three common neighbors in $R$, contrary to~\eqref{local}. Hence $d(y)\ge6$ by~\eqref{five-four}, and therefore
\begin{equation}\label{min-ax}
 d(x)+4\le d(x)+d(y)-c_{xy}=|N(x)\cup N(y)|\le a+5.
\end{equation}
For each $w\in A\setminus\{x\}$ we have $r_w\ge2$ by Lemma~\ref{outer}, and $r_w=4$ if $d(w)=5$. Thus $r_w+2(d(w)-6)\ge2$. Summing these bounds over $w\in A\setminus\{x\}$ and adding the contribution of $x$ gives
\[
 b\ge2a+2\qquad\text{and}\qquad b+2\eta\ge 2(a-1)+4+2(d(x)-6)=2a+2d(x)-10.
\]
Together with~\eqref{fourR-count} and~\eqref{min-ax}, this implies $\eta\ge2a-12$ and $b\le2d(x)+14-2a\le16$. Since $b\ge2a+2$, we obtain $a\le7$, and $a\ge5$ by Lemma~\ref{five-size}.

We now count the common neighbors of pairs of vertices of $A$. For $z\in A\cup R$ let $d_A(z)=|N(z)\cap A|$. Two adjacent vertices of $A$ have at most two common neighbors by~\eqref{local}, and two nonadjacent vertices of $A$ have at most three by~\eqref{lambda}. Hence
\[
 \sum_{z\in A\cup R}\binom{d_A(z)}2\le3\binom a2-e(A).
\]
Since $\sum_z d_A(z)=2e(A)+b$, this is equivalent to $\sum_z d_A(z)^2\le3a(a-1)+b$. On the other hand, $\sum_z d_A(z)=6a+\eta\ge8a-12$, and every integer $d$ satisfies $d^2\ge5d-6$. Therefore
\[
 34a-90=5(8a-12)-6(a+5)
 \le\sum_{z\in A\cup R} d_A(z)^2\le3a(a-1)+b\le3a(a-1)+16.
\]
This is impossible, since $34a-90-3a(a-1)-16=3(a-5)(7-a)+a-1>0$ for $5\le a\le7$.
\end{proof}

\section[Proof of Theorem~\ref{main}]{Proof of Theorem~\hypersetup{linkcolor=black}\ref{main}}\label{move}

In this section we complete the proof by a discharging argument on the vertices of $A$. Charge will be sent along some of the edges of $G[A]$. To decide which end of an edge receives charge, we look for a facial cycle in a graph obtained from $H_v$ by deleting a root. The key point is that the two ends of an edge cannot both qualify. We first define the relation that directs the edges, then define the charges, and finally bound the final charge of a vertex $v\in A$ according to $d(v)$. Recall that $d(v)\ge6$ and $r_v\le3$ by Proposition~\ref{min-degree}.

Fix $v\in A$ and an internal root $x\in I_v$. Suppose that $d_{H_v}(x)=4$ and that $H_v-x$ is $3$-connected, and let $T=N_{H_v}(x)$. In a plane embedding of $H_v$, the face of $H_v-x$ that contains $x$ is bounded by a cycle $C$ of $H_v-x$ with $T\subseteq V(C)$. Let $L=V(H_v)\setminus(V(C)\cup\{x\})$. By Lemma~\ref{whitney}, $C$ is an induced cycle of $H_v-x$ and $L$ is connected in $H_v$. Every vertex of $C$ has degree at least three in $H_v-x$, so $L$ is nonempty and sees every vertex of $C$ in $H_v$. Note that $C$ may contain vertices outside $T$. We write $v\to x$ if $d_{H_v}(x)=4$, the graph $H_v-x$ is $3$-connected, and, for some plane embedding of $H_v$, each $i\in T$ is joined to a vertex of $L$ by an edge of $H_v$ that satisfies one of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The edge is red.
\item The edge is blue and has a witness that is not the unique witness of any blue edge of $C$.
\end{enumerate}
The restriction in (ii) will allow us to keep the cycle $C$ after one of the witnesses has been used to create a new edge.

We next describe how connected subsets of $H_v$ are realized in $G$. Let $P\subseteq V(H_v)\setminus N_{H_v}[x]$ be a nonempty set that is connected in $H_v$. Choose a spanning tree of $H_v[P]$ and, for each vertex of $T$ that $P$ sees in $H_v$, one edge of $H_v$ from $P$ to this vertex, where we choose a red edge whenever there is one. For each blue edge chosen, choose one of its witnesses, and let $X$ consist of $P$ and the chosen witnesses. We call $X$ an \emph{extension} of $P$ at $v$. It is a connected set in $G$ that sees in $G$ every vertex of $T$ that $P$ sees in $H_v$. Each chosen witness is adjacent to a vertex of $P$, so it is not adjacent to $x$, since otherwise this vertex of $P$ would be adjacent to $x$ in $H_v$. Thus
\begin{equation}\label{ext}
 X\cap N[x]=\varnothing\qquad\text{and}\qquad X\cap N[v]=P.
\end{equation}
If $v\to x$, we take $P=L$ and, for each $i\in T$ that has no red edge to $L$, we choose a blue edge from $L$ to $i$ and a witness as in (ii). A witness of an edge of the spanning tree is adjacent to two vertices of $L$, so by~\eqref{lambda} it is adjacent to at most one vertex of $C$. Hence no chosen witness is the unique witness of a blue edge of $C$. We call an extension of $L$ with this property a \emph{special extension} at $v$.

We compare a special extension at $v$ with an extension at $x$. For this comparison only three of the four vertices of $N_{H_x}(v)$ need to be seen.

\begin{lemma}\label{overlap}
Suppose that $v\to x$ and $d_{H_x}(v)=4$, and let $X$ be a special extension of $L$ at $v$. Let $P'\subseteq V(H_x)\setminus N_{H_x}[v]$ be a set that is connected in $H_x$ and sees at least three vertices of $N_{H_x}(v)$ in $H_x$, and let $Y$ be an extension of $P'$ at $x$. Then the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X\cap Y\ne\varnothing$.
\item $N(v)\cap N(x)$ consists of two vertices $a,b$, at least one of which belongs to $A$.
\item For every $w\in X\cap Y$, each neighbor of $w$ in $P'$ is adjacent to both $a$ and $b$ in $G$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $T'=N_{H_x}(v)$, $D=N(v)\cap N(x)$ and $c=|D|$. To prove (i), we find four disjoint connected sets that are adjacent to $v$, $x$ and $X$, at least three of which are adjacent to $Y$. The nonisolated vertices of $F_{vx}$ are the vertices of $T\setminus D$ and $T'\setminus D$, and each of these two sets has $4-c$ vertices. By Lemma~\ref{blue} and~\eqref{q-bound}, $F_{vx}$ has maximum degree at most two and at least $7-2c$ edges. Hence every vertex cover of $F_{vx}$ has at least $4-c$ vertices, and by K\H{o}nig's theorem $F_{vx}$ has a matching with $4-c$ edges. The vertex sets of the edges of this matching, together with the singletons in $D$, are four disjoint connected sets. Each of them sees $v$ and $x$ and contains a vertex of $T$ and a vertex of $T'$. Thus each of them sees $X$, and at least three of them see $Y$. By~\eqref{ext} and its analogue for $Y$, the sets $X$ and $Y$ contain neither $v$ nor $x$ and are disjoint from $T\cup T'$. If $X$ and $Y$ were disjoint, then the four sets together with $\{v\},\{x\},X,Y$ would give a $K_{4,4}-e$ minor, contrary to Lemma~\ref{linkless}. This proves (i).

Fix $w\in X\cap Y$. By~\eqref{ext}, $w$ lies outside $N[v]\cup N[x]$, so $w$ is one of the chosen witnesses in both extensions. Let $p\in L$ and $q\in P'$ be arbitrary neighbors of $w$. We will show that $D$ consists of two vertices, both adjacent to $q$. The vertex $q$ is adjacent to $x$, it is not adjacent to $v$, and $qv$ is not an edge of $H_x$. Hence $q$ and $v$ have no common neighbor outside $N[x]$, that is,
\begin{equation}\label{q-contact}
 N(q)\cap N(v)\subseteq \{x\}\cup D .
\end{equation}

Consider the following minor $G_1$ of $G$. Delete all edges with both ends outside $N[v]$ except $wq$, contract the edge $pw$ into $p$ and the edge $xq$ into $x$, and then remove the remaining vertices outside $N[v]$ by deletions, contractions and $Y\Delta$-exchanges as in the proof of Lemma~\ref{aux}. By Lemma~\ref{ydelta}, $G_1$ is linklessly embeddable. Its vertex set is $N[v]$, the vertex $v$ is adjacent to all roots, and $p$ is adjacent to $x$. We compare $G_1-v$ with $H_v$. Every edge of $H_v$ that is red or has a witness other than $w$ and $q$ is an edge of $G_1$. By~\eqref{q-contact}, the vertex $q$ is a witness only of blue edges with both ends in $D$, and $w$ is not adjacent to $x$. Hence $x$ is adjacent in $G_1$ to all vertices of $T$. The roots adjacent to $w$ are adjacent to $p$ in $G_1$, so any blue edge of $H_v$ with $w$ as a witness either is an edge of $G_1$ or has both its ends adjacent to $p$ in $G_1$. Since $p\in L$, it follows that $L$ is connected in $G_1$ and sees every vertex of $C$ in $G_1$.

Suppose that all edges of $C$ are edges of $G_1$. Partition $V(C)$ into the vertex sets of three paths $C_1,C_2,C_3$ of $C$, each containing a vertex of $T$. Contracting each of $C_1,C_2,C_3$ and $L$ to a vertex gives a $K_6$ minor of $G_1$ on these four vertices together with $v$ and $x$ (see Figure~\ref{fig:overlap}). This contradicts Lemma~\ref{linkless}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagrams]
 \begin{scope}
  \fill[black!11,rounded corners=9pt] (-.45,.39) rectangle (2.03,1.25);
  \fill[black!11,rounded corners=9pt] (2.97,.39) rectangle (5.45,1.25);
  \foreach \i/\xx in {p/0,w/1.58,q/3.42,x/5}
   \node[pt] (\i) at (\xx,.82) {$\i$};
  \node[pt] (v) at (2.5,-1) {$v$};
  \draw (v)--(p)--(w) (q)--(x)--(v);
  \draw[thick,dashed] (w)--(q);
 \end{scope}
 \begin{scope}[xshift=7.8cm]
  \foreach \i/\xx/\yy in {1/0/.45,2/2.5/1.45,3/5/.45}
   \node[pt,minimum size=6mm] (C\i) at (\xx,\yy) {$C_{\i}$};
  \node[mainpt] (L) at (.95,-1.15) {$L$};
  \node[mainpt] (X) at (4.05,-1.15) {$x$};
  \foreach \i in {1,2,3} \draw (L)--(C\i)--(X);
  \draw[thick] (C1)--(C2)--(C3)--(C1);
  \draw[thick,dashed] (L)--(X);
 \end{scope}
\end{tikzpicture}
\caption{A common witness $w$ and the contractions in the proof of Lemma~\ref{overlap}. On the left, the two shaded pairs are contracted. On the right, if all edges of $C$ are present, the five sets are pairwise adjacent and each of them sees $v$. The dashed edge comes from $wq$.}
\label{fig:overlap}
\end{figure}

Consequently, some edge $ab$ of $C$ is a blue edge of $H_v$ all of whose witnesses belong to $\{w,q\}$. Since $X$ is a special extension, $w$ is not the unique witness of $ab$. Thus $q$ is adjacent to $a$ and $b$, and~\eqref{q-contact} and $c\le2$ give $D=\{a,b\}$. In particular, $ab$ is the only edge of $C$ that is not an edge of $G_1$. Since $p$ and $q$ were arbitrary, this proves (iii) and the first part of (ii).

It remains to show that $a$ and $b$ are not both in $R$. Suppose that $a,b\in R$. We first show that $w\notin B$. If $w\in B$, then $q\in R$, since $q$ is adjacent to $w$ and to $x$. Then $U_x=\{a,b,q\}$, since $r_x\le3$. Every root at $x$ adjacent to $w$ lies in $U_x$, and $a,b\notin P'$, so $q$ is the only neighbor of $w$ in $P'$. Hence $w$ is not a witness of an edge of the spanning tree of $H_x[P']$, and the only edges from $P'$ to $N_{H_x}(v)$ that $w$ can witness are $qa$ and $qb$. These are red edges of $H_x$, so $w$ was not chosen for them. This contradicts $w\in Y$. Thus $w\notin B$, and $q\notin B$ since $q$ is adjacent to $x$. Now we repeat the construction of $G_1$, but first contract the connected set $B$ to a single vertex. This vertex is adjacent to all vertices of $U_v$ and to no other root, and $|U_v|\le3$. Removing it as before makes $U_v$ a clique. Thus $ab$ becomes an edge, and no other edge of $G_1$ is lost. Now all edges of $C$ are present, and we obtain a $K_6$ minor as above, a contradiction.
\end{proof}

If both $v\to x$ and $x\to v$ held, Lemma~\ref{overlap} would give four common neighbors for a pair of vertices that meets $A$.

\begin{proposition}\label{oneway}
There is no edge $vx$ of $G[A]$ such that both $v\to x$ and $x\to v$.
\end{proposition}
\begin{proof}
Suppose that $v\to x$ and $x\to v$. Let $L$ and $X$ be as above for $v\to x$, and let $L'\subseteq V(H_x)$ and $Y$ be the corresponding set and a special extension of $L'$ at $x$ for $x\to v$. Then $L'$ sees all four vertices of $N_{H_x}(v)$ in $H_x$, and $L$ sees all four vertices of $N_{H_v}(x)$ in $H_v$. Hence Lemma~\ref{overlap} applies to $v,x,X,L',Y$, and also to $x,v,Y,L,X$. By the first application, $N(v)\cap N(x)=\{a,b\}$ with $a\in A$ or $b\in A$, and there is a vertex $w\in X\cap Y$. As in the proof of Lemma~\ref{overlap}, $w$ has a neighbor $p\in L$ and a neighbor $q\in L'$. By Lemma~\ref{overlap}(iii), applied in both directions, $p$ and $q$ are adjacent to both $a$ and $b$. Thus $v,x,p,q$ are four distinct common neighbors of $a$ and $b$, contrary to~\eqref{lambda}.
\end{proof}

It remains to determine how many relations $v\to x$ hold for a given vertex $v\in A$. We call $x\in I_v$ a \emph{candidate} at $v$ if $d_{H_v}(x)=4$ and $H_v-x$ is $3$-connected. A candidate $x$ at $v$ \emph{fails} if $v\to x$ does not hold. A failed candidate requires two roots in the cut with special properties.

\begin{lemma}\label{obstruct}
Let $x$ be a failed candidate at $v$. Then there are distinct $i,j\in U_v$ such that $c_i\le1$, $c_j=0$ and $d_{H_v}(i)=4$. Moreover, of the four edges of $H_v$ at $i$, the edge $ij$ is blue of weight at least three, the edge $ix$ is either red or blue of weight two, and the other two edges are blue of weight one. In particular, $x$ is determined by $i$.
\end{lemma}
\begin{proof}
Let $T$, $C$ and $L$ be as in the definition of $v\to x$ for some plane embedding of $H_v$. Since $x$ fails, some $i\in T$ has no edge to $L$ that satisfies (i) or (ii). Since $C$ is induced, $i$ has exactly $d_{H_v}(i)-3\ge1$ neighbors in $L$, and all edges from $i$ to $L$ are blue. Let $z$ be a witness of such an edge. Then $z$ is the unique witness of a blue edge of $C$. By~\eqref{lambda}, $z$ is adjacent to at most three roots. Two of them are $i$ and a vertex of $L$, so the third is a neighbor of $i$ on $C$, and $z$ is the unique witness of the edge of $C$ from $i$ to this neighbor. Hence each such witness $z$ is a witness of only one edge from $i$ to $L$, and different witnesses correspond to different edges of $C$ at $i$. Therefore the weights of the edges from $i$ to $L$ sum to at most two.

Let us assign the value two to each red edge at $i$ and its weight to each blue edge at $i$. By~\eqref{blue-eq} with $T=\varnothing$, the sum of these values is at least seven. The edge $ix$ has value at most two by Lemma~\ref{blue}. If the weights of the edges from $i$ to $L$ sum to two, then both edges of $C$ at $i$ are blue of weight one, and the sum of all values is at most six. Hence $i$ has exactly one neighbor in $L$, so $d_{H_v}(i)=4$, and the edge from $i$ to $L$ and one edge of $C$ at $i$ are blue of weight one. Let $ij$ be the other edge of $C$ at $i$. Its value is at least three, so it is blue of weight at least three. By Lemma~\ref{blue}, $i,j\in U_v$. Moreover, $c_i\le1$, with equality if and only if $ix$ is red. Applying~\eqref{blue-eq} at $i$ with $T=\{j\}$ gives
\[
 7-2c_i\le 1+1+2(1-c_i)+3-c_j.
\]
Hence $c_j=0$, and equality holds, so $ix$ has weight two if it is blue. Among the four edges at $i$, the edge $ix$ is the only one that is red or blue of weight two, so $x$ is determined by $i$.
\end{proof}

We now define the charges. Each $v\in A$ receives the initial charge $18(d(v)-6)-4h_v$. For each edge $vx$ of $G[A]$ with $v\to x$, we move $7/2$ units of charge from $x$ to $v$. By Proposition~\ref{oneway}, charge moves along each edge in at most one direction. For $v\in A$ and $x\in I_v$, let $\Delta_x=7/2$ if $v\to x$, let $\Delta_x=-7/2$ if $x\to v$, and let $\Delta_x=0$ otherwise. To account for the edges from $v$ to $R$, we consider the quantity
\begin{equation}\label{Wcharge}
 W(v)=18(d(v)-6)-4h_v+\sum_{x\in I_v}\Delta_x
                  +\sum_{i\in U_v}(18-2c_i),
\end{equation}
where $c_i=c_{vi}$ as before. The assumption $D(G)\ge1$ bounds the sum of these quantities from above.

\begin{lemma}\label{total}
If $R=\varnothing$, then $\sum_{v\in A}W(v)<0$. If $|R|=5$, then
\[
 \sum_{v\in A}W(v)\le144-16e(R).
\]
\end{lemma}
\begin{proof}
The terms $\Delta_x$ cancel in pairs when we sum over $v\in A$. Suppose first that $R=\varnothing$, so that $A=V(G)$. Since $\sum_v d(v)=2m$ and $\sum_v h_v=3t(G)$, we obtain
\[
 \sum_{v\in A} W(v)=36m-108n-12t(G)=12D(G)-324<0
\]
by Lemma~\ref{initial}.

Suppose now that $|R|=5$. Let $h=e(R)$, $\tau=t(G[R])$ and $b=e(A,R)$. For $j\in\{0,1,2\}$ let $t_j$ be the number of triangles of $G$ with exactly $j$ vertices in $R$ and $3-j$ vertices in $A$. Since $G[B]$ is connected and $B$ sees $R$, contracting $B$ to a vertex gives a proper minor of $G$ of order at least seven, in which the new vertex contributes $6-h$ to the potential. Since $D(G[R])=3h-\tau-18$, this gives
\[
 0\ge g_R(A)+(3h-\tau-18)+(6-h),\qquad\text{that is,}\qquad g_R(A)\le12-2h+\tau.
\]
We have $\sum_{v\in A}d(v)=2e(A)+b$ and $\sum_{v\in A}h_v=3t_0+2t_1+t_2$, and the sum of $c_e$ over all edges $e$ between $A$ and $R$ is $2t_1+2t_2$. Thus~\eqref{Wcharge} gives
\[
 \sum_{v\in A}W(v)
 =12\bigl(3(e(A)+b)-9|A|-t_0-t_1-t_2\bigr)+4t_2
 =12g_R(A)+4t_2.
\]
Each edge of $G[R]$ lies in at most two triangles by~\eqref{local}, so $t_2+3\tau\le2h$. Hence the sum is at most $144-24h+4(t_2+3\tau)\le144-16h$.
\end{proof}

We will contradict Lemma~\ref{total} by a lower bound. If $|R|=5$, the roots in the cut must pay for the difference between $W(v)$ and the charge of $v$. For $i\in R$ let
\[
 b_i=|N(i)\cap A|,\qquad \ell_i=|N(i)\cap R|\qquad\text{and}\qquad s_i=b_i+\ell_i .
\]
Recall that $b_i\ge2$. We define
\[
 \rho(2)=\frac{29}{2},\qquad \rho(3)=\frac{21}{2},\qquad
 \rho(4)=\frac{29}{4}\qquad\text{and}\qquad \rho(s)=6\quad\text{for $s\ge5$.}
\]
These values are chosen so that, for every $i\in R$,
\begin{equation}\label{price-sum}
 b_i\rho(s_i)+8\ell_i\ge29.
\end{equation}
Indeed, for $s_i\in\{2,3\}$ the left-hand side of~\eqref{price-sum} is smallest when $b_i=2$, and then it equals $29$. For $s_i=4$ it is at least $29s_i/4$, and for $s_i\ge5$ it is at least $6s_i$. For $v\in A$ let
\[
 Z(v)=W(v)-\sum_{i\in U_v}\rho(s_i).
\]
If $R=\varnothing$, then $Z(v)=W(v)$. Our goal for the rest of this section is to prove that $Z(v)\ge0$ for every $v\in A$. We will see at the end of the section that this contradicts Lemma~\ref{total}.

For the rest of the section we fix $v\in A$ and write $H=H_v$, $d=d(v)$, $I=I_v$, $U=U_v$ and $r=r_v$. For $i\in U$ let $z_i=18-4c_i-\rho(s_i)$, and let $z_U=\sum_{i\in U}z_i$. Since the red degrees of all roots sum to $2h_v$, we can rewrite $Z(v)$ as
\begin{equation}\label{Zterms}
 Z(v)=18(d-6)+\sum_{x\in I}(\Delta_x-2c_x)+z_U.
\end{equation}
An internal root $x$ with $v\to x$ contributes at least $-1/2$ to the sum in~\eqref{Zterms}, and every internal root with $\Delta_x\ge0$ contributes at least $-4$.

We first bound $z_U$ from below. For $i\in U$ let $Y_i=B_i\cap U$ be the set of blue neighbors of $i$ in the cut, and let $\omega_i=\sum_{j\in B_i\cap I}b_{ij}$. Applying~\eqref{blue-eq} with $T=Y_i$ gives
\begin{equation}\label{boundary}
 \omega_i\ge7-2c_i+K_i-3|Y_i|+\sum_{j\in Y_i}c_j-e(Y_i).
\end{equation}
Here $e(Y_i)$ is the number of edges of $G$, that is, of red edges, with both ends in $Y_i$. Each witness counted by $\omega_i$ is adjacent to an internal root, so it lies in $A\cup R$. By~\eqref{lambda}, it is adjacent to at most two roots other than $i$, so it is counted at most twice. Since $v$ and the red neighbors of $i$ also lie in $N(i)\cap(A\cup R)$, we obtain
\begin{equation}\label{price}
 s_i\ge 1+c_i+\max\Bigl\{\Bigl\lceil \frac{\omega_i}{2}\Bigr\rceil,\
               \max_{j\in B_i\cap I} b_{ij}\Bigr\},
\end{equation}
where the maximum over an empty set is zero. In particular $s_i\ge\max\{2,1+c_i\}$, and the possible values of $z_i$ are as follows.
\[
\begin{array}{c|cccc}
  & s_i=2 & s_i=3 & s_i=4 & s_i\ge5\\ \hline
 c_i=0 & 7/2 &15/2 &43/4 &12\\
 c_i=1 &-1/2 & 7/2 &27/4 & 8\\
 c_i=2 & \text{--} &-1/2 &11/4 & 4
\end{array}
\]
We record two consequences of~\eqref{boundary} and~\eqref{price}. First, if $Y_i=\varnothing$, then $s_i\ge5$. Second, if $c_i=1$ and $d_H(i)\ge4$, then $i$ has a blue neighbor in $I$, since $r\le3$, and hence $s_i\ge3$ and $z_i\ge7/2$. By Lemma~\ref{aux}, every root of degree three in $H$ belongs to $U$ and has a blue neighbor in $U$. We first consider the case that it has only one such neighbor.

\begin{lemma}\label{sole-cut}
Let $i\in U$ with $d_H(i)=3$ and $Y_i=\{j\}$. Then $c_j=0$, $b_{ij}\ge3$ and all blue edges from $i$ to $I$ have weight two. Moreover, $z_i\ge43/4$ if $c_i=0$, and $z_i\ge27/4$ if $c_i=1$.
\end{lemma}
\begin{proof}
The vertex $i$ has $2-c_i$ blue neighbors in $I$, and the corresponding edges have weight at most two by Lemma~\ref{blue}. Together with~\eqref{boundary} this gives
\[
 4-2c_i+c_j\le \omega_i\le2(2-c_i).
\]
Thus $c_j=0$ and all blue edges from $i$ to $I$ have weight two. Now~\eqref{blue-eq} with $T=\varnothing$ gives $b_{ij}\ge3$. If $c_i=1$, then the two witnesses of the blue edge from $i$ to $I$ give $s_i\ge4$ by~\eqref{price}. If $c_i=0$, then the two blue edges from $i$ to $I$ have at least three witnesses in total. Otherwise they would have the same two witnesses, and these two witnesses and $v$ would be adjacent to the same three roots, contrary to Lemma~\ref{separator}. Thus $s_i\ge4$ in this case as well. The bounds on $z_i$ follow from the table.
\end{proof}

\begin{lemma}\label{cut-total}
The following bounds hold.
\begin{equation}\label{boundary-total}
 z_U\ge
 \begin{cases}
 4 & \text{if $r=1$},\\
 19/2 & \text{if $r=2$ and some vertex of $U$ has red degree less than two},\\
 11/2 & \text{if $r=2$ and both vertices of $U$ have red degree two},\\
 7/4 & \text{if $r=3$}.
 \end{cases}
\end{equation}
In particular, $z_U\ge0$ in all cases.
\end{lemma}
\begin{proof}
If $r=1$, then the vertex $i$ of $U$ satisfies $Y_i=\varnothing$, so $s_i\ge5$ and $z_i\ge4$.

Let $r=2$ and $U=\{i,j\}$ with $c_i\le c_j$. Suppose first that $c_i=0$. Then $\omega_i\ge4+c_j$ by~\eqref{boundary}. If $c_j=0$, then by~\eqref{price} and symmetry $s_i,s_j\ge3$, so $z_U\ge15$. If $c_j\ge1$, then $s_i\ge4$, so $z_i\ge43/4$ and $z_U\ge43/4-1/2$. Suppose next that $c_i\ge1$. By Lemmas~\ref{aux} and~\ref{sole-cut}, both $i$ and $j$ have degree at least four in $H$, so each of them has a blue neighbor in $I$. By~\eqref{price} and the table, each of $z_i,z_j$ is at least $11/4$, which gives the third bound. If $c_i=1$, then~\eqref{boundary} gives $\omega_i\ge3$, so $s_i\ge4$ and $z_i\ge27/4$. Hence $z_U\ge27/4+11/4=19/2$.

Let $r=3$. The smallest two values in the table are $-1/2$ and $11/4$, so it suffices to show that $z_i\ne-1/2$ for some $i\in U$. Suppose that $z_i=-1/2$ for all $i\in U$. Then for each $i\in U$ we have $c_i\ge1$ and $s_i=1+c_i$, so $i$ has no blue neighbor in $I$ by~\eqref{price}, and $Y_i\ne\varnothing$. If $|Y_i|=1$ for some $i$, then $d_H(i)=3$ and Lemma~\ref{sole-cut} gives a vertex of $U$ of red degree zero, a contradiction. Hence the three vertices of $U$ are pairwise joined by blue edges. Choosing $i\in U$ with $c_i$ minimum, we obtain from~\eqref{boundary} that $0=\omega_i\ge1-2c_i+\sum_{j\in Y_i}c_j\ge1$, a contradiction.
\end{proof}

Let $f$ be the number of failed candidates at $v$, and let $g$ be the number of vertices of $U$ of red degree zero. For each failed candidate $x$ we fix vertices $i_x,j_x\in U$ as in Lemma~\ref{obstruct}. By that lemma, the vertices $i_x$ are distinct, they have degree four in $H$, and $c_{j_x}=0$. In particular, $g\ge1$ if $f\ge1$.

\begin{lemma}\label{failure}
We have
\begin{equation}\label{failure-gain}
 z_U\ge4(f+g)-\frac{r}{2}.
\end{equation}
\end{lemma}
\begin{proof}
Every vertex of $U$ satisfies $z_i\ge-1/2$, and every vertex of $U$ of red degree zero satisfies $z_i\ge7/2$. Let $x$ be a failed candidate and $i=i_x$. We claim that $s_i\ge3$. If $ix$ is blue, then it has weight two and the claim follows from~\eqref{price}. Otherwise $c_i=1$, and since $d_H(i)=4$, the second consequence recorded above gives $s_i\ge3$. By the claim and the table, $z_i\ge7/2$ if $c_i=1$ and $z_i\ge15/2$ if $c_i=0$. Thus $z_i\ge-1/2+4k_i$ for every $i\in U$, where $k_i\in\{0,1,2\}$ is the number of the following two properties that $i$ has, namely that $c_i=0$ and that $i=i_x$ for some failed candidate $x$. Summing over $i\in U$ gives~\eqref{failure-gain}.
\end{proof}

We now treat the case $d=6$. Recall that $r\le3$.

\begin{lemma}\label{octa}
Suppose that $d=6$. Then $H$ is the octahedral graph, or $H$ is obtained from the octahedral graph by deleting an edge $yz$ with $y,z\in U$. In the latter case $U=\{y,z,t\}$ for some root $t$, both $yt$ and $zt$ are blue, and $c_t=0$.
\end{lemma}
\begin{proof}
Let $H^+$ be obtained from $H$ by joining every two nonadjacent vertices of $U$. By Lemma~\ref{aux}, $H^+$ is planar and its vertices of degree less than four lie in $U$. By Lemma~\ref{small-planar-list}, $H^+$ is the octahedral graph. Every root has degree at least three in $H$, so the edges of $H^+$ that are not in $H$ form a matching on $U$. Since $r\le3$, there is at most one such edge $yz$. If there is one, then $y$ and $z$ have degree three in $H$, and by Lemma~\ref{aux} each of them has a blue neighbor in $U$. Hence $U=\{y,z,t\}$ for some $t$, and $yt$ and $zt$ are blue. Lemma~\ref{sole-cut}, applied to $y$, gives $c_t=0$.
\end{proof}

For several values of $d$ we can show that $x\to v$ does not hold by inspecting the two blue edges at an internal root $x$.

\begin{lemma}\label{all-red-two}
Let $x\in I$ with $d_H(x)=4$ and $c_x=2$, and let $y,z$ be the two blue neighbors of $x$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $x\to v$, then $y$ and $z$ are adjacent in $H$, and the weights of $xy$ and $xz$ are one and two in some order.
\item If $c_y=c_z=2$, then $b_{xy}=b_{xz}=2$ and $\Delta_x\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), suppose that $x\to v$. Then $d_{H_x}(v)=4$, so $F_{vx}$ has exactly two nonisolated vertices in each of its parts. By~\eqref{q-bound}, $F_{vx}$ has at least three edges, and it does not have four by Lemma~\ref{fe-basic}. Thus $y$ and $z$ have degrees one and two in $F_{vx}$, in some order, and they have a common neighbor in $F_{vx}$. This common neighbor lies outside $N[v]$, so $y$ and $z$ are adjacent in $H$.

For (ii), suppose that $c_y=c_z=2$. Then~\eqref{blue-eq} with $T=\{y\}$ gives $3\le b_{xz}+1$. Since $x$ is internal, Lemma~\ref{blue} gives $b_{xz}=2$, and similarly $b_{xy}=2$. By (i), $x\to v$ does not hold, so $\Delta_x\ge0$.
\end{proof}

When $d=6$, the vertex opposite $x$ plays the role of the set $P'$ in Lemma~\ref{overlap}.

\begin{lemma}\label{six-no-pay}
If $d=6$, then $\Delta_x\ge0$ for every $x\in I$.
\end{lemma}
\begin{proof}
Let $H^+$ be the octahedral graph that contains $H$ as in Lemma~\ref{octa}. Suppose that $x\to v$ for some $x\in I$, and let $p$ be the vertex opposite $x$ in $H^+$. Then $d_H(x)=4$, and $p$ is adjacent in $H$ to at least three of the four vertices of $N_H(x)$. Let $X$ be an extension of $\{p\}$ at $v$, and let $Y$ be a special extension at $x$ for $x\to v$. By Lemma~\ref{overlap}, applied with the roles of $v$ and $x$ interchanged, $X$ and $Y$ have a common vertex $w$, and $N(v)\cap N(x)$ consists of two vertices $a,b$, at least one of which lies in $A$. The vertex $w$ is a chosen witness in $X$, so it is adjacent to $p$, and Lemma~\ref{overlap}(iii) shows that $p$ is adjacent to $a$ and $b$ in $G$.

Since $c_x=2$, the two vertices of $N_H(x)\setminus\{a,b\}$ are adjacent in $H$ by Lemma~\ref{all-red-two}. The four neighbors of $x$ induce a four-cycle in $H^+$, so $a$ and $b$ are adjacent in $H^+$. They are not both in $U$, so they are adjacent in $H$. Now $a$ and $b$ have the three common neighbors $v,x,p$ in $G$. If $ab$ is red, this contradicts~\eqref{local}. If $ab$ is blue, then a witness of $ab$ is a fourth common neighbor, contrary to~\eqref{lambda}.
\end{proof}

\begin{proposition}\label{six-charge}
If $d=6$, then $Z(v)\ge0$.
\end{proposition}
\begin{proof}
By Lemma~\ref{six-no-pay}, every internal root contributes at least $-4$ to the sum in~\eqref{Zterms}. Suppose first that $H$ is not the octahedral graph, and let $y,z,t$ be as in Lemma~\ref{octa}. Then $r=3$, and it suffices to show that $z_U\ge12$. The vertex $t$ has degree four in $H$ and $c_t=0$, so it has two blue neighbors in $I$, and~\eqref{boundary} and Lemma~\ref{blue} give $1+c_y+c_z\le\omega_t\le4$. If $c_y,c_z\le1$, then $z_y+z_z\ge27/2$ by Lemma~\ref{sole-cut}, and $z_t\ge7/2$. Otherwise we may assume that $c_y=2$. Then $c_z\le1$ and $\omega_t\ge3$, so $s_t\ge3$ by~\eqref{price}, and $z_U\ge-1/2+27/4+15/2$. In both cases $z_U>12$.

Suppose now that $H$ is the octahedral graph. Deleting any vertex from it leaves a $3$-connected graph, so every internal root is a candidate. We distinguish three cases.

\case{1}{$f\ge1$.} Then $g\ge1$. Each of the $6-r-f$ candidates that do not fail contributes at least $-1/2$ to the sum in~\eqref{Zterms}, and each failed candidate contributes at least $-4$. By~\eqref{failure-gain},
\[
 Z(v)\ge-\frac{6-r-f}{2}-4f+4(f+1)-\frac r2=1+\frac f2>0.
\]

\case{2}{$f=0$ and $r\ge1$.} Then $v\to x$ for every $x\in I$, so the sum in~\eqref{Zterms} is at least $-(6-r)/2$. By~\eqref{boundary-total}, $z_U\ge(6-r)/2$, and hence $Z(v)\ge0$.

\case{3}{$f=0$ and $r=0$.} Then $v\to x$ for all six roots $x$, and~\eqref{Zterms} gives $Z(v)=21-4h_v$. Since every root has red degree at most two, $h_v\le6$, and we are done unless $h_v=6$. Suppose that $h_v=6$, so that every root has red degree two and two blue neighbors. Let $i$ be a root. Then~\eqref{blue-eq} with $T=B_i$ gives $3+K_i\le2+e(B_i)$. Hence the two blue neighbors of $i$ are joined by a red edge and $K_i=0$. Since $N_H(i)$ induces a four-cycle in $H$, the two red neighbors of $i$ are adjacent in $H$, and they are joined by a blue edge. This edge has weight one by Lemma~\ref{blue}, since $i$ is a common red neighbor of its ends. This contradicts Lemma~\ref{all-red-two}(ii), applied to one of its ends.
\end{proof}

We now turn to the case $d\ge7$. Here each internal root contributes at least $-15/2$ to the sum in~\eqref{Zterms}. Let $\alpha_v$ be the number of $x\in I$ with $v\to x$, let $\beta_v$ be the number of $x\in I$ with $\Delta_x=0$, and let $\epsilon_v=\sum_{x\in I}(2-c_x)$. Then~\eqref{Zterms} can be written as
\begin{equation}\label{balance}
 Z(v)=18(d-6)-\frac{15}{2}(d-r)
         +7\alpha_v+\frac72\beta_v+2\epsilon_v+z_U .
\end{equation}
To find candidates we need to know that $H$ is highly connected. A \emph{cut} of a graph $J$ is a set of vertices whose deletion leaves a disconnected graph.

\begin{lemma}\label{small-planar}
Let $J$ be a nonempty planar graph of order at most nine with minimum degree at least four. Then $J$ is $3$-connected. If $J$ has a cut $S$ of order three, then $J$ has order nine, $S$ is the only cut of order three, and $J-S$ consists of two triangles all of whose six vertices have degree four in $J$.
\end{lemma}
\begin{proof}
Suppose that $J$ has a cut of order at most three. Let $S$ be a cut of minimum order $k\le3$, and let $X$ be the vertex set of a smallest component of $J-S$. By the minimality of $S$, every component of $J-S$ sees $S$. Contracting a component other than $J[X]$ to a vertex and replacing this vertex by edges between its neighbors, we see that the graph $J'$ obtained from $J[X\cup S]$ by joining every two nonadjacent vertices of $S$ is planar. Every vertex of $X$ has degree at least four in $J'$. If $J'$ had at most five vertices, it would be $K_5$. Hence
\[
 6\le |X|+k\le\frac{9+k}{2},
\]
so $k=3$, $|V(J)|=9$, and $J-S$ has exactly two components, each with three vertices. In particular, $J$ is $3$-connected. By Lemma~\ref{small-planar-list}, $J'$ is the octahedral graph. Thus $X$ induces a triangle, its vertices have degree four in $J$, and each vertex of $S$ has two neighbors in $X$. The same holds for the vertex set $Y$ of the other component.

Suppose that $S'\ne S$ is another cut of order three. Then both components of $J-S'$ also have three vertices. At least three vertices of $X\cup Y$ lie outside $S'$, so by symmetry we may assume that $|X\setminus S'|\ge2$. Each vertex of $S\setminus S'$ has a neighbor in $X\setminus S'$, so $(X\cup S)\setminus S'$ is contained in one component of $J-S'$. Hence $|X\setminus S'|=2$ and $|S\setminus S'|=1$, and so $S'\cap Y=\varnothing$. The vertex of $S\setminus S'$ has a neighbor in $Y$, so this component also contains $Y$, a contradiction.
\end{proof}

For $7\le d\le9$ and $r\le1$, Lemma~\ref{small-planar} provides enough candidates.

\begin{proposition}\label{larger-charge}
If $d\ge8$, or if $d=7$ and $r\le1$, then $Z(v)\ge0$.
\end{proposition}
\begin{proof}
Since $H$ is planar,
\begin{equation}\label{degree-budget}
 \sum_{i\in N(v)}(d_H(i)-4)=2|E(H)|-4d\le 2d-12 .
\end{equation}
Suppose first that $7\le d\le9$ and $r\le1$. By Lemma~\ref{aux}, $H$ has minimum degree at least four, and by~\eqref{degree-budget} at least $12-d$ roots have degree exactly four in $H$. We claim that at least $12-d-r$ internal roots are candidates. By Lemma~\ref{small-planar}, $H$ is $3$-connected. If $H$ has no cut of order three, then $H-x$ is $3$-connected for every root $x$, and the claim follows. Otherwise $d=9$, and by Lemma~\ref{small-planar} there is a unique cut $S$ of order three and six roots of degree four outside $S$. If $x$ is one of these six roots, then $H-x$ is $3$-connected, since a cut of order two of $H-x$ together with $x$ would be a cut of order three of $H$ different from $S$. This proves the claim. By Lemma~\ref{obstruct}, no candidate fails, since $r\le1$. Hence $\alpha_v\ge12-d-r$. By~\eqref{boundary-total}, $z_U\ge4r$, and~\eqref{balance} gives
\[
 Z(v)\ge 18(d-6)-\frac{15}{2}(d-r)+7(12-d-r)+4r
       =\frac72 d-24+\frac92 r>0 .
\]

In the remaining cases we have $d\ge8$. Since $z_U\ge0$ by Lemma~\ref{cut-total}, \eqref{balance} gives $Z(v)\ge21d/2-108+15r/2$. This is nonnegative if $d\ge11$, if $d=10$ and $r\ge1$, or if $d=9$ and $r\ge2$. If $(d,r)=(8,3)$, then~\eqref{boundary-total} gives $Z(v)\ge-3/2+7/4>0$.

It remains to consider $(d,r)=(10,0)$ and $(d,r)=(8,2)$. If $(d,r)=(8,2)$ and some vertex of $U$ has red degree less than two, then~\eqref{balance} and~\eqref{boundary-total} give $Z(v)\ge-9+19/2>0$. We may therefore assume that every vertex of $U$ has red degree two. Then, in both cases, $H$ has minimum degree at least four by Lemmas~\ref{aux} and~\ref{sole-cut}, and the first two terms of~\eqref{balance} together with $z_U$ sum to at least $-7/2$. Moreover, $\sum_{x\in I}c_x=2h_v-2r$ is even, so $\epsilon_v$ is even. If $\epsilon_v>0$, then $2\epsilon_v\ge4$ and $Z(v)>0$. Suppose that $\epsilon_v=0$, so that all roots have red degree two. By~\eqref{degree-budget}, at least $12-d$ roots have degree four in $H$, and at least $12-d-r=2$ of them are internal. By Lemma~\ref{all-red-two}(ii), each of these two roots $x$ satisfies $\Delta_x\ge0$, so $7\alpha_v+7\beta_v/2\ge7$ and $Z(v)>0$.
\end{proof}

The only remaining case is $d=7$ and $r\in\{2,3\}$. We first describe $H$ when it has at most one vertex of degree three.

\begin{lemma}\label{seven-planar}
Suppose that $d=7$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $H$ has minimum degree at least four, then $H$ is the pentagonal bipyramid, and every internal root on its cycle of length five is a candidate.
\item If $H$ has exactly one vertex $p$ of degree three, then the three vertices of $H-N_H[p]$ have degree four in $H$, and each of them that is internal is a candidate.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), $H$ is the pentagonal bipyramid by Lemma~\ref{small-planar-list}. By Lemma~\ref{small-planar}, $H$ is $3$-connected and has no cut of order three, so $H-x$ is $3$-connected for every root $x$. The vertices on the cycle have degree four.

For (ii), delete $p$ from $H$ and join every two nonadjacent neighbors of $p$. The resulting graph is planar, and its vertices of degree less than four are neighbors of $p$. By Lemma~\ref{small-planar-list}, it is the octahedral graph. Hence each vertex $x$ outside $N_H[p]$ has degree four in $H$. It remains to show that $H-x$ is $3$-connected. This graph has six vertices and minimum degree at least three. Suppose that it has a cut of order $k\le2$. Then each component that remains after deleting the cut has at least $4-k$ vertices, so $6-k\ge2(4-k)$. Hence $k=2$, there are two components, each consisting of two adjacent vertices, and each of these four vertices is adjacent to both vertices of the cut. Each of the four vertices other than $p$ has degree at least four in $H$, so it is adjacent to $x$. Thus $x$ and the two vertices of the cut have three common neighbors in $H$, which gives a $K_{3,3}$ subgraph of the planar graph $H$, a contradiction.
\end{proof}

\begin{proposition}\label{seven-charge}
If $d=7$ and $r\ge2$, then $Z(v)\ge0$.
\end{proposition}
\begin{proof}
By~\eqref{balance}, it suffices to show that
\begin{equation}\label{seven-target}
 z_U+2\epsilon_v+7\alpha_v+\frac72\beta_v\ge
 \begin{cases}
  39/2 & \text{if $r=2$},\\
  12 & \text{if $r=3$}.
 \end{cases}
\end{equation}
Recall that every root of degree three in $H$ lies in $U$ and has a blue neighbor in $U$, and that the vertices $i_x$ chosen for the failed candidates $x$ are distinct vertices of $U$ of degree four in $H$. We distinguish two cases according to the number of roots of degree three in $H$.

\case{1}{At most one root has degree three in $H$.} We first show that
\begin{equation}\label{seven-case1}
 f\le2\qquad\text{and}\qquad\alpha_v+f\ge5-r.
\end{equation}
Suppose first that no root has degree three. Then $H$ is the pentagonal bipyramid by Lemma~\ref{seven-planar}. No edge can be added to $H$ without destroying planarity, so $U$ is a clique of $H$ by Lemma~\ref{aux}. Hence at most two vertices of the cycle of length five lie in $U$, and there are at least three candidates. Each $i_x$ has degree four and therefore lies on this cycle, so $f\le2$. Suppose next that $p$ is the only root of degree three. Then $p\in U$ and $p$ has a neighbor in $U$. Hence at most $r-2$ of the three vertices outside $N_H[p]$ belong to $U$, and by Lemma~\ref{seven-planar} there are at least $5-r$ candidates. Since $p\ne i_x$ for every failed candidate $x$, we have $f\le r-1\le2$. Since $\alpha_v+f$ is the number of candidates, this proves~\eqref{seven-case1} in both cases.

By~\eqref{failure-gain} and~\eqref{seven-case1},
\[
 z_U+7\alpha_v\ge35-\frac{15}{2}r+4g-3f.
\]
For both values of $r$, the first two terms on the right exceed the right-hand side of~\eqref{seven-target} by $1/2$. Since $g\ge1$ whenever $f\ge1$, this proves~\eqref{seven-target} unless $f=2$ and $g=1$. In that case the two vertices $i_x$ are both adjacent to the unique vertex $j\in U$ of red degree zero, so $r=3$. If some root has degree three, this root is $j$, and then $U\subseteq N_H[j]$, so the three vertices outside $N_H[j]$ are candidates. If no root has degree three, there are also at least three candidates, as shown above. Thus $\alpha_v\ge1$, and~\eqref{failure-gain} gives $z_U+7\alpha_v\ge21/2+7>12$.

\case{2}{At least two roots have degree three in $H$.} Suppose first that three roots have degree three. Then these roots are the vertices of $U$, and $H[U]$ is connected, since each of them has a neighbor in $U$. The four internal roots have degree at least four, so $|E(H)|\ge13$, and the number of edges of $H$ with both ends in $I$ is $|E(H)|-9+e_H(U)\ge6$. Thus the four internal roots are pairwise adjacent in $H$, and each of them has a neighbor in $U$. Contracting $U$ gives a $K_5$ minor of $H$, a contradiction.

Hence exactly two roots $p,q$ have degree three in $H$. We claim that if $p$ and $q$ are adjacent in $H$, then they have no common neighbor in $H$. Otherwise $\{p,q\}$ has at most three neighbors in $H$. Contracting the edge $pq$, deleting the resulting vertex and joining its neighbors pairwise gives a planar graph on five vertices. Each vertex that was not adjacent to $p$ or $q$ has degree at least four in this graph, and the other vertices are pairwise adjacent. Thus this graph is $K_5$, a contradiction.

Suppose that $p$ and $q$ are adjacent. If $r=2$, then $U=\{p,q\}$, the edge $pq$ is blue, and Lemma~\ref{sole-cut} gives $c_p=c_q=0$ and $z_U\ge43/2$. Let $r=3$ and let $u$ be the third vertex of $U$. By the claim, $u$ is adjacent to at most one of $p,q$, and we may assume that it is not adjacent to $p$. Then $Y_p=\{q\}$, so $pq$ is blue and $c_q=0$ by Lemma~\ref{sole-cut}. If $u$ is not adjacent to $q$ either, then also $c_p=0$, and $z_U\ge43/2-1/2$. Otherwise $qu$ is blue, since $c_q=0$. In this case $q$ has only one blue neighbor in $I$, so~\eqref{boundary} gives $2\ge\omega_q\ge1+c_p+c_u$. Thus $c_p,c_u\le1$. By Lemma~\ref{sole-cut}, $z_p\ge27/4$. Moreover, $z_q\ge7/2$ and $z_u\ge7/2$, where the last bound uses $d_H(u)\ge4$ if $c_u=1$. Hence $z_U\ge27/4+7>12$.

Finally, suppose that $p$ and $q$ are not adjacent. Then $r=3$, and the third vertex $u$ of $U$ is a blue neighbor of both $p$ and $q$. By Lemma~\ref{sole-cut}, $c_u=0$, and $z_p\ge27/4$ if $c_p\le1$, and similarly for $q$. By~\eqref{boundary}, $\omega_u\ge1+c_p+c_q$. If $c_p,c_q\le1$, then $z_U\ge27/2+7/2$. If $\{c_p,c_q\}=\{0,2\}$, then $z_U\ge-1/2+43/4+7/2$. If $\{c_p,c_q\}=\{1,2\}$, then $\omega_u\ge4$, so $s_u\ge3$ and $z_U\ge-1/2+27/4+15/2$. In these three cases $z_U>12$.

It remains to consider $c_p=c_q=2$. Then $\omega_u\ge5$, so $s_u\ge4$ and $z_U\ge-1/2-1/2+43/4=39/4$. The sum of the red degrees of the internal roots is $2h_v-4$, so $\epsilon_v$ is even. If $\epsilon_v>0$, then $2\epsilon_v\ge4$ and~\eqref{seven-target} holds. Suppose that $\epsilon_v=0$, so that every internal root has red degree two. Let $H^+$ be obtained from $H$ by adding the edge $pq$. By Lemmas~\ref{aux} and~\ref{small-planar-list}, $H^+$ is the pentagonal bipyramid. The vertices $p$ and $q$ have degree four in $H^+$, so they are consecutive on its cycle of length five, and their common neighbor $u$ is one of its two poles. Let $u'$ be the other pole. The edges $pu$ and $qu$ are the only blue edges at $p$ and $q$, so $u'p$ and $u'q$ are red and $u'$ has no other red neighbor. Let $w$ be one of the three vertices of the cycle other than $p$ and $q$. Then $w$ is internal, $d_H(w)=4$ and $c_w=2$. The edges $wu$ and $wu'$ are blue, since $c_u=0$ and the red neighbors of $u'$ are $p$ and $q$. Thus the two blue neighbors of $w$ are the poles, which are not adjacent in $H$. By Lemma~\ref{all-red-two}(i), $w\to v$ does not hold, so $\Delta_w\ge0$. Hence $7\alpha_v+7\beta_v/2\ge7/2$, and~\eqref{seven-target} follows from $39/4+7/2>12$.
\end{proof}

We can now complete the proof of our main result.

\begin{proof}[\normalfont\bfseries\hypersetup{linkcolor=black}Proof of Theorem~\ref{main}]
By Proposition~\ref{min-degree}, every $v\in A$ satisfies $d(v)\ge6$ and $r_v\le3$. Hence Propositions~\ref{six-charge},~\ref{larger-charge} and~\ref{seven-charge} show that $Z(v)\ge0$ for every $v\in A$. If $R=\varnothing$, then $W(v)=Z(v)\ge0$ for every $v\in A$, contrary to Lemma~\ref{total}. Suppose that $|R|=5$. Each $i\in R$ belongs to $U_v$ for exactly $b_i$ vertices $v\in A$, and $\sum_{i\in R}\ell_i=2e(R)$. Summing $Z(v)\ge0$ over $v\in A$ and using~\eqref{price-sum}, we obtain
\[
 \sum_{v\in A}W(v)\ge\sum_{i\in R}b_i\rho(s_i)
 \ge\sum_{i\in R}(29-8\ell_i)=145-16e(R).
\]
This again contradicts Lemma~\ref{total}. Thus no counterexample exists, and the theorem is proved.
\end{proof}

\section*{Acknowledgments}

Yongchun Lu was partially supported by the Young Science and Technology Talent Cultivation Program for Doctoral Students of the China Association for Science and Technology (CAST). The research of Ao Fan was supported by the Zhengzhou University Young Student Basic Research Projects (grant number ZDBJ202521).

\section*{Declaration of competing interest}

The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\section*{Use of generative AI}

Generative AI tools were used to assist in discussing proof strategies, in checking proofs and in polishing the language of the manuscript. The authors take responsibility for all content of the manuscript.

\end{document}